%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{bm}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}

\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\RE}{\mathrm{RE}}
\providecommand{\Bexp}{\mathfrak B_{\mathrm{exp}}}
\providecommand{\Bpoly}{\mathfrak B_{\mathrm{poly}}}
\providecommand{\Bwide}{\mathfrak B_{\mathrm{wide}}}
\providecommand{\Qsgn}{Q^{\mathrm{sgn}}_Y}
\providecommand{\Qmaj}{Q^{(N),\mathrm{maj}}_Y}
\providecommand{\fN}{\mathfrak N}
\providecommand{\TT}{\mathbb T}
\providecommand{\one}{\mathbf 1}
\providecommand{\cpoly}{c_{\mathrm{poly}}}

\title[Conditional results at $N-p$]{Conditional results at $N-p$: higher divisor sums, band-prime cofactors, and a conditional
reduction}
\hypersetup{pdftitle={Conditional results at N - p: higher divisor sums, band-prime cofactors, and a conditional reduction},
  pdfauthor={Wren Aquila}}
\author{Wren Aquila}
\date{24 November 2026}

\begin{document}
\input{abstract}
\maketitle

\input{sec1_intro}

\input{sec2_hypotheses}

\input{sec3_theoremA}

\input{sec4_theoremB}

\input{sec5_theoremC}

\input{sec6_theoremD}

\appendix
\input{appA_contracts}

\input{appB_polylog}

\clearpage

\input{refs}
\end{document}

%% file: abstract.tex
\begin{abstract}
Let $N$ be a large integer and $p$ a prime. We assume that Dirichlet $L$-functions have no zeros with real part greater than $7/8$, as
a recent preprint asserts, together with exactly stated results of other recent preprints; none of these has been refereed. This
zero-free half-plane would also follow from the generalised Riemann hypothesis for Dirichlet $L$-functions, of which L.~Alp\"oge
announced a proof, formalised in Lean, on 20 November 2026. Under these
assumptions we prove that, for each fixed $k\ge3$, $\sum_{p<N}\tau_k(N-p)=C_k(N)N(\log N)^{k-2}(1+o(1))$ as $N\to\infty$ through all
integers, even or odd, with an explicit Euler product $C_k(N)$. We then state, as a hypothesis, a reflected form of L\"u, Wang and
Wu's bilinear estimates with auxiliary primes in bands. Under it, together with the zero-free half-plane and a form of Vaughan's
identity from one of these preprints, every large even $N$ is $p+aq$ with $p$ and $q$ prime and $a$ a product of one prime from each
of $K$ bands, and the number of such representations with $p$ in a dyadic interval is asymptotic to a sum of Hardy--Littlewood type
over the admissible $a$. If the hypothesis holds for bands of
polylogarithmic primes, $a$ can be taken at most $(\log N)^E$, where $E$ exceeds $10^{3363}$. Finally, under the same assumptions with
the hypothesis for a third system of bands, and for each fixed $0<\alpha<1/5$, the binary Goldbach asymptotic is reduced to an averaged
bound, with a saving $(\log N)^{-1-\varepsilon}$, for primes in the residue classes $N\bmod d$ with moduli up to
$N\exp(-(\log N)^\alpha/2)$, which exceeds $N^\nu$ for every fixed $\nu<1$ once $N$ is sufficiently large; we do not prove that bound.
\end{abstract}

%% file: sec1_intro.tex
\makeatletter
\@ifundefined{introthm}{%
  \theoremstyle{plain}%
  \providecommand{\introthmname}{}%
  \newtheorem*{introthminner}{\protect\introthmname}%
  \newenvironment{introthm}[1]{\renewcommand{\introthmname}{#1}\begin{introthminner}}{\end{introthminner}}%
}{}
\makeatother
\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\RE}{\mathrm{RE}}
\providecommand{\Bexp}{\mathfrak B_{\mathrm{exp}}}
\providecommand{\Bpoly}{\mathfrak B_{\mathrm{poly}}}
\providecommand{\Bwide}{\mathfrak B_{\mathrm{wide}}}

\section{Introduction}\label{sec:intro}

\subsection{Sums over \texorpdfstring{$N-p$}{N - p}}\label{ssec:intro-Np}
Let $N$ be a large integer. This paper studies sums $\sum_{p<N}f(N-p)$ over primes $p$; with $f=\Lambda$ such a sum counts, with
weights, the representations of $N$ as a prime plus a prime power. They are the reflected counterparts of the shifted sums
$\sum_{p\le x}f(p+h)$, but a theorem for a fixed shift $h$ does not give them: at the reflection the shift is $-N$, which grows with the
range of summation, the arguments $p$ and $N-p$ move in opposite directions, and the error terms of fixed-shift theorems may depend
on $h$.

At fixed shifts there has been recent progress by a method that weights a shifted value by its divisors $a=p_1\cdots p_K$ with one
prime from each of $K$ bands of auxiliary primes, and controls the resulting bilinear sums by an operator method \cite{PD}. L\"u, Wang
and Wu used it to obtain $\sum_{p\le x}\mu(p+2)=o(\pi(x))$ \cite{LWW}. Jiang, Lau and L\"u obtained an asymptotic formula for primes
of the form $u^2+v^2+1$ \cite{JLL}, and Hu, L\"u, Wang and Wu, building also on \cite{WDG} and \cite{Walsh}, obtained
$\sum_{x<n\le2x}\Lambda(n)\tau_k(n+h)=C_{k,h}\,x(\log x)^{k-1}+o_{k,h}(x(\log x)^{k-1})$ for every fixed $k\ge2$ and every fixed
$h\ne0$ \cite[Theorem~1.1]{HLWW}. At the reflection, Guo carried the arguments of \cite{LWW} over to $\sum_{p<N}\mu(N-p)$, under
hypotheses recalled in \S\ref{ssec:credit} \cite{Guo}. All of these are recent preprints.

Classically, binary Goldbach with the Hardy--Littlewood asymptotic is known for almost all even $N$
\cite{Chudakov37,vdCorput37,Estermann38}, and every large even $N$ is the sum of a prime and a number with at most two prime factors
\cite{Chen73}. For divisor weights of dimension two the reflected problem is classical: the
case $k=2$ of the sum $\sum_{1\le t<N}\Lambda(t)\tau_k(N-t)$ of Theorem~A below is covered by Assing, Blomer and Li's uniform
Titchmarsh divisor theorem \cite[Theorem~1.1]{ABL}, and Elliott and Halberstam's asymptotic for $\sum_{p<n}2^{\omega(n-p)}$ holds for
every $n\ge3$ \cite{EH66}, \cite[(1.1)]{GG}.

\emph{Parity.} Selberg's sequence $a_n=1+\lambda(n)$, with $\lambda$ the Liouville function, vanishes at every prime, yet its sums
over the multiples of $d$ behave like those of the sequence $a_n=1$, on average over $d$ up to every level $x^{1-\varepsilon}$
\cite{Selberg}, \cite[p.~1045]{FI98}, \cite[p.~1664]{Ford05}. In the dimension-one setting of Bombieri's asymptotic sieve, under its additional growth and regularity conditions, information
of this kind up to every level $x^{1-\varepsilon}$ determines the weighted counts described in \cite[\S2]{FIent}, for a given number
of distinct prime factors, only up to one factor $\delta(x)\in[0,2]$. This enters as $\delta(x)$ for one parity of that number and as
$2-\delta(x)$ for the other, and every value in $[0,2]$ occurs for some sequence \cite{Bombieri76}, \cite[\S2]{FIent}; see also
\cite[Theorem~1]{Ford05}. The counts in Theorems~B and~C below are restricted to integers $N-p$ with exactly $K+1$ prime factors, and
Theorem~D concerns the primes themselves. Their proofs use an input that sees parity: Hypothesis~RE of \S\ref{ssec:RE}, reflected
bilinear estimates of the kind on which the reflected theorems for $\mu$ and $\lambda$ rest. Theorem~A is not of this kind: its
asymptotic would follow from distribution in progressions at a level above $1-1/k$ (\S\ref{ssec:credit}).

\subsection{Results}\label{ssec:intro-results}
For even $n$ put $\mathfrak S(n)=2C_2\prod_{p\mid n,\ p>2}(p-1)/(p-2)$, with $C_2=\prod_{p>2}(1-(p-1)^{-2})$, and
$G(N)=\sum_{1\le n<N}\Lambda(n)\Lambda(N-n)$. The premises named below are stated in \S\ref{sec:hyp}: the zero-free half-plane
$\QRH(\theta)$ of Definition~\ref{def:qrh}, the numbered statements of preprints listed in \S\ref{ssec:preprints}, Hypothesis
$\RE(\mathfrak B,\theta)$ of \S\ref{ssec:RE}, and the classical inputs of \S\ref{ssec:classical}. Table~\ref{tab:inputs} shows which
theorem uses which. The zero-free half-plane has two sources (\S\ref{ssec:qrh}): the preprint \cite{QRH} asserts $\QRH(7/8)$, and
$\QRH(\theta)$ for every $\theta\in[1/2,1)$ would follow from the generalised Riemann hypothesis for Dirichlet $L$-functions, of which a
proof has been announced \cite{Alpoge}. We keep it as a premise. The statements below are short forms; the full statements are in
\S\S\ref{sec:thmA}--\ref{sec:thmD}.

\begin{introthm}{Theorem A}
Assume $\QRH(7/8)$, the statements of \cite{PD}, \cite{WDG}, \cite{Walsh} and \cite{HLWW} listed in \S\ref{ssec:preprints}, and the
classical inputs of \S\ref{ssec:classical}. Fix an integer $k\ge3$ and put
\begin{equation}\label{eq:intro-Ck}
C_k(N)=\frac1{(k-1)!}\prod_{p\mid N}\bigl(1-p^{-1}\bigr)^{k-1}\prod_{p\nmid N}\frac{1-p^{-1}(1-p^{-1})^{k-1}}{1-p^{-1}}.
\end{equation}
Then
\[
\lim_{X\to\infty}\ \sup_{N\ge X}\ \Biggl|\frac{\sum_{1\le t<N}\Lambda(t)\tau_k(N-t)}{C_k(N)\,N(\log N)^{k-1}}-1\Biggr|=0,
\]
the supremum being over all integers $N\ge X$, even and odd. Moreover,
$\sum_{p<N}\tau_k(N-p)=C_k(N)N(\log N)^{k-2}(1+o(1))$ as $N\to\infty$ through all integers.
\end{introthm}

Here $k$ is fixed: the theorem does not allow $k$ to grow with $N$. The order of magnitude $C_k(N)N(\log N)^{k-1}$ follows from
classical sieve inputs (\S\ref{sec:thmA}); the content of Theorem~A is the ratio $1$. In our proof $\QRH(7/8)$ enters only through the
estimates of \S\ref{ssec:A-arith}, and without it two arithmetic estimates that the proof needs remain unproved.

Theorems~B--D assume Hypothesis~RE, a pair of reflected minor- and major-arc estimates for one bilinear square, at three systems
$\Bexp$, $\Bpoly$, $\Bwide$ of auxiliary prime bands. Hypothesis~RE is ours; it is not proved in this paper, and no proof of it is in
print. Given it, each of these proofs follows the plan of \cite{LWW}: a form of Vaughan's identity on integers without small prime
factors (Proposition~\ref{prop:vaughan}, which is \cite[Proposition~2.1]{LWW}) splits the sum into Type~I sums, which we estimate by
theorems of Bombieri--Vinogradov type, and a Type~II sum, which Cauchy's inequality reduces to the square that Hypothesis~RE
controls. The zero-free half-plane $\QRH(\theta)$ enters Theorems~B--D only through the major-arc half of Hypothesis~RE.

For Theorems~B and~C, $\delta\in(0,1/4)$ is fixed, $\mathcal X_N^\delta=\{N/2^j:\ j\ge2\text{ an integer},\ 2^{-j}\ge\delta\}$, and
$L=\log x$. For $K$ bands $\mathcal P_1,\dots,\mathcal P_K$ of primes, put $\mathcal P_i^N=\{p\in\mathcal P_i:\ p\nmid N\}$, let
$\mathcal A^N$ be the set of products $p_1\cdots p_K$ with $p_i\in\mathcal P_i^N$, and let $P_N(x)$ be the number of primes
$p\in(x,2x]$ with $N-p=ah$ for some $a\in\mathcal A^N$ and some prime $h$.

\begin{introthm}{Theorem B}
Assume $\QRH(\theta)$ and Hypothesis $\RE(\Bexp,\theta)$ for a fixed $\theta<1$, together with Proposition~\ref{prop:vaughan} and the
classical inputs. Fix $A'>0$, an integer $K\ge K_0(A')$, where $K_0(A')$ is the explicit threshold of \S\ref{sec:thmB}, and exponents
$1/10<a_1<\dots<a_K<1/5$, and let $\mathcal P_i=\{p:\ \exp(L^{a_i})<p\le\exp(2L^{a_i})\}$. Then there is $x_0$, depending only on
$\delta$, $A'$, $K$, $(a_i)$ and $\theta$, such that for every even $N$ and every $x\in\mathcal X_N^\delta$ with $x\ge x_0$,
\[
P_N(x)=\sum_{a\in\mathcal A^N}\frac{\mathfrak S(aN)}a\int_x^{2x}\frac{du}{\log u\,\log((N-u)/a)}+O\bigl(xL^{-A'-1}\bigr),
\]
and the main term equals $\mathfrak S(N)(\log2)^K(x/L^2)\bigl(1+O_{K,\delta}(L^{-0.1})\bigr)$. If $A'>1$, every sufficiently large
even $N$ is $p+ah$ with $p\in(N/4,N/2]$ and $h$ prime and $a\in\mathcal A^N$ for the bands at $L=\log(N/4)$. The implied constants
depend only on $\delta$, $A'$, $K$, $(a_i)$ and $\theta$; neither they nor $x_0$ are effective.
\end{introthm}

\begin{introthm}{Theorem C}
Assume $\QRH(7/8)$ and Hypothesis $\RE(\Bpoly,7/8)$, together with Proposition~\ref{prop:vaughan} and the classical inputs. Fix
$A'>1$, and choose $K$, $c_1$ and $c_i=5^{i-1}c_1$ as in \S\ref{sec:thmC}; let $\mathcal P_i=\{p:\ L^{c_i}<p\le L^{2c_i}\}$ and
$S_K=c_1+\dots+c_K$. Then there is $x_0$, depending only on $\delta$, $A'$ and the choices of \S\ref{sec:thmC}, such that for every
even $N$ and every $x\in\mathcal X_N^\delta$ with $x\ge x_0$,
\[
P_N(x)=\mathfrak S(N)(\log2)^K\frac x{L^2}\Bigl(1+O_K\Bigl(\frac1{c_1\log L}\Bigr)+O_\delta\Bigl(\frac{S_K\log L}L\Bigr)
+O\bigl(L^{1-A'}\bigr)\Bigr).
\]
Hence every sufficiently large even $N$ is $p+aq$ with $p$ and $q$ prime and $a$ a product of exactly $K$ distinct primes, one from
each band at $L=\log(N/4)$, none dividing $N$, with $(\log(N/4))^{S_K}<a\le(\log N)^{2S_K}$. The implied constants depend only on
$\delta$, $A'$ and these choices; neither they nor $x_0$ are effective.
\end{introthm}

The bands of Theorem~C are polylogarithmic, but their fixed exponent is enormous. Here $2S_K=c_1(5^K-1)/2$, and the choices of \S\ref{sec:thmC} force
$K\ge4801$ and $c_1>8K^2$, so that $2S_K>10^{3363}$; the bound $a\le(\log N)^{2S_K}$ improves on the trivial bound $a<N$ only when
$\log N>7.7\cdot10^{3366}$ (\S\ref{sec:thmC}).

For Theorem~D let $L=\log N$. For a modulus $d$ and a real $y$ we compare the prime count $\Psi(y;d,N)$ with the local model
$M_N(y;d)$, where
\begin{gather*}
\Psi(y;d,N)=\sum_{\substack{1\le n\le\min(y,N-1)\\ n\equiv N\ (\mathrm{mod}\ d)}}\Lambda(n),\\
M_N(y;d)=\frac d{\varphi(d)}\frac N{\varphi(N)}\,\#\{k\ge1:\ 1\le N-kd\le y,\ (k,N)=1\},
\end{gather*}
and put
\begin{equation}\label{eq:intro-E}
\mathcal E'_N(Q)=\sum_{\substack{1\le d<Q\\(d,N)=1}}\ \max_{0\le y\le N}\bigl|\Psi(y;d,N)-M_N(y;d)\bigr|.
\end{equation}

\begin{introthm}{Theorem D}
Assume $\QRH(\theta)$ and Hypothesis $\RE(\Bwide,\theta)$ for a fixed $\theta<1$, together with Proposition~\ref{prop:vaughan} and the
classical inputs. Fix $0<a<1/5$, and choose the number $K$ of bands, their width, their exponents and the other parameters as in
\S\ref{sec:thmD}, the bands after $a$. Then, uniformly over even $N$,
\[
G(N)=\mathfrak S(N)N+O\bigl(L\,\mathcal E'_N(Ne^{-L^a/2})\bigr)+o(N).
\]
If, moreover, there are fixed $\varepsilon>0$ and $C_H$ such that, for every sufficiently large even $N$,
\begin{equation}\label{eq:intro-Ia}
(I'_a)\qquad\mathcal E'_N(Ne^{-L^a/2})\le C_HNL^{-1-\varepsilon},
\end{equation}
then $G(N)\sim\mathfrak S(N)N$, and every sufficiently large even $N$ is a sum of two primes.
\end{introthm}

The second assertion is a conditional implication: $(I'_a)$ is beyond known techniques and is not proved here, and Theorem~D is not a
present route to Goldbach's conjecture. The level $Ne^{-L^a/2}$ exceeds every fixed power $N^\nu$ with $\nu<1$. For general
sequences, distribution information of this kind does not by itself detect primes: Selberg's example above satisfies an analogue of
$(I'_a)$ at the same level, with the model $t/d$ in place of $M_N(y;d)$ (\S\ref{sec:thmD}). In Theorem~D the parity-sensitive input is
a cancellation estimate for a smoothed truncation of $\Lambda$ at the integers $N-p$, and it is deduced from Hypothesis~RE.

\subsection{What is not claimed}\label{ssec:intro-limits}
Nothing in this paper is unconditional. Each theorem rests on preprints that had not been refereed when this paper was written, and
Theorems~B--D also on Hypothesis~RE. If $\QRH(7/8)$ or one of the preprint statements that Theorem~A uses fails, Theorem~A says
nothing; if Hypothesis~RE fails for the band system that one of Theorems~B--D uses, that theorem says nothing. $\QRH(7/8)$ can fail
only if both \cite[Theorem~1.1]{QRH} and the proof announced in \cite{Alpoge} are wrong. No threshold in this
paper is claimed to be effective, and Theorem~A gives no rate. Theorems~B and~C are proved only for the dyadic
$x\in\mathcal X_N^\delta$, and they are statements about the sum over $a\in\mathcal A^N$: they give some $a$ for each large even $N$,
and nothing for an individual $a$. Since
$1\notin\mathcal A^N$, neither Theorem~B nor Theorem~C gives a representation of $N$ as a sum of two primes, and Theorem~A, which
concerns $\tau_k(N-p)$ with $k\ge3$, gives none either. We claim no result for $\mu(N-p)$ or
$\lambda(N-p)$. Hypothesis $(I'_a)$ is not proved; we know of no result that contradicts it, and \S\ref{sec:thmD} compares it with the
known irregularities of primes in progressions to large moduli.

\subsection{Prior work and credit}\label{ssec:credit}
The auxiliary band primes and the operator method behind Theorems~B--D come from OpenAI's preprint \cite{PD}, whose method builds on
the work of Helfgott and Radziwi{\l}{\l} \cite{HR} and its development by Pilatte \cite{Pil} and whose Theorem~3.1 is stated
for every function $F$ with $|F|\le1$ that is invariant under multiplication by the band primes, and from L\"u, Wang and Wu
\cite{LWW}, who adapted it to
$\sum_{p\le x}\mu(p+2)$. Guo \cite{Guo} carried these arguments over to the reflection $N-p$. Assuming that the arguments of
\cite[version~1, \S\S4.2--4.7 and (A.2)--(A.4)]{LWW} are correct as written and, for general $N$, a zero-free region for Dirichlet
$L$-functions close to the line $\Re s=1$, which any zero-free half-plane $\Re s>\theta$ with $\theta<1$ implies, he proves
$\sum_{p<N}\mu(N-p)=o(\pi(N))$ as $N\to\infty$ through the even integers, and the same for $\lambda$; version~2 adds the rate
$O(\pi(N)/\sqrt{\log\log N})$. When $\operatorname{rad}(N)\le(\log N)^{O(1)}$ he does not need the zero-free assumption; if the
proof announced in \cite{Alpoge} holds, it supplies that zero-free region for all large $N$. His proof
contains reflected minor- and major-arc estimates for the cofactor square \cite[version~2, Propositions~5.3 and~6.1 and
Theorem~6.13]{Guo}, and Hypothesis~RE asserts estimates of the same form. For bands of the type of Theorem~B he obtains such
estimates, under the same assumptions, with different parameters; for instance, in version~2 his bilinear variables are
$\exp((\log N)^{3/4})$-rough, and his bands are based on $\log N$ rather than on $\log x$. His major-arc estimate is proved for the
specific coefficients of his proof, not for the whole class in (RE2). The bands of Theorem~C, of polylogarithmic primes, lie below
the range of exponents that Guo treats, all of which exceed $1/10$; and each of his bands has reciprocal mass $\log2+o(1)$, while
the bands of Theorem~D have reciprocal mass tending to infinity.

The extraction of a band divisor $a=p_1\cdots p_K$ from a shifted value also appears at fixed shifts, in Jiang, Lau and L\"u
\cite{JLL} and in Hu, L\"u, Wang and Wu \cite{HLWW}. Theorem~A transfers the method of \cite{HLWW}, which rests on \cite{PD},
\cite{WDG} and Walsh's work \cite{Walsh}, from fixed shifts to the reflection; their Theorem~1.1 as stated does not imply it, since its
error term and threshold may depend on the shift. The divisor model, the auxiliary marks, the graph constructions and the final
assembly are those of \cite{PD}, \cite{WDG}, \cite{Walsh} and \cite{HLWW}; the arguments written here are the transfer lemmas of
\S\ref{sec:thmA} and their uniformity in $N$. For $k=2$ the reflected problem is classical, and \cite[Theorem~1.1]{ABL} gives a sharper
unconditional result, uniform in $N$; we claim nothing for $k=2$.
Elliott's Gaussian refinement of the asymptotic for $\sum_{p<n}2^{\omega(n-p)}$ was proved by Gorodetsky and Grimmelt
\cite[Theorem~1.1]{GG}. Under an Elliott--Halberstam hypothesis at a level above $1-1/k$, the asymptotic of Theorem~A follows by a
classical argument (\S\ref{sec:thmA}; for fixed shifts see \cite[\S1.1]{MRT}).

Read for the weight $\one_{\mathcal A^N}$, which depends on $N$ and vanishes at $1$ (Friedlander and Iwaniec take their weight to be $1$ at $1$ \cite[\S8]{FIent}), their generalised Hardy--Littlewood conjecture \cite[(12-1)--(12-2)]{FIent} predicts the
asymptotics of Theorems~B and~C. Li and Liu \cite[Theorem~1.1]{LL},
extending Chen \cite{Chen73}, state that every sufficiently large even $N$ is $p+rq$ with $p$ and $q$ prime and $r=1$ or a prime
$r\le q^{0.9}$; in Theorems~B and~C the cofactor $a$ is composite. Under zero-free half-plane hypotheses the exceptional set of binary
Goldbach has been bounded further \cite{PA,LiLiu2}. J.~Li and J.~Liu have posted a derivation of binary Goldbach for every large even
$N$ under the generalised Riemann hypothesis for Dirichlet $L$-functions together with a further hypothesis of theirs \cite{LiLiuCG}.
Gou, Wang and Xu derive
$G(N)=\mathfrak S(N)N+O_\varepsilon(N^{1-\omega_D+\varepsilon})$ for every even $N$ and every $\varepsilon>0$ from the generalised
Riemann hypothesis for Dirichlet $L$-functions and a ratios conjecture for primitive Dirichlet $L$-functions, which they assume
uniformly over all conductors with a power saving $\omega_D>0$ in the error term \cite[Theorem~1.1 and Hypothesis~1.1]{GWX}. If the
proof announced in \cite{Alpoge} holds, the first of these derivations rests on the further hypothesis of Li and Liu alone, and the
second on the ratios conjecture alone.

Conditional reductions of binary Goldbach of a related kind are known. Continuing work of Pan \cite{Pan82}, Huang and Li show that the
Elliott--Halberstam conjecture for the primes at level $N^{\theta_{\mathrm{HL}}}(\log N)^{12+\epsilon}$, together with its variant twisted by the
M\"obius function at level $N^{1-\theta_{\mathrm{HL}}}$, for some fixed $0<\theta_{\mathrm{HL}}<1$, implies that every sufficiently large even integer is a sum of
two primes, and remark that their hypotheses are needed only for the residue class $N\bmod q$ \cite[Theorem~1, Corollary~1 and the
remark after it]{HL}. An analogous result for twin primes is due to Murty and Vatwani \cite{MV}. Theorem~D differs in its levels and in
the form of its inputs. Where Huang and Li fix $\theta_{\mathrm{HL}}<1$, the distribution hypothesis $(I'_a)$ is at the level $Ne^{-L^a/2}$, which eventually
exceeds $N^\nu$ for every fixed $\nu<1$, but asks only for a saving $L^{-1-\varepsilon}$ against the exact local model $M_N(y;d)$. Its
M\"obius-twisted input is one smoothed combination of M\"obius sums at moduli below $\exp(L^a)$, deduced from Hypothesis~RE rather
than assumed. \S\ref{sec:thmD} also compares Theorem~D with the asymptotic sieves of Bombieri \cite{Bombieri76} and of Friedlander and
Iwaniec \cite{FI98}, and with \cite{Ford05}.

We found no earlier statement of Theorems~A--D in the literature we searched.

\subsection{Organisation}\label{ssec:intro-org}
\S\ref{sec:hyp} states the zero-free half-plane, the preprint inputs, the band systems and Hypothesis~RE, and the classical inputs, with
a table of which theorem uses which. \S\ref{sec:thmA} proves Theorem~A, \S\ref{sec:thmB} Theorem~B, and \S\ref{sec:thmC} Theorem~C,
by the changes that polylogarithmic bands require in the proof of Theorem~B. \S\ref{sec:thmD} proves Theorem~D, the conditional
reduction. Appendix~\ref{app:contracts} restates the numbered statements of the preprints that are used, with their versions, and
Appendix~\ref{app:poly} records how the band scale enters estimates of the kind that Hypothesis~RE asserts for polylogarithmic bands,
as evidence for $\RE(\Bpoly,7/8)$; it is a census of uses, not a proof.

%% file: sec2_hypotheses.tex
\makeatletter
\@ifundefined{hypothesisRE}{\theoremstyle{plain}\newtheorem*{hypothesisRE}{Hypothesis $\mathrm{RE}(\mathfrak B,\theta)$}}{}
\makeatother
\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\RE}{\mathrm{RE}}
\providecommand{\Bexp}{\mathfrak B_{\mathrm{exp}}}
\providecommand{\Bpoly}{\mathfrak B_{\mathrm{poly}}}
\providecommand{\Bwide}{\mathfrak B_{\mathrm{wide}}}
\providecommand{\Qsgn}{Q^{\mathrm{sgn}}_Y}
\providecommand{\Qmaj}{Q^{(N),\mathrm{maj}}_Y}
\providecommand{\fN}{\mathfrak N}
\providecommand{\TT}{\mathbb T}
\providecommand{\one}{\mathbf 1}
\providecommand{\cpoly}{c_{\mathrm{poly}}}

\section{Hypotheses, inputs and notation}\label{sec:hyp}

Every result of this paper is conditional, and this section states every premise. There are two kinds. The first are statements
from recent preprints, none of which had been refereed when this paper was written: a zero-free half-plane for Dirichlet
$L$-functions, $\QRH(7/8)$, asserted in \cite{QRH} (it would also follow from the result announced in \cite{Alpoge};
\S\ref{ssec:qrh}), and numbered statements of \cite{PD}, \cite{WDG},
\cite{Walsh}, \cite{HLWW} and \cite{LWW} (\S\ref{ssec:preprints}).
The second is Hypothesis $\RE(\mathfrak B,\theta)$ of \S\ref{ssec:RE}, which we formulate ourselves: a pair of reflected minor- and
major-arc estimates for a determinant square of L\"u, Wang and Wu \cite{LWW}, at three systems $\mathfrak B$ of auxiliary prime
bands. Hypothesis RE is not proved in this paper, and no proof of it is in print.

If $\QRH(7/8)$ or one of the inputs of \S\ref{ssec:preprints} that Theorem~A uses fails, Theorem~A says nothing. If Hypothesis RE
fails for the band system that one of Theorems~B, C and~D uses, that theorem says nothing. In Theorems~B--D the zero-free half-plane enters only through the major-arc half (RE2) of Hypothesis RE.
Table~\ref{tab:inputs} in \S\ref{ssec:table} lists which theorem uses which input.

\begingroup\dimen0=5\baselineskip\vskip0pt plus\dimen0\penalty-100\vskip0pt plus-\dimen0\vskip\dimen0\penalty9999\vskip-\dimen0
\vskip0pt\endgroup
\subsection{The zero-free half-plane}\label{ssec:qrh}

\begin{definition}\label{def:qrh}
For a real number $\theta<1$, $\QRH(\theta)$ is the statement: for every integer $q\ge1$ and every Dirichlet character $\chi$ modulo $q$,
$L(s,\chi)\ne0$ for $\Re s>\theta$. (For $q=1$ this includes $\zeta(s)$; the pole of $L(s,\chi)$ at $s=1$ for principal $\chi$ is
allowed.)
\end{definition}

Theorem~1.1 of the preprint \cite{QRH} asserts $\QRH(7/8)$. That preprint has not been refereed, and we use $\QRH(7/8)$, and in
Theorems~B and~D $\QRH(\theta)$ for a fixed $\theta<1$, as a hypothesis.
On 20 November 2026 L.~Alp\"oge announced a proof, formalised in Lean, of the Riemann hypothesis and of the generalised Riemann
hypothesis for Dirichlet $L$-functions \cite{Alpoge}. The generalised Riemann hypothesis for Dirichlet $L$-functions implies
$\QRH(\theta)$ for every $\theta\in[1/2,1)$, so $\QRH(7/8)$ has a second source. We have not checked the announced proof, and it has
not been refereed; we keep $\QRH(\theta)$ as a hypothesis, and no proof in this paper uses the announcement.
If $\theta\le\theta'<1$, then $\QRH(\theta)$ implies $\QRH(\theta')$. Each theorem is stated with the exponent its proof uses:
Theorems~A and~C under $\QRH(7/8)$, the case asserted in \cite{QRH}, and Theorems~B and~D under $\QRH(\theta)$ for an arbitrary
fixed $\theta<1$, which includes the case $\theta=7/8$. In the proof of Theorem~A, $\QRH(7/8)$ is used only through the estimates
of \S\ref{ssec:A-arith}.

\subsection{Inputs from preprints}\label{ssec:preprints}

\emph{Theorem~A} uses the following statements; Appendix~\ref{app:contracts} lists each one with its quantifiers.
\begin{itemize}
\item From \cite{PD} (version of 24 September 2026): Lemmas~2.1--2.6; Theorem~3.1 with the part of its proof in \S\S3--4, namely
  Lemmas~3.2--3.4, Proposition~4.1 and equations (3.12)--(4.64), applied to bands from which the primes dividing $N$ are deleted
  (\S\ref{sec:thmA} checks that \cite[\S\S3--4]{PD} use the bands only through properties that such subsets inherit).
\item From \cite{WDG} (version of 24 September 2026): Lemma~2.9, Definitions~3.1--3.3, Lemmas~3.4 and~3.6--3.10, Theorem~3.5
  and Theorem~4.1. Theorem~3.5 is printed for a polylogarithmic displacement; its extension is proved in
  \S\ref{sec:thmA}.
\item From \cite{Walsh} (arXiv version~1, whose numbering version~2 of 12 November 2026 keeps): Lemmas~2.1--2.3, 5.2, 6.2 and~7.1,
  and the definitions (7.1)--(7.14). For bands from which the primes dividing $N$ are deleted, Lemma~2.3 is used through its proof.
\item From \cite{HLWW} (arXiv version~1): Lemmas~2.1--2.2, the divisor progression estimate (3.2), the finite-convolution algebra of
  \S\S3 and~5, and the selection and damping-removal arguments of \S\S5--6, with the constants of (2.7).
\end{itemize}
The main fixed-shift theorems of these four papers are not used at the shift $-N$; where a proof is transferred to the reflection, the
transfer is written out in \S\ref{sec:thmA}. Theorem~A does not use \cite{LWW}.

\emph{Theorems~B, C and~D} use from \cite{LWW} (arXiv version~1, whose numbering is used throughout) the following identity, a form of Vaughan's identity on $Z$-sifted integers, and
Theorem~D also uses the Bombieri--Vinogradov bound for $\mu$ in the form quoted in \cite[(3.1)]{LWW} (Lemma~\ref{lem:BVmu});
the other arguments of \cite{LWW} that \S\S\ref{sec:thmB}--\ref{sec:thmD} adapt are written out there. We copy it with the notation
of \cite[(2.1)]{LWW}.

\begin{proposition}[{\cite[Proposition~2.1]{LWW}}]\label{prop:vaughan}
Let $x\ge2$, and put $L=\log x$, $Z=\exp(L^{0.24})$, $U=V=x^{1/5}$ and $R_Z(n)=\one_{P^-(n)>Z}$, with the convention $P^-(1)=\infty$, so
that $R_Z(1)=1$. Put $c_V(r)=\sum_{\ell\mid r,\ \ell>V}\Lambda(\ell)$. If $F$ is bounded on $(x,2x]$, then
\[
\sum_{x<n\le2x}\Lambda(n)F(n)=T_1(F)-T_2(F)+T_3(F)+O\bigl(\|F\|_\infty Z\bigr),
\]
where $\|F\|_\infty=\max_{x<n\le2x}|F(n)|$ and
\begin{align*}
T_1(F)&=\sum_{d\le U}\mu(d)R_Z(d)\sum_{x<dk\le2x}R_Z(k)(\log k)F(dk),\\
T_2(F)&=\sum_{\substack{d\le U\\ \ell\le V}}\mu(d)\Lambda(\ell)R_Z(d\ell)\sum_{x<d\ell k\le2x}R_Z(k)F(d\ell k),\\
T_3(F)&=\sum_{\substack{d>U,\ r>V\\ x<dr\le2x}}\mu(d)R_Z(d)c_V(r)R_Z(r)F(dr).
\end{align*}
\end{proposition}

The proof in \cite{LWW} multiplies Vaughan's identity, valid for $n>V$, by $R_Z(n)F(n)$, uses $R_Z(dk)=R_Z(d)R_Z(k)$, and bounds by
$O(\|F\|_\infty Z)$ the prime powers $p^j\in(x,2x]$ with $p\le Z$, which $R_Z$ removes. We call $T_1$ and $T_2$ the Type~I sums and
$T_3$ the Type~II sum, as in \cite{LWW}.

\begin{remark}[Type~I forms]\label{rem:typeI-forms}
Put $\gamma_q=\sum_{u\ell=q,\ u\le U,\ \ell\le V}\mu(u)\Lambda(\ell)$, so that $|\gamma_q|\le\log q$. Grouping $q=d\ell$ gives
$T_2(F)=\sum_{q\le x^{2/5},\,R_Z(q)=1}\gamma_q\sum_{x<qk\le2x}R_Z(k)F(qk)$, and $q$, $k$ are odd because $Z>2$. In $T_1(F)$ write
$\log k=\log(qk)-\log q$ and remove $\log(qk)$ by partial summation in the upper endpoint. Then both Type~I sums are controlled,
at the cost of a factor $O(L)$, by sums $\sum_{q\le x^{2/5}}\gamma'_q\sum_{x<qk\le y}R_Z(k)F(qk)$ with $y\in(x,2x]$, $q$ odd and
$Z$-rough, and $|\gamma'_q|\le L$; so a bound for these sums that is uniform in the upper endpoint $y$ bounds both Type~I sums
\cite[proof of Proposition~3.1]{LWW}.
\end{remark}

Proposition~3.1 of \cite{LWW} is not used as stated: it concerns $\mu(n+2)$ with a band weight, and its proof is the template for the
Type~I estimates of \S\S\ref{ssec:B-typeI} and~\ref{ssec:D-typeI}, which we write out. Propositions~4.2 and~5.3 of \cite{LWW} are the
models for Hypothesis RE (Remark~\ref{rem:RE-LWW}) and are not used otherwise.

\subsection{Band systems and Hypothesis RE}\label{ssec:RE}

\subsubsection*{Common data}
Throughout this subsection $N$ is even and $x$ is a real number of the form $x=2^{-j}N$ with $j\ge1$ an integer. We put $L_x=\log x$,
$Z=\exp(L_x^{0.24})$ and $R_Z(n)=\one_{P^-(n)>Z}$ as in Proposition~\ref{prop:vaughan}; we write $L_x$ rather than $L$ so that the
hypothesis reads the same in every section. The Type~II variables run over $m\in(M,2M]$ and $n\in(\fN,2\fN]$ with real
$M,\fN\ge x^{1/5}/2$, and $X:=M\fN$.

Fix, once and for all, a smooth $\eta\colon(0,\infty)\to[0,1]$ supported in $[1,4]$ with $\sum_{k\in\mathbb Z}\eta(u/2^k)=1$ for every
$u>0$ (for instance $\eta(u)=\rho(u)-\rho(u/2)$ with $\rho$ smooth, nondecreasing, $\rho=0$ on $(0,1]$ and $\rho=1$ on $[2,\infty)$),
and a real $\psi_1\in C_c^\infty(\mathbb R)$ with $\psi_1=1$ on $[-4,4]$ \cite[(4.9)]{LWW}. The mark scale $Y$ runs over $2^{\mathbb Z}$.

\subsubsection*{The precision chain}
\begin{definition}\label{def:chain}
Let $A>0$ and $C>0$. A pair $(E_0,K)$ is \emph{admissible for $(A,C)$} if $E_0$ is real with $E_0>A+4C+2$ and $K$ is an integer with
$K>200(E_0+8)$. We then put
\[
G:=E_0+5,\qquad A_0:=\lceil G+4\rceil,
\]
so that $K>200(G+3)$.
\end{definition}

Here $A$ is the precision of the estimates, $C$ the exponent in the coefficient bound $L_x^C$, and $A_0$ the exponent of the
major arcs below. The choices $E_0>A+4C+2$, $G=E_0+5$, $A_0>G+3$ and $K>200(G+3)$, made in this order and independently of the band
exponents, are those of \cite[\S\S4.4--4.7 and~5.3]{LWW}; Definition~\ref{def:chain} fixes $A_0=\lceil G+4\rceil$.

\subsubsection*{The three band systems}
\begin{definition}\label{def:bands}
Let $A,C>0$ and let $(E_0,K)$ be admissible for $(A,C)$. A \emph{band system} with $K$ bands assigns to each large $x$ sets
$\mathcal P_1,\dots,\mathcal P_K$ of primes, given below in terms of $L_x$. Its \emph{puncturing} at the even integer $N$ is
\[
\mathcal P_i^N:=\{p\in\mathcal P_i:\ p\nmid N\},\qquad V_i^N:=\sum_{p\in\mathcal P_i^N}\frac1p,\qquad
\mathcal A^N:=\{p_1\cdots p_K:\ p_i\in\mathcal P_i^N\ (1\le i\le K)\}.
\]
A \emph{datum for $\mathfrak B$ at $(A,C)$} is $(E_0,K)$ together with the band parameters of one of the following.
\begin{itemize}
\item[$\Bexp$:] fixed exponents $1/10<a_1<\dots<a_K<1/5$, and
  $\mathcal P_i=\{p:\ \exp(L_x^{a_i})<p\le\exp(2L_x^{a_i})\}$.
\item[$\Bpoly$:] a fixed $\varepsilon_\sharp>0$ and a fixed real $c_1>\cpoly$, where, with
  \begin{gather*}
  C^\sharp:=2K+3A_0+4,\qquad b_\sharp:=2C^\sharp+2E_0+15,\qquad h_\sharp:=C^\sharp+E_0+4,\\
  \varkappa:=2.02K+2G+A+4C+3A_0+2+\varepsilon_\sharp,\\
  \Gamma^{\mathrm{LWW}}:=A+\max\bigl(C_1^{\mathrm{LWW}},C_3^{\mathrm{LWW}},C_4^{\mathrm{LWW}}+3A_0\bigr)+1,\\
  \cpoly:=\max\bigl\{5+h_\sharp b_\sharp,\ \varkappa,\ 4K+6A_0+2G+2,\ G+3A_0+2,\ \Gamma^{\mathrm{LWW}},\
  80(A+20A_0+2C+15)\bigr\};
  \end{gather*}
  then $c_i:=5^{i-1}c_1$ and $\mathcal P_i=\{p:\ L_x^{c_i}<p\le L_x^{2c_i}\}$. Here $C_1^{\mathrm{LWW}}$ is the exponent called $C_1$
  in the proof of \cite[Lemma~4.1]{LWW}, which depends only on the coefficient-size exponent, and $C_3^{\mathrm{LWW}}$,
  $C_4^{\mathrm{LWW}}$ are the fixed exponents called $C_3$, $C_4$ in \cite[(4.74) and~(4.76)]{LWW}, which depend on the coefficient
  bounds; no numerical values for them are printed there. The system $\Bpoly$ is used only with $\theta=7/8$.
\item[$\Bwide$:] a fixed $g'$ with $0<g'\le1/(40K)$ and fixed exponents with
  \[
  \frac1{10}<a_1,\qquad a_{i+1}-a_i\ge2g'\ \ (1\le i<K),\qquad a_K+g'<\frac15,
  \]
  and $\mathcal P_i=\{p:\ \exp(L_x^{a_i})<p\le\exp(L_x^{a_i+g'})\}$.
\end{itemize}
\end{definition}

\begin{remark}\label{rem:bands}
(i) In each system the bands are pairwise disjoint for large $x$, and every band prime is odd and lies below $Z$. Band primes exceed
every fixed power of $L_x$ for $\Bexp$ and $\Bwide$, and exceed $L_x^{c_1}$ for $\Bpoly$. By construction no band prime divides $N$;
we call this convention \textup{(G1)}.

(ii) Let $N$ be even and $x=2^{-j}N$ with $N\le xL_x$. For large $x$ this holds at every triple of $\mathcal R_{\delta_0}(N)$,
with $\delta_0$ fixed, and of $\mathcal R_{\mathrm{wide}}(N)$ (Definition~\ref{def:range}), at the scales $x\in\mathcal X_N^\delta$
of Theorems~B and~C, and on the blocks of \S\ref{ssec:D-blocks}. Then $\omega(N)\le\log N/\log2\le(L_x+\log L_x)/\log2\le2L_x$ for
large $x$, and, uniformly in such $N$, Mertens' theorem gives $V_i^N=\log2+o(1)$ for
$\Bexp$; $V_i^N=\log2+O(1/(c_1\log L_x))$ for $\Bpoly$; and
$V_i^N=g'\log L_x+O(L_x^{-a_i})+O(\omega(N)e^{-L_x^{a_i}})$ for $\Bwide$. In particular $\prod_iV_i^N=L_x^{o(1)}$ in every case,
and $\prod_iV_i^N\asymp_K1$ for $\Bexp$ and $\Bpoly$.

(iii) For $\Bpoly$, $S_K:=c_1+\dots+c_K=c_1(5^K-1)/4$ and every $a\in\mathcal A^N$ satisfies $L_x^{S_K}<a\le L_x^{2S_K}$. Since
$h_\sharp b_\sharp>2(C^\sharp)^2>8K^2$, the condition $c_1>\cpoly$ gives $c_1>8K^2$. It also gives $c_1>G+3A_0+2>A+7$ and
$c_1>A_0+1$. So the conditions $c_1>2$, $c_1\ge A+7$ and $c_{i+1}>2c_i$ that the deduction in \S\ref{ssec:C-deduction} uses
hold for every datum of $\Bpoly$. The entry
$80(A+20A_0+2C+15)$ is $80(1+2A_{\mathrm s})$ at the least value $2A_{\mathrm s}=A+20A_0+2C+14$ of the threshold $A_{\mathrm s}$ of
Appendix~\ref{app:poly}, and its factor $80$ is tied to $\theta=7/8$; Appendix~\ref{app:poly} explains how each entry of $\cpoly$
arises.

(iv) For $\Bwide$ the masses $V_i^N$ grow like $g'\log L_x$, and the bands lie in $(\exp(L_x^{1/10}),\exp(L_x^{1/5}))$.
\end{remark}

\subsubsection*{Coefficients and ranges}
\begin{definition}\label{def:coeff}
Let $C,B>0$. A sequence $\alpha=(\alpha_m)$ of complex numbers is in $\mathcal C_N(M)$ if, for some interval $I\subseteq(M,2M]$, it is
supported on the integers $m\in I$ with $R_Z(m)=1$ and $(m,N)=1$, and satisfies $|\alpha_m|\le L_x^C$; similarly for
$\mathcal C_N(\fN)$. It is in $\mathcal C^\mu_N(M;B)$ if
\[
\alpha_m=\mu(m)R_Z(m)\one_{(m,N)=1}\one_I(m)\,m^{iv}
\]
for an interval $I\subseteq(M,2M]$ and a real $v$ with $|v|\le L_x^{2B}$. The support condition $(m,N)=1$ is convention
\textup{(G2)}.
\end{definition}

\begin{definition}\label{def:range}
Let $N$ be even. For a fixed $\delta_0\in(0,1)$, the range $\mathcal R_{\delta_0}(N)$ is the set of triples $(x,M,\fN)$ with
$x=2^{-j}N$ for an integer $j\ge1$, real $M,\fN\ge x^{1/5}/2$, and $X=M\fN$ satisfying
\[
x/5<X<\min(3x,N)\qquad\text{and}\qquad X\ge\delta_0N.
\]
The range $\mathcal R_{\mathrm{wide}}(N)$ is defined in the same way with $X\ge\delta_0N$ replaced by $N/X\le L_x^{1/40}$.
\end{definition}

\subsubsection*{The two squares}
\begin{definition}\label{def:squares}
Let a datum for $\mathfrak B$ at $(A,C)$ be given, let $N$ be even, $(x,M,\fN)$ as above, $Y\in2^{\mathbb Z}$, and
$\alpha=(\alpha_m)$, $\beta=(\beta_n)$ complex sequences supported on $(M,2M]$ and $(\fN,2\fN]$ respectively. For
$h\in\mathbb Z\smallsetminus\{0\}$ put
\[
S_Y(h):=\sum_{a\in\mathcal A^N}\eta(a/Y)\sum_{\substack{m,n\ge1\\ N-mn=ah}}\alpha_m\beta_n ,
\]
and define the \emph{signed square}
\begin{align*}
\Qsgn&:=\Bigl(\prod_{i=1}^KV_i^N\Bigr)^{-2}\sum_{h\in\mathbb Z\smallsetminus\{0\}}|S_Y(h)|^2\\
&=\Bigl(\prod_{i=1}^KV_i^N\Bigr)^{-2}\sum_{a,b\in\mathcal A^N}\eta\Bigl(\frac aY\Bigr)\eta\Bigl(\frac bY\Bigr)
\sum_{\substack{m,n,r,s\ge1\\ (N-mn)/a=(N-rs)/b\in\mathbb Z\smallsetminus\{0\}}}\alpha_m\overline{\alpha_r}\beta_n\overline{\beta_s}.
\end{align*}
With the torus $\TT=\mathbb R/\mathbb Z$, $\|\cdot\|$ the distance to the nearest integer and $e(t)=e^{2\pi it}$, put
\[
\mathfrak M_1:=\bigcup_{1\le k\le L_x^{A_0}}\ \bigcup_{\substack{h\bmod k\\(h,k)=1}}\bigl\{\varphi\in\TT:\ \|\varphi-h/k\|\le2L_x^{A_0}/Y\bigr\},
\qquad
\mathfrak M_N:=\{\varphi\in\TT:\ N\varphi\in\mathfrak M_1\},
\]
with $A_0$ from Definition~\ref{def:chain}, and for integers $t$
\[
H_N(t;a,b):=\psi_1\Bigl(\frac t{NY}\Bigr)\int_{\mathfrak M_N}e\bigl(\varphi\,(t-N(b-a))\bigr)\,d\varphi .
\]
The \emph{reflected major-arc model} is
\[
\Qmaj:=\Bigl(\prod_{i=1}^KV_i^N\Bigr)^{-2}\sum_{a,b\in\mathcal A^N}\eta\Bigl(\frac aY\Bigr)\eta\Bigl(\frac bY\Bigr)
\sum_{m,n,r,s\ge1}\alpha_m\overline{\alpha_r}\beta_n\overline{\beta_s}\,H_N(bmn-ars;a,b).
\]
In both squares the pairs $(a,b)$ with a common prime factor are included.
\end{definition}

\begin{lemma}\label{lem:kernel}
\textup{(i)} For every integer $t$,
\[
H_N(t;a,b)=\psi_1\Bigl(\frac t{NY}\Bigr)\,\one_{N\mid t}\int_{\mathfrak M_1}e\bigl(\varphi\,(t/N-b+a)\bigr)\,d\varphi .
\]
\textup{(ii)} If $(a,b)=1$, the integers $m,n,r,s$ are odd and $N$ is even, then $(N-mn)/a=(N-rs)/b\in\mathbb Z\smallsetminus\{0\}$
if and only if
\begin{equation}\label{eq:det}
bmn-ars=-N(a-b).
\end{equation}
\end{lemma}

\begin{proof}
(i) Let $\widetilde{\mathfrak M}_1\subset[0,1)$ represent $\mathfrak M_1$. Then $\mathfrak M_N$ is represented by the disjoint union of
the sets $(\widetilde{\mathfrak M}_1+j)/N$, $0\le j<N$. For an integer $u$,
$\int_{\mathfrak M_N}e(\varphi u)\,d\varphi=N^{-1}\sum_{0\le j<N}e(ju/N)\int_{\widetilde{\mathfrak M}_1}e(\varphi'u/N)\,d\varphi'$,
which is $\one_{N\mid u}\int_{\mathfrak M_1}e(\varphi'u/N)\,d\varphi'$, since for $N\mid u$ the integrand is $1$-periodic. Take
$u=t-N(b-a)$; then $N\mid u$ if and only if $N\mid t$, and $u/N=t/N-b+a$.

(ii) If both quotients equal $h\ne0$, then $b(N-mn)=a(N-rs)$, which is \eqref{eq:det}. Conversely, \eqref{eq:det} says
$b(N-mn)=a(N-rs)$; since $(a,b)=1$, $a\mid N-mn$ and $b\mid N-rs$, and the two quotients are equal. They are nonzero because
$N-mn$ is odd.
\end{proof}

Since the coefficients of Definition~\ref{def:coeff} are supported on $Z$-rough, hence odd, integers, Lemma~\ref{lem:kernel}(ii)
applies to every pair of coprime marks in $\Qsgn$.

\begin{remark}[The model at the shift $+2$]\label{rem:RE-LWW}
L\"u, Wang and Wu define the corresponding quantities $Q_Y$ and $Q_Y^{\mathrm{maj}}$ for the shifted values $mn+2$ in place of the
reflected values $N-mn$ \cite[(4.5) and~(4.9)]{LWW}, with unpunctured bands. Replacing $mn+2$ by $N-mn$ turns their determinant
equation $bmn-ars=2(a-b)$ into \eqref{eq:det} and their kernel $H_{-2}$ into $H_N$. Their Proposition~4.2 bounds $Q_Y-Q_Y^{\mathrm{maj}}$
and their Proposition~5.3 bounds $Q_Y^{\mathrm{maj}}$. In $\Qsgn$ the common quotient $h$ runs over all nonzero integers, since
$N-mn$ need not be positive for $m$, $n$ in a dyadic box.
\end{remark}

\subsubsection*{The hypothesis}
\begin{hypothesisRE}
Let $\mathfrak B$ be one of $\Bexp$, $\Bpoly$, $\Bwide$, and let $\theta<1$, with $\theta=7/8$ if $\mathfrak B=\Bpoly$. Let $A,C,B>0$
be fixed, let a datum for $\mathfrak B$ at $(A,C)$ be fixed (Definitions~\ref{def:chain} and~\ref{def:bands}), and, if
$\mathfrak B\ne\Bwide$, let $\delta_0\in(0,1)$ be fixed. Then there are $x_0$ and $C_0$ such that, for every even $N$, every
$(x,M,\fN)$ in $\mathcal R_{\delta_0}(N)$ (or in $\mathcal R_{\mathrm{wide}}(N)$ if $\mathfrak B=\Bwide$) with $x\ge x_0$, and every
$Y\in2^{\mathbb Z}$, the following hold.
\begin{itemize}
\item[\textup{(RE1)}] \textup{(Reflected minor arcs.)} For all $\alpha\in\mathcal C_N(M)$ and $\beta\in\mathcal C_N(\fN)$,
\[
\bigl|\Qsgn-\Qmaj\bigr|\le C_0\,XY\,L_x^{-A}.
\]
\item[\textup{(RE2)}] \textup{(Reflected major arcs.)} If $\QRH(\theta)$ holds, then for all $\alpha\in\mathcal C^\mu_N(M;B)$ and
$\beta\in\mathcal C_N(\fN)$,
\[
\bigl|\Qmaj\bigr|\le C_0\,XY\,L_x^{-A}.
\]
\end{itemize}
The numbers $x_0$ and $C_0$ may depend on $A$, $C$, $B$, the datum, $\delta_0$ (if present), $\theta$, $\eta$ and $\psi_1$, but not
on $N$, $x$, $M$, $\fN$, $Y$, $v$, the intervals or the coefficients. They need not be effective.
\end{hypothesisRE}

\begin{remark}\label{rem:RE-use}
(i) \emph{How RE is used.} Theorems~B--D use Hypothesis RE only through the consequence
$|\Qsgn|\le2C_0\,XY\,L_x^{-A}$ of (RE1) and (RE2), for $\alpha\in\mathcal C^\mu_N(M;B)$ and $\beta\in\mathcal C_N(\fN)$. Theorems~B
and~C apply it with $C=2$ and $A=2A'+4$, where $A'$ is their target precision (\S\S\ref{ssec:B-typeII} and~\ref{ssec:C-deduction}),
and Theorem~D with $C=1$ and $A=D_*>18$ (\S\ref{ssec:D-typeII}).

(ii) \emph{Where $\QRH(\theta)$ enters.} (RE2) is formulated as a consequence of $\QRH(\theta)$, and (RE1) involves no zero-free
region. In the proofs of Theorems~B--D, $\QRH(\theta)$ is used nowhere else. If the proof announced in \cite{Alpoge} holds, the
antecedent of (RE2) is true for every $\theta\in[1/2,1)$, so that for such $\theta$ (RE2) asserts its major-arc bound outright;
Hypothesis~RE remains unproved (part~(v)).

(iii) \emph{Normalisation.} $\Qsgn\ge0$. Replacing $\beta$ by $\beta/c$ with $c>0$ multiplies $\Qsgn$ and $\Qmaj$ by $c^{-2}$, and
likewise for $\alpha$. So if $|\beta_n|\le c\,L_x^C$ for a fixed $c\ge1$, (RE1) and (RE2) applied to $(\alpha,\beta/c)$ give the same
bounds for $(\alpha,\beta)$ with $c^2C_0$ in place of $C_0$. In (RE1) a sequence $\alpha$ with $|\alpha_m|\le c\,L_x^C$ may be rescaled
in the same way, at a further factor $c^2$. A sequence in $\mathcal C^\mu_N(M;B)$ satisfies $|\alpha_m|\le1$ and is not rescaled.

(iv) \emph{Uniformity in $N$.} Hypothesis RE is stated uniformly over all even $N$, including those with many small prime factors.
Under the puncturing (G1) and the support condition (G2), every mark and every Type~II variable is a unit modulo $N$.

(v) \emph{Status.} Hypothesis RE is a statement of ours. It is not proved in this paper, and no proof of it is in print;
\S\ref{ssec:credit} describes the earlier work closest to it. For $\Bpoly$, Appendix~\ref{app:poly}
records how the band scale enters estimates of this kind, as evidence for $\RE(\Bpoly,7/8)$; that record is a census of uses,
not a proof.
\end{remark}

\subsection{Classical inputs}\label{ssec:classical}

We use the following results from the literature in the forms stated.

\begin{lemma}[Bombieri--Vinogradov; {\cite[Theorem~18.9, display (18.11)]{Ko}}]\label{lem:BV}
Fix $A\ge0$. For $x\ge2$ and $1\le Q\le x^{1/2}/(\log x)^{A+3}$,
\[
\sum_{q\le Q}\ \max_{y\le x}\ \max_{(a,q)=1}\Bigl|\pi(y;q,a)-\frac{\operatorname{li}(y)}{\varphi(q)}\Bigr|\ll_A\frac x{(\log x)^{A+1}},
\qquad \operatorname{li}(y)=\int_2^y\frac{dt}{\log t}.
\]
\end{lemma}

This is due to Bombieri \cite{Bombieri65} and A.~I.~Vinogradov \cite{Vinogradov65}; the proof gives no effectively computable implied
constant \cite[\S7, p.~57]{Bombieri74}.
Applied with $\max(A-1,0)$ in place of $A$ and restricted to $2\le z\le H$, it gives, for
every $A>0$, $H\ge2$ and $Q\le H^{1/2}(\log H)^{-\max(A,1)-2}$,
\[
\sum_{m\le Q}\ \max_{(c,m)=1}\ \max_{2\le z\le H}\Bigl|\pi(z;m,c)-\frac{\operatorname{li}(z)}{\varphi(m)}\Bigr|\ll_A H(\log H)^{-A},
\]
the form used in \S\ref{ssec:B-typeI}.

The next two statements are the M\"obius analogue and its divisor-weighted form; with Proposition~\ref{prop:vaughan} and
Lemma~\ref{lem:rankin} below they are the inputs of the Type~I estimate in \S\ref{ssec:D-typeI}, and they are not part of
Hypothesis RE.

\begin{lemma}[{\cite[(3.1)]{LWW}}]\label{lem:BVmu}
For every $A>0$ there is $B=B(A)>0$ such that, for $x\ge2$,
\[
\sum_{q\le x^{1/2}(\log x)^{-B}}\ \max_{(a,q)=1}\ \max_{y\le x}\ \Bigl|\sum_{\substack{n\le y\\ n\equiv a\ (\mathrm{mod}\ q)}}\mu(n)\Bigr|
\ll_A\frac x{(\log x)^A}.
\]
\end{lemma}

\begin{lemma}\label{lem:BVmu-weighted}
For every integer $j\ge0$ and every $P>0$ there is $B=B(P,j)$ such that, for $y\ge2$,
\[
\sum_{q\le y^{1/2}(\log y)^{-B}}\tau(q)^j\ \max_{(c,q)=1}\ \max_{z\le y}\ \Bigl|\sum_{\substack{n\le z\\ n\equiv c\ (\mathrm{mod}\ q)}}\mu(n)\Bigr|
\ll_{P,j}y(\log y)^{-P}.
\]
\end{lemma}

\begin{proof}
This is the argument of \cite[\S3]{LWW} for $j=1$. Let $E(q)$ denote the double maximum, so that $E(q)\le y/q+1$, and let
$Q=y^{1/2}(\log y)^{-B}$. By Cauchy's inequality,
\[
\Bigl(\sum_{q\le Q}\tau(q)^jE(q)\Bigr)^2\le\Bigl(\sum_{q\le Q}E(q)\Bigr)\Bigl(\sum_{q\le Q}\tau(q)^{2j}\Bigl(\frac yq+1\Bigr)\Bigr)
\ll_j\Bigl(\sum_{q\le Q}E(q)\Bigr)\,y(\log y)^{4^j},
\]
using $\sum_{q\le Q}\tau(q)^{2j}/q\ll_j(\log Q)^{4^j}$ and $\sum_{q\le Q}\tau(q)^{2j}\ll_jQ(\log Q)^{4^j-1}$. Lemma~\ref{lem:BVmu} with
$A=2P+4^j$ and $B=B(2P+4^j)$ bounds the first factor by $y(\log y)^{-2P-4^j}$.
\end{proof}

\begin{lemma}[Rankin]\label{lem:rankin}
Let $v_0\ge1$ be an integer and $0<\sigma<1$. For $E\ge1$ and $y\ge1$,
\[
\sum_{\substack{e>E\\ e\mid v_0^\infty}}\frac1e\le E^{-\sigma}\prod_{p\mid v_0}\bigl(1-p^{\sigma-1}\bigr)^{-1},\qquad
\#\{e\le y:\ e\mid v_0^\infty\}\le y^{\sigma}\prod_{p\mid v_0}\bigl(1-p^{-\sigma}\bigr)^{-1}.
\]
\end{lemma}

\begin{proof}
Bound $\one_{e>E}\le(e/E)^\sigma$ and $\one_{e\le y}\le(y/e)^\sigma$, and sum over all $e\mid v_0^\infty$ by the Euler product.
\end{proof}

In \S\ref{ssec:D-typeI} the terms are grouped by their modulus before Lemma~\ref{lem:BVmu-weighted} is applied; each modulus arises
from at most a fixed power of the divisor function many terms, which is why the weighted form is needed. This is the grouping of
\cite[\S3]{LWW}. Lemma~\ref{lem:rankin} with $\sigma=1/2$ and $\sigma=1/20$ is used there as in \cite[(3.5)]{LWW}.

We also use, in the forms stated at their first use:
\begin{itemize}
\item the prime number theorem for $\mu$ with de la Vall\'ee Poussin's error term, $\sum_{n\le y}\mu(n)\ll y\exp(-c_0\sqrt{\log y})$, hence
  $\sum_{n\le y}\mu(n)\ll_b y(\log y)^{-b}$ for every fixed $b$, and $\sum_{n\ge1}\mu(n)/n=0$;
\item Abel's theorem for Dirichlet series, and the Laurent expansion of the Riemann zeta function at $s=1$ (in the proof of
  Lemma~\ref{lem:B-m01});
\item Mertens' estimates $\sum_{p\le y}1/p=\log\log y+M_0+O(1/\log y)$ and $\prod_{p\le y}(1-1/p)^{-1}\ll\log y$
  \cite[Theorem~3.4(b)--(c)]{Ko}, and Chebyshev's bound $\pi(z)\le2z/\log z$ for $z\ge2$;
\item the divisor-moment bounds $\sum_{n\le y}\tau(n)^j\ll_jy(\log y)^{2^j-1}$ and $\tau^2\le\tau_4$, and the inequality
  $\tau_4(n)\le4\sum_{d\mid n,\ d\le n^{3/4}}\tau_3(d)$;
\item the Brun--Titchmarsh inequality in reduced residue classes, also on translated intervals \cite[Theorem~20.1]{Ko}
  (\S\ref{ssec:D-sieve});
\item Selberg's upper-bound sieve; the uniform constant and remainder that \S\ref{ssec:D-sieve} needs are proved there;
\item for Theorem~A: Henriot's New Theorem~5 \cite[p.~377]{Henriot}, and the local formulas (L1)--(L3) for the logarithmic
  derivatives of Dirichlet $L$-functions, uniform in the modulus \cite[Proposition~19, Exercise~45(i)--(ii) and display (46)]{TaoNotes},
  stated in Appendix~\ref{app:contracts}.
\end{itemize}

\subsection{Table of inputs, and notation}\label{ssec:table}

\begin{table}[ht]
\small
\caption{Inputs of Theorems~A--D. ``Preprint'' means not refereed; ``announced'' means a proof announced, not refereed, and not used
in our proofs (\S\ref{ssec:qrh}); ``---'' means not used; ``template'' means that the proof is
adapted and written out (\S\S\ref{ssec:B-typeI} and~\ref{ssec:D-typeI}). $\QRH(\theta)$ enters Theorem~A only through
\S\ref{ssec:A-arith}, and Theorems~B--D only through (RE2). Mertens' estimates and divisor bounds are used throughout.}\label{tab:inputs}
\begin{tabular}{@{}p{4.1cm}p{2.0cm}p{2.3cm}p{2.0cm}p{1.8cm}p{2.3cm}@{}}
\toprule
Input & Status & A & B & C & D\\
\midrule
\raggedright $\QRH(\theta)$; \cite[Thm.~1.1]{QRH} asserts $\theta=7/8$; for $\theta\in[1/2,1)$ it would follow from \cite{Alpoge} &
  \raggedright preprint; announced & $\theta=7/8$ & fixed $\theta<1$ & $\theta=7/8$ & fixed $\theta<1$\\
\cite{PD}, \cite{WDG}, \cite{Walsh}, \cite{HLWW} (\S\ref{ssec:preprints}) & preprints & used & --- & --- & ---\\
\cite[Prop.~2.1]{LWW} (Prop.~\ref{prop:vaughan}) & preprint & --- & used & used & used\\
\cite[Prop.~3.1]{LWW} & preprint & --- & template & template & template\\
Hypothesis $\RE(\mathfrak B,\theta)$ & hypothesis & --- & $\Bexp$ & $\Bpoly$ & $\Bwide$\\
Classical (\S\ref{ssec:classical}) & in print & \raggedright BV, Henriot, (L1)--(L3) & \raggedright BV, PNT for $\mu$ & as for B &
  \raggedright BV for $\mu$, Brun--Titchmarsh, Selberg\tabularnewline
$(I'_a)$, the hypothesis of Corollary~D.1 & open & --- & --- & --- & Corollary~D.1 only\\
\bottomrule
\end{tabular}
\end{table}

Hypothesis RE is modelled on \cite[Propositions~4.2 and~5.3]{LWW}, whose proofs draw on \cite{PD} and, through
\cite[Proposition~2.2]{LWW}, on \cite[Lemma~3.9(ii)]{MSTT}. None of these is used in the proofs of Theorems~B--D beyond what
Hypothesis RE states. Appendix~\ref{app:contracts} lists, for each preprint, the numbered statements used and the step that uses
each one, with versions pinned.

Table~\ref{tab:notation} fixes the notation that differs between sections.

\begin{table}[ht]
\small
\caption{Notation.}\label{tab:notation}
\begin{tabular}{@{}p{3.0cm}p{9.9cm}p{1.6cm}@{}}
\toprule
Symbol & Meaning & Where\\
\midrule
$N$ & the integer whose differences $N-p$ are studied: every large integer in Theorem~A, even in Theorems~B--D & all\\
$L$, $L_x$ & $L=\log N$ in \S\S\ref{sec:thmA} and~\ref{sec:thmD}; $L=\log x$ in \S\S\ref{sec:thmB} and~\ref{sec:thmC}; $L_x=\log x$ always, and in Hypothesis RE & all\\
$x$ & a block scale $x=2^{-j}N$; Theorems~B and~C take $x\in\mathcal X_N^\delta$ & \S\S2,4--6\\
$Z$, $R_Z$, $U$, $V$, $c_V$ & $Z=\exp(L_x^{0.24})$; $R_Z(n)=\one_{P^-(n)>Z}$; $U=V=x^{1/5}$; $c_V(r)=\sum_{\ell\mid r,\,\ell>V}\Lambda(\ell)$ & \S2.2\\
$K$; $K_0(A')$ & the number of bands; the least admissible $K$ in Theorem~B & \S\S2,4\\
$E_0$, $G$, $A_0$ & the precision chain of Definition~\ref{def:chain}; $G=E_0+5$. With an argument, $G(N)$ is the Goldbach sum of \S\ref{sec:thmD} & \S\S2,4--6\\
$\mathcal P_i^N$, $V_i^N$, $\mathcal A^N$ & punctured bands, their reciprocal masses, the marks & \S\S2,4--6\\
$a$, $b$ & marks (elements of $\mathcal A^N$) in \S\S2, \ref{sec:thmB}, \ref{sec:thmC}. In \S\ref{sec:thmD}, where $a$ is the cut exponent of Theorem~D, the marks are written $A$, $B$ & \\
$Y$; $Y'$ & the mark scale, $Y\in2^{\mathbb Z}$; the Bombieri--Vinogradov height in \S\ref{ssec:D-typeI} & \\
$M$, $\fN$, $X$ & dyadic ranges of the Type~II variables, $X=M\fN$ & \\
$A$; $D_*$; $C$; $B$ & the precision of RE; the precision at which \S\S\ref{sec:thmB}--\ref{sec:thmD} apply it; the coefficient exponent; the Mellin height exponent, $|v|\le L_x^{2B}$ & \\
$\eta$, $\psi_1$, $\mathfrak M_1$, $\mathfrak M_N$, $H_N$ & dyadic cutoff, major-arc cutoff, major arcs, reflected kernel & \S2.3\\
$\Qsgn$, $\Qmaj$, $S_Y(h)$ & the squares of Hypothesis RE; $Q_a=Ne^{-L^a/2}$ is the level in Theorem~D & \\
$\theta$; $\theta_{\mathrm{HL}}$ & only the exponent in $\QRH(\theta)$; the level parameter of \cite{HL} & \S\S1,6\\
$c_i$, $S_K$, $\varepsilon_\sharp$, $\varkappa$, $C^\sharp$, $b_\sharp$, $h_\sharp$ & the data of $\Bpoly$; $S_K=c_1+\dots+c_K$ & \S\S2,5, App.~B\\
$g'$ & the width of the bands of $\Bwide$ & \S\S2,6\\
$\delta$; $\delta_0$ & $x\ge\delta N$ in Theorems~B--C, and $\delta=L^{-g'}$ in \S\ref{sec:thmD}; the scale parameter of $\mathcal R_{\delta_0}(N)$ & \\
$\varepsilon$, $C_H$ & the exponent and the constant in $(I'_a)$ only & \S\ref{sec:thmD}\\
$C_B$ & the Bonferroni depth constant of the band indicator in \S\ref{ssec:D-typeI} & \S\ref{sec:thmD}\\
$H$; $\one_H$ & the height in Lemma~\ref{lem:BV} and \S\ref{ssec:B-typeI}; in \S\ref{sec:thmD}, the property that every band is hit, and its indicator & \S\S2,4,6\\
$\kappa$; $\varkappa$ & $\kappa(s)=\sum_{b\mid s}\mu(s/b)\log b\,\psi(\log b/\ell)$ in \S\ref{sec:thmD}; the hierarchy constant of $\Bpoly$ & \\
$\Psi(y;d,N)$ & $\sum_{1\le n\le\min(y,N-1),\ n\equiv N\,(\mathrm{mod}\,d)}\Lambda(n)$ & \S\ref{sec:thmD}\\
$k_0$; $D_0$ & the cutoff in the dual split of \S\ref{sec:thmD}, and $D_0=N/k_0$ & \S\ref{sec:thmD}\\
\bottomrule
\end{tabular}
\end{table}

%% file: sec3_theoremA.tex
\makeatletter
\@ifundefined{thmAfull}{\theoremstyle{plain}\newtheorem*{thmAfull}{Theorem A}}{}
\@ifundefined{corAfull}{\theoremstyle{plain}\newtheorem*{corAfull}{Corollary A.1}}{}
\makeatother
\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\one}{\mathbf 1}
\providecommand{\QsA}{\mathcal Q^{\mathrm{sgn}}_Y}
\providecommand{\QmA}{\mathcal Q^{\mathrm{maj}}_Y}
\providecommand{\Mpad}{M_{\mathrm{pad}}}
\providecommand{\Haux}{H_{\mathrm{aux}}}
\providecommand{\SLtwo}{\mathrm{SL}_2}

\section{The reflected higher-order Titchmarsh divisor problem}\label{sec:thmA}

Throughout this section $k\ge3$ is a fixed integer and $N$ is a large integer, even or odd; $L:=\log N$ and
$S_k(N):=\sum_{1\le t<N}\Lambda(t)\tau_k(N-t)$, where $\tau_k(n)$ is the number of ordered $k$-tuples of positive integers with
product $n$. Implied constants and thresholds may depend on $k$ and on the fixed auxiliary parameters introduced below, but never on
the factorisation of $N$; this is what ``uniformly in $N$'' means here. We write $e(t)=e^{2\pi it}$, put $P^-(1)=\infty$, extend
Dirichlet characters by zero on non-units, and write $\widehat f(s)=\int_0^\infty f(t)t^{s-1}\,dt$. Numbered statements of \cite{PD},
\cite{WDG}, \cite{Walsh} and \cite{HLWW} carry their authors' numbering (\S\ref{ssec:preprints}; Appendix~\ref{app:contracts}); for
\cite{Walsh} this is the numbering of version~1, which version~2 (12 November 2026) keeps, and \cite{HLWW} is cited in its arXiv
version~1.

\subsection{Statement}\label{ssec:A-statement}
For an integer $N\ge2$ put
\begin{equation}\label{eq:A-C}
C_k(N):=\frac1{(k-1)!}\prod_{p\mid N}\Bigl(1-\frac1p\Bigr)^{k-1}\prod_{p\nmid N}\frac{1-p^{-1}(1-p^{-1})^{k-1}}{1-p^{-1}}.
\end{equation}

\begin{thmAfull}
Assume $\QRH(7/8)$ \textup{(}Definition~\ref{def:qrh}\textup{)}, the statements of \cite{PD}, \cite{WDG}, \cite{Walsh} and
\cite{HLWW} listed in \S\ref{ssec:preprints}, and the classical inputs of \S\ref{ssec:classical}. Fix an integer $k\ge3$. Then
\begin{equation}\label{eq:A-T}
\sum_{1\le t<N}\Lambda(t)\tau_k(N-t)=C_k(N)\,N(\log N)^{k-1}\bigl(1+o_k(1)\bigr)
\end{equation}
\textup{(a)} as $N\to\infty$ through the even integers, and \textup{(b)} as $N\to\infty$ through the odd integers. In each case the
$o_k(1)$ is uniform in $N$: for each $\varepsilon>0$ there is $N_0(k,\varepsilon)$, independent of the factorisation of $N$, such
that the $o_k(1)$ has modulus at most $\varepsilon$ for every $N\ge N_0(k,\varepsilon)$ in that class. Combining \textup{(a)} and
\textup{(b)},
\[
\lim_{X\to\infty}\ \sup_{N\ge X}\ \biggl|\frac{S_k(N)}{C_k(N)N(\log N)^{k-1}}-1\biggr|=0.
\]
\end{thmAfull}

\begin{corAfull}
Under the assumptions of Theorem~A, for each fixed integer $k\ge3$,
\[
\sum_{p<N}\tau_k(N-p)=C_k(N)\,N(\log N)^{k-2}\bigl(1+o_k(1)\bigr)
\]
as $N\to\infty$ through the even integers and through the odd integers, uniformly in $N$ in the same sense.
\end{corAfull}

\begin{remark}\label{rem:A-scope}
No rate is asserted for the $o_k(1)$: the auxiliary estimates save arbitrary powers of $L$, but the last steps take limits in fixed
parameters (\S\ref{ssec:A-assembly}). The integer $k$ may not grow with $N$, and we give no effective $N_0(k,\varepsilon)$.
Corollary~A.1 is proved directly (\S\ref{ssec:A-odd}): partial summation in $N$ is not legitimate, since both the argument of $\tau_k$
and $C_k(N)$ move with $N$. By Lemma~\ref{lem:A-local}, $C_k(N)\asymp_k(\varphi(N)/N)^{k-1}\gg_k(\log\log3N)^{-(k-1)}$, so a saving of
a fixed power of $L$ absorbs $1/C_k(N)$, whereas an error $o(NL^{k-1})$ without the factor $C_k(N)$ would not.
\end{remark}

\begin{remark}[Fixed shifts, $k=2$, and the order of magnitude]\label{rem:A-lit}
Theorem~1.1 of the preprint \cite{HLWW} asserts, for fixed integers $k\ge2$ and $h\ne0$, that
$\sum_{x<n\le2x}\Lambda(n)\tau_k(n+h)=C_{k,h}x(\log x)^{k-1}+o_{k,h}(x(\log x)^{k-1})$, with $C_{k,h}$ given by \eqref{eq:A-C} with $h$ in
place of $N$. That statement is for a fixed shift and does not apply with $h=-N$; the proof below transfers its method to the
reflection, with uniformity in $N$.
For $k=2$ the reflected problem is classical: Assing, Blomer and Li \cite[Theorem~1.1]{ABL}, with $\sigma=-1$, $f=N$, $Y=0$, $X=N-1$,
give unconditionally an asymptotic for $S_2(N)$ with leading term $C_2(N)N\log N$ (the constant $c_0(f)$ of \cite[(1.6)]{ABL} at
$f=N$ is $C_2(N)$), an explicit secondary term and error $O_A(NL^{-A})$. We claim nothing for $k=2$. For every fixed $k\ge2$ the order of
magnitude $S_k(N)\asymp_kC_k(N)NL^{k-1}$ follows from classical inputs: the upper bound is the $\tau_k$ part of
Lemma~\ref{lem:A-env} (Henriot's theorem, with the check at $p=2$ of \S\ref{ssec:A-odd}), and the lower bound follows from
$S_k(N)\ge\frac N4\sum_{d\le N^{1/4},\,(d,N)=1}\tau_{k-1}(d)/\varphi(d)-O_A(NL^{-A})$, by Lemma~\ref{lem:BV} as in
Lemma~\ref{lem:A-model}. So the content of Theorem~A is the ratio~$1$.
\end{remark}

\begin{remark}[Elliott--Halberstam]\label{rem:A-EH}
If $\Lambda$ has a fixed level of distribution $\theta_1>1-1/k$, with maxima over reduced residues and over endpoints, then
\eqref{eq:A-T} follows by the classical argument: the generalised hyperbola method singles out a largest factor of an ordered
$k$-factorisation of $N-t$, and the prime then lies in an interval in the class $N$ modulo the remaining product $d\le N^{1-1/k}$. For
fixed shifts, Matom\"aki, Radziwi{\l}{\l} and Tao note that sieve methods give the asymptotic under a level of distribution
of $\Lambda$ greater than $1-1/k$ \cite[\S1.1]{MRT}; see also \cite[\S1]{HLWW}. We do not use this hypothesis.
\end{remark}

\begin{remark}[Where $\QRH(7/8)$ enters, and what is transferred]\label{rem:A-where}
$\QRH(7/8)$ is used only through Lemma~\ref{lem:A-short}, in the reflected major arcs (Propositions~\ref{prop:A-maj}
and~\ref{prop:A-char}). It is asserted in \cite{QRH}, and the result announced in \cite{Alpoge} (\S\ref{ssec:qrh}) would also give it.
Without it the proof below still reduces Theorem~A to the bounds \eqref{eq:A-G19} and \eqref{eq:A-G211}, and these we do not prove without it: at conductor $q\asymp N$ and for primes
of size $P=e^{L^a}$, $a<1$, a zero-free region of width $\asymp1/\log q$ saves only $\exp(-O(\log P/\log q))=1-o(1)$. The proof follows
\cite{HLWW}, with their fixed-shift estimates \cite[Lemma~4.1 and Proposition~4.2]{HLWW} replaced by Propositions~\ref{prop:A-G1}
and~\ref{prop:A-G2} at the shift $-N$. Written out in full are the root count (Lemma~\ref{lem:A-root}) and its transport to index-$N$ class
lattices (Proposition~\ref{prop:A-det}), the character estimates at polynomial conductor, the displacement-$N$ pairing
(Proposition~\ref{prop:A-disp}), the exact principal centring, and the local and endpoint bookkeeping uniform in $N$; the density
model, marks, graph architecture and Boolean assembly are those of \cite{PD}, \cite{WDG}, \cite{Walsh} and \cite{HLWW}.
\end{remark}

\subsection{Notation, the local factor and the density model}\label{ssec:A-model}

Put $y=e^{L^{2/5}}$, $S=\{p\le y\}$, $E=e^{\sqrt L}$, $Z=e^{L^{0.24}}$, $V(w)=\prod_{p\le w}(1-1/p)$ and $V_y=V(y)$. For a set
$\mathcal U$ of primes, $n_{\mathcal U}=\prod_{p\in\mathcal U}p^{v_p(n)}$ and $\mathcal U'$ is the complement. Let
$\widetilde M_k(v)=\operatorname{Res}_{s=1}(\zeta(s)^k\prod_{p\in S}(1-p^{-s})^kv^{s-1})$, fix a smooth
$\varsigma\colon[0,\infty)\to[0,1]$ equal to $0$ on $[0,1/2]$ and to $1$ on $[1,\infty)$, and let $M_k(v)=\varsigma(v/N^{1/2})
\widetilde M_k(v)$ for $v>N^{1/2}/2$ and $M_k(v)=0$ otherwise. Put
\[
D_k(u)=\tau_k(u_S)M_k(u_{S'})/V_y,\qquad\xi_k=\tau_k-D_k,\qquad\Xi_k=\tau_k+D_k.
\]
For large $N$, $M_k\ge0$: the leading term of the residue is $V_y^k(\log v)^{k-1}/(k-1)!$, the lower coefficients have relative size
$O_k(\log y/\log v)$ by \cite[(2.4)--(2.6)]{Walsh}, and $\log v\ge L/2-O(1)$. So $M_k$ is a smooth nonnegative model, equal to the residue
for $v\ge N^{1/2}$, with $M_k(v)\ll_kV_y^kL^{k-1}$ for $v\le N^2$, as in \cite[\S2.2]{Walsh}; on scales $u=N^{1+o(1)}$, $u_S\le E$ implies
$N^{1/2}<u_{S'}<N^2$. A function $F$ is \emph{invariant} under a set of primes if $F(pu)=F(u)$ for each of its primes and every $u$.

\emph{Marks.} Fix $K$ and exponents $1/10<a_1<\dots<a_K<1/5$, and put
\begin{equation}\label{eq:A-banks}
\mathfrak B_i:=\{p:\ e^{L^{a_i}}<p\le e^{2L^{a_i}},\ p\nmid N\},\qquad V_i:=\sum_{p\in\mathfrak B_i}\frac1p,\qquad
\omega_i(u):=\#\{p\in\mathfrak B_i:\ p\mid u\},
\end{equation}
$\omega=\sum_i\omega_i$ and, for $0<\varpi<1$, $W_\varpi(u):=\prod_{i=1}^K\varpi^{\omega_i(u)-1}\omega_i(u)/V_i$. These are the bands of
\cite[(3.2)]{PD} based at $L=\log N$ with the primes dividing $N$ deleted, and $W_\varpi$ is the marked weight of \cite[(3.4)]{PD} with
its $q$ written $\varpi$. Bank primes are odd and lie in $(e^{L^{1/10}},Z)\cap S$, and $V_i=\log2+o(1)$ uniformly in $N$ by Mertens'
theorem and \eqref{eq:A-D23}.

\begin{lemma}[The local factor]\label{lem:A-local}
Let $J_{k,p}(N)=\int_{\mathbb Z_p}\tau_k(p^{v_p(u)})\one_{p\nmid N-u}\,du$ (Haar measure). Then $J_{k,p}(N)=(1-1/p)^{1-k}-1/p$ if
$p\nmid N$ and $J_{k,p}(N)=1-1/p$ if $p\mid N$, and $C_k(N)=\frac1{(k-1)!}\prod_p(1-1/p)^{k-2}J_{k,p}(N)$. With
$g_k(p):=(1-(1-1/p)^{k-1}/p)/(1-1/p)=1+O_k(p^{-2})>0$ and $G_k:=\prod_pg_k(p)$,
\[
C_k(N)=\frac{G_k}{(k-1)!}\Bigl(\frac{\varphi(N)}N\Bigr)^{k-1}\prod_{p\mid N}g_k(p)^{-1}\asymp_k\Bigl(\frac{\varphi(N)}N\Bigr)^{k-1}
\gg_k(\log\log3N)^{-(k-1)}.
\]
\end{lemma}

\begin{proof}
$\int_{\mathbb Z_p}\tau_k(p^{v_p(u)})\,du=(1-1/p)\sum_{a\ge0}\binom{k+a-1}ap^{-a}=(1-1/p)^{1-k}$. If $p\nmid N$ the excluded class
$u\equiv N\pmod p$ has valuation zero and measure $1/p$; if $p\mid N$, $p\nmid N-u$ forces $u$ to be a unit. The rest is arithmetic.
\end{proof}

So \eqref{eq:A-C} is the local-density prediction, and Lemma~\ref{lem:A-model} shows that it is the constant of the density
model; $J_{k,p}(N)$ is the factor $J_p$ of \cite[(2.6)]{HLWW} with $N$ in place of $h$.

\begin{lemma}[Moments and deletions]\label{lem:A-moments}
\textup{(i)} For fixed $a,r$ and $0<\delta\le C$, uniformly for $N^\delta\le T\le N^C$, $\sum_{u\asymp T}\tau_a(u)^r\ll TL^{C_{a,r}}$ and
$\sum_{u\asymp T}\tau_a(u)^r\one_{u_S>E}\ll TL^{C_{a,r}}e^{-c_{a,r}L^{1/10}}$; for $T\asymp N$ the same holds with $N-u$ in place of $u$;
and, by H\"older, both hold for any fixed product of the divisor weights used below.
\textup{(ii)} $D_k(u)\ll L^{k-1}\tau_k(u_S)$, and on a fixed interior support $u\asymp N$ with $u_S\le E$,
\begin{equation}\label{eq:A-D22}
D_k(u)=B_k\tau_k(u_S)\bigl(1+O(L^{-1/2})\bigr),\qquad B_k=V_y^{k-1}L^{k-1}/(k-1)!.
\end{equation}
\textup{(iii)} For every set $\mathfrak B$ of primes,
\begin{equation}\label{eq:A-D23}
\sum_{p\in\mathfrak B,\ p\mid N}1/p\le\omega(N)/\min\mathfrak B\ll L/\min\mathfrak B.
\end{equation}
\textup{(iv)} For $M\ge N^\delta$ and an interval of length $\asymp M$,
\begin{equation}\label{eq:A-D24}
\#\{m\asymp M:\ P^-(m)>Z,\ (m,N)>1\}\ll ML/Z+L.
\end{equation}
\end{lemma}

\begin{proof}
(i) is \cite[Lemma~2.2]{Walsh}, whose tilted moment bound contains the ordinary one, at every scale $N^\delta\le T\le N^C$ (see
also \cite[Lemma~2.2]{HLWW}); (ii) is \cite[Lemma~2.1]{Walsh} and \cite[Lemmas~2.1--2.2]{HLWW},
whose hypotheses concern the size of $u$, not a shift. In (iv) a prime factor of $N$ dividing $m$ exceeds $Z$, so the count is at most
$\sum_{p\mid N,\,p>Z}(M/p+1)$; the term $L$ must be kept, since $M/p$ need not exceed $1$.
\end{proof}

H\"older's inequality and (i)--(ii) turn \eqref{eq:A-D23}--\eqref{eq:A-D24} into errors $\ll NL^{-A}$ for every fixed $A$; the same argument
with threshold $y$ removes integers divisible by a prime $p\mid N$, $p>y$, in the progression reductions.

\begin{lemma}[The density model]\label{lem:A-model}
For each fixed $\Phi\in C_c^\infty((0,1))$ and $A>0$, uniformly in $N$,
\begin{equation}\label{eq:A-D31}
\sum_{t<N}\Lambda(t)\Phi\Bigl(\frac{N-t}N\Bigr)D_k(N-t)=C_k(N)NL^{k-1}\int_0^1\Phi+O_{k,\Phi}\bigl(C_k(N)NL^{k-3/2}\bigr)+O_{A,k,\Phi}
\bigl(NL^{-A}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:A-D22} it suffices to evaluate $B_k\sum_t\Lambda(t)\Phi((N-t)/N)\tau_k((N-t)_S)$ (with $|\Phi|$ for the relative error), and
$\tau_k(u_S)=\sum_{d\mid u,\ d\ S\text{-smooth}}\tau_{k-1}(d)$. By Lemma~\ref{lem:A-moments}(i), even with $\Lambda(t)\le L$, the terms with
$(N-t)_S>E$ contribute $NL^{O_k(1)}e^{-cL^{1/10}}$, so $d\le E$. If $(d,N)>1$, $t\equiv N\pmod d$ and $\Lambda(t)\ne0$ force $t$ to be a
power of a prime dividing $N$: $O(L^2)$ terms. For $(d,N)=1$ let $\mathcal E_d$ be the difference between
$\sum_{t<N,\,t\equiv N\,(d)}\Lambda(t)\Phi((N-t)/N)$ and $\frac N{\varphi(d)}\int\Phi$. Partial summation in $t$, the passage from $\pi$
to $\psi$ (a factor $L$, and $O(N^{1/2}L)$ for prime powers) and Lemma~\ref{lem:BV} at $x=N$ (its maximum over $y\le x$ covers every height in the partial summation) give $\sum_{d\le E}|\mathcal E_d|\ll_{A'}
NL^{-A'}$ for every $A'$, as $E\le N^{1/2}L^{-B}$. The divisor weight is not bounded by a power of $L$; since $d|\mathcal E_d|\ll NL$,
\[
\sum_{d\le E}\tau_{k-1}(d)|\mathcal E_d|\le\Bigl(\sum_{d\le E}\frac{\tau_{k-1}(d)^2}d\Bigr)^{1/2}\Bigl(\sum_{d\le E}d|\mathcal E_d|^2\Bigr)^{1/2}
\ll L^{O_k(1)}\Bigl(NL\sum_{d\le E}|\mathcal E_d|\Bigr)^{1/2},
\]
which is $\ll NL^{-A}$ after multiplication by $B_k$. Extending $\sum_{d\ S\text{-smooth},\,(d,N)=1}\tau_{k-1}(d)/\varphi(d)$ beyond $E$ costs
$NL^{O_k(1)}e^{-cL^{1/10}}$ (Rankin). Its Euler factor at $p\le y$, $p\nmid N$, times $(1-1/p)^{k-1}$, is $g_k(p)$; at $p\mid N$ the factor
$(1-1/p)^{k-1}$ remains; the tail $p>y$ costs $1+O_k(1/y)$, and the primes $p\mid N$, $p>y$, a factor $1+O_k(L/y)$. With
$B_k=V_y^{k-1}L^{k-1}/(k-1)!$ the main coefficient is $C_k(N)L^{k-1}(1+O_k(L/y))$.
\end{proof}

\subsection{Positive envelopes and small moduli}\label{ssec:A-envelopes}

The upper-bound input is the corrected theorem \cite[New Theorem~5, p.~377]{Henriot} (Appendix~\ref{app:contracts}), whose constant
does not depend on the discriminant or the coefficients once its parameters are fixed, and which allows absolute values, hence
negative slopes. Below it is applied to products of two primitive linear forms of height $N^{O(1)}$ on dyadic intervals of length
$\ge N^{\delta_1}$, with its height exponent small, its interval exponent $1/2$, and then its growth parameter small. For a finite set $\mathcal U$ of primes not dividing $N$,
$\mu^*_{N,k}$ is the product law normalising $\tau_k(p^{v_p(u)})\one_{p\nmid N-u}\,du$ at each $p\in\mathcal U$ (normaliser
$J_{k,p}(N)$), and $\mu_{k,j}$ is the product law on pairs of valuations with unnormalised masses $1-2/p$ at $(0,0)$,
$(1-1/p)\tau_k(p^a)p^{-a}$ at $(a,0)$ and $(1-1/p)\tau_j(p^b)p^{-b}$ at $(0,b)$, $a,b\ge1$ (normaliser $(1-1/p)^{1-k}+(1-1/p)^{1-j}-1$).

\begin{lemma}[Positive envelopes]\label{lem:A-env}
Fix $\Phi\in C_c^\infty((0,1))$, $\Phi\ge0$. Uniformly in $N$, with constants depending only on fixed orders, $\Phi$ and fixed
exponents:
\begin{enumerate}
\item[\textup{(i)}] if $\mathcal U\subset\{e^{L^{1/10}}<p\le y:\ p\nmid N\}$ and $0\le F\le L^C$ is a function of $u_{\mathcal U}$, then
$\sum_{p<N}\Phi(\frac{N-p}N)\Xi_k(N-p)F((N-p)_{\mathcal U})\ll C_k(N)NL^{k-2}\,\mathbb E_{\mu^*_{N,k}}F+NL^{C'}e^{-cL^{1/10}}$, the first
constant being independent of $F$ and $\mathcal U$;
\item[\textup{(ii)}] if $\mathcal U\subset\{Z<p\le y:\ p\nmid N\}$ and $0\le F\le L^C$ is a function of $(u_{\mathcal U},(N-u)_{\mathcal U})$,
then
\[
\sum_u\Phi\Bigl(\frac uN\Bigr)\Xi_k(u)\tau_j(N-u)\one_{P^-(N-u)>Z}F\ll C_k(N)NL^{k+j-2}V(Z)^j\,\mathbb E_{\mu_{k,j}}F+NL^{C'}e^{-cL^{1/10}};
\]
\item[\textup{(iii)}] for fixed $\gamma>0$ and $j\ge1$, if $b_1,\dots,b_j$ are supported on $Z$-rough $m_i\asymp H_i$ with
$H_i\ge N^\gamma/2$, $\prod_iH_i\asymp N$ and $|b_i|\le(\gamma LV(Z))^{-1}$, then on a fixed interior product support
$\sum\Xi_k(N-m_1\cdots m_j)\prod_i|b_i(m_i)|\ll C_k(N)NL^{k-j-1}$;
\item[\textup{(iv)}] for fixed $0<\eta_1<1/4$ and $\epsilon>0$, $\sum_{t<N,\ \min(t,N-t)\le\eta_1N}\Lambda(t)\tau_k(N-t)\ll_kC_k(N)\eta_1
NL^{k-1}+N^{1/2+\epsilon}$, with a constant independent of $\eta_1$ (the threshold for $N$ may depend on $\eta_1$).
\end{enumerate}
\end{lemma}

\begin{proof}
The argument is that of \cite[Lemmas~5.1--5.3]{HLWW}, with the shift replaced by the reflection and the local factors of
Lemma~\ref{lem:A-local}. Discard oversized smooth records by Lemma~\ref{lem:A-moments}(i) and rough non-units of $N$ by
\eqref{eq:A-D24}. In (ii) fix the records
$r_1=u_{\mathcal U}$ and $r_2=(N-u)_{\mathcal U}$, both $\le E$; they are coprime (a common prime would divide $N$), and $u$ lies in one
class modulo $r_1r_2$. The residual linear forms, one of negative slope, have resultant $\pm N$ and height $N^{1+o(1)}$, and are primitive
because $(r_1r_2,N)=1$. In Henriot's corrected exact-valuation density \cite[(0$\cdot$1)--(0$\cdot$2)]{Henriot} the local factor is
$I_p+\rho(p)/p$, with $I_p$ the exact local integral and $\rho(p)$ the number of roots modulo $p$; since $I_p\ge1-\rho(p)/p$,
$(1-\rho(p)/p)(I_p+\rho(p)/p)\le I_p$ for $p>2$, and $p=2$ costs at most a factor $3$. At $p\in\mathcal U$ this gives the masses of
$\mu_{k,j}$; other $p\nmid N$ give $L^{k+j-2}V(Z)^j$ up to constants; at $p\mid N$, $p\le Z$, roughness forces $u$ to be a unit, a
factor $(1-1/p)^{k-1}(1+O(p^{-2}))$ relative to the generic one; primes dividing $N$ above $Z$ have reciprocal mass $O(L/Z)$. This
extracts $C_k(N)$, with no factor involving $\tau(N)$. For
$D_k$ use \eqref{eq:A-D22} and the same positive calculation (the density-model part of \cite[Lemma~5.3]{HLWW}). The argument sums
positively against any $F\ge0$. For (i) dominate the prime condition by an upper-bound sieve to a fixed power of the scale: the local
density is $J_{k,p}(N)$ and the sieve gives $L^{-1}$. For (iii) fix $m_2,\dots,m_j$, put $a=\prod_{i\ge2}m_i$ and apply the theorem to
$m$ and $N-am$: the inner sum is $\ll C_k(N)H_1V(Z)L^{k-1}$, and each other variable supplies $H_iV(Z)$. For (iv) bound the variable
below $N^{1/2}$ pointwise, and on dyadic $[R',2R']$, $R'\ge N^{1/2}$, the two-form bound gives $\ll C_k(N)R'L^{k-1}$.
\end{proof}

\begin{lemma}[Small moduli and the sifted model]\label{lem:A-small}
Let $c_0=1/(2(k+2))$.
\textup{(i)} For every function $\mathfrak h$ of $u_S$ with $|\mathfrak h|\le L^C$ and every $A$,
\begin{equation}\label{eq:A-D51}
\sum_{r\le N^{c_0}}\Bigl|\sum_{u:\ r\mid N-u}\Phi\Bigl(\frac uN\Bigr)\mathfrak h(u_S)\xi_k(u)\Bigr|\ll_{A,k,C,\Phi}NL^{-A}.
\end{equation}
\textup{(ii)} Let $s$ be a large even integer, $\gamma=c_0/(8s+8)$ and $z=N^\gamma$; fix a mark system \eqref{eq:A-banks} and
$\varpi$, and let $m_W=\mathbb E_{\mu^*_{N,k}}W_\varpi$, which lies between positive constants depending only on $K$, $k$ and $\varpi$,
uniformly in $N$. For every real $\Phi\in C_c^\infty((0,1))$,
\begin{equation}\label{eq:A-D52}
\limsup_{N\to\infty,\ 2\mid N}\frac{|\sum_u\Phi(u/N)\xi_k(u)W_\varpi(u)\one_{P^-(N-u)>z}|}{C_k(N)NL^{k-2}m_W}\ll_{k,\Phi}\frac{e^{-s}}\gamma,
\end{equation}
with an implied constant depending only on $k$ and $\Phi$: not on $s$, $\gamma$, $K$, the mark system or its exponents, or $N$.
\end{lemma}

\begin{proof}
(i) is the reflected form of \cite[Lemma~3.1]{HLWW}, from the divisor-progression estimate \cite[(3.2)]{HLWW}. Restrict to $a=u_S\le E$,
put $g=(a,r)$, which must divide $N$, and $q=r/g$; the rough part of $u=av$ lies in the class $v\equiv(N/g)(a/g)^{-1}\pmod q$. A class
not reduced at some $p\le y$ contains no rough $v$; one not reduced at some $p>y$ forces $p\mid N$ and $p\mid u$, and is deleted with
Lemma~\ref{lem:A-moments}, multiplicity $\tau(N-u)$ included. In reduced classes the two principal terms agree up to the large-prime
Euler factors of \cite[(3.3)--(3.4)]{HLWW}: for $G_{j,q}(s)=\prod_{p\mid q,\,p>y}(1-p^{-s})^j$ the needed derivatives of $G_{k,q}-1$ at
$1$ and $G_{1,q}(1)-1$ are $O_k(e^{-L^{2/5}}L^{C_k})$ for $q\le N^{c_0}$, and $\sum_{q\le N^{c_0}}1/\varphi(q)\ll L$. The contour errors
$O(Y_0^{1/2}q^{k/2})$ of \cite[(3.2)]{HLWW}, at summation length $Y_0\le N$, sum to $N^{1/2+(k/2+1)c_0+o(1)}=N^{3/4+o(1)}$, and the multiplicity of $g$, at most $\tau(a)$, costs $L^{O_k(1)}$;
this replaces every bound depending on the divisors of $h$ in \cite{HLWW}.

(ii) For the additional sieve insertion of \cite[Lemma~3.2]{HLWW} use
$\sum_{a\ S\text{-smooth}}\tau_k(a)(a,d)/a\le V_y^{-k}(k+1)^{\omega(d)}$ for squarefree $d$ supported on $S$; the positive Bonferroni
remainder at degree $\lceil C_A\log L\rceil$ saves any power of $L$, with no condition on $(d,N)$; restrict the rough-supported
coefficients to $r\le N^{c_0/2}$; as a Bonferroni divisor satisfies $d\le y^{\lceil C_A\log L\rceil+1}=N^{o(1)}$, $rd<N^{c_0}$ and
\eqref{eq:A-D51} applies; the block sieve uses only $r\le z^{4s+2}$, and
$(4s+2)\gamma<c_0/2$. The CRT calculation of \cite[Lemma~3.3]{HLWW} now has the factors $J_{k,p}(N)$ and a main term with $C_k(N)$. Then
\cite[Lemma~2.6]{PD} (that is, \cite[Lemma~2.9]{WDG}) gives \eqref{eq:A-D52} for $\Phi\ge0$, the reflected form of
\cite[Proposition~3.4]{HLWW}. The term $e^{-s}/\gamma$ arises only from $\sum_r(\lambda^+_r-\lambda^-_r)/r\ll e^{-s}V(z)/V_y$, with an
absolute constant (\cite[Lemma~2.6]{PD} with $g(p)=1/p$ on $y<p\le z$, $p\nmid N$), from $V(z)\asymp1/(\gamma L)$, and from the main term
$(N/r)\int\Phi\cdot B_km_W\prod_{p\le y}J_{k,p}(N)=(N/r)\int\Phi\cdot C_k(N)(1+O_k(L/y))L^{k-1}V_ym_W$, in which $C_k(N)$ and $m_W$
cancel against the normalisation. All other terms are $o(C_k(N)NL^{k-2}m_W)$ as $N\to\infty$ with $s$, $K$ and the marks fixed, since
$m_W\ge c_{K,k}>0$ and $C_k(N)\gg(\log\log N)^{-(k-1)}$; \cite{HLWW} state the same independence for \cite[(3.10)]{HLWW}. A real $\Phi$
is $(\Phi+\|\Phi\|_\infty\Phi_0)-\|\Phi\|_\infty\Phi_0$ with $\Phi_0\ge0$ smooth in $(0,1)$ and $\ge1$ on $\operatorname{supp}\Phi$.
\end{proof}

\subsection{Arithmetic tools under the zero-free half-plane}\label{ssec:A-arith}

This subsection is the only place where $\QRH(7/8)$ is used. We also use the local formulas
\cite[Proposition~19, Exercise~45(ii), (46)]{TaoNotes} (Appendix~\ref{app:contracts}): for fixed $C,\epsilon>0$, uniformly in $q$, in
non-principal $\chi\bmod q$ and in $\epsilon\le\sigma\le C$, $-L'/L(s,\chi)=-\sum_{|s-\rho|\le\epsilon/2}(s-\rho)^{-1}+O(\log(q(2+|t|)))$;
the same for $\zeta$ with the extra term $1/(s-1)$; and $L(s,\chi)=\zeta(s)\prod_{p\mid q}(1-p^{-s})$ for principal $\chi$.

\begin{lemma}[Bank primes at polynomial conductor]\label{lem:A-short}
Assume $\QRH(7/8)$ and fix $a,B,D>0$. Uniformly for $e^{L^a}\le P\le N^B$, characters $\chi$ modulo $q\le N^B$, $|t|\le N^D$ and smooth
$w$ supported in $[1/2,3]$ with logarithmic derivatives bounded by fixed powers of $L$,
\begin{equation}\label{eq:A-A1}
\frac1P\sum_p\chi(p)w\Bigl(\frac pP\Bigr)p^{it}=\one_{\chi\text{ principal}}P^{it}\int_0^\infty\frac{w(u)u^{it}}{\log(Pu)}\,du+O\bigl(P^{-1/16}
L^{C_w}\bigr).
\end{equation}
For non-principal characters the harmonic prime sums over a bank $\{e^{L^a}<p\le e^{2L^a}:\ p\nmid N\}$ at polylogarithmic heights are
smaller than every power of $L$.
\end{lemma}

\begin{proof}
This is the contour proof of \cite[Lemma~5.1]{Walsh} with its conductor range enlarged. Under $\QRH(7/8)$ no zero lies within $1/32$ of
a point with $\sigma\ge15/16$, so the local formulas with $\epsilon=1/16$, $C=2$ have empty zero sums, and principal Euler factors add
$O(\log q)$:
\begin{equation}\label{eq:A-A2}
-\frac{L'}L(\sigma+iv,\chi)-\frac{\one_{\chi\text{ principal}}}{\sigma+iv-1}\ll\log\bigl(q(|v|+3)\bigr),\qquad\frac{15}{16}\le\sigma\le2.
\end{equation}
With $f_P(u)=w(u)/\log(Pu)$,
\[
\frac1P\sum_n\Lambda(n)\chi(n)n^{it}f_P\Bigl(\frac nP\Bigr)=\frac1{2\pi i}\int_{(2)}-\frac{L'}L(s,\chi)P^{s-1+it}\widehat{f_P}(s+it)\,ds.
\]
Shift to $\Re s=15/16$; the only residue is the main term. With $z=\Im s+t$ the new integral is
$\ll P^{-1/16}L^C\int_{\mathbb R}(1+\log(q(|z-t|+3)))(1+|z|)^{-2}\,dz\ll P^{-1/16}L^{C'}$, as $\log q+\log(|t|+3)=O(L)$. Prime powers cost
$O(P^{-1/2}L^{C'})$, and imprimitive moduli $O(L^C\log q/P)$. For sharp bank endpoints smooth in strips of relative width $L^{-B_1}$, of
total normalised mass $O(L^{a-B_1}+L^a/P_{\min})$ (counting integers), insert $1/p$ by partial summation and choose $B_1$ after the
saving; deleting the primes dividing $N$ costs $O(L/P_{\min})$. Below, these strip estimates are applied after the character mean
squares, without a factor for the number of characters.
\end{proof}

\begin{lemma}[Character normalisation]\label{lem:A-norm}
Let $q=q_0q_1$, every prime factor of $q_0$ dividing $N$ and $(q_1,N)=1$, and $Q=Nq_0$.
\textup{(i)} For units $X_1,X_2$ modulo $N$ and every integer $a_0$, with $b_\chi(z)=\sum_{j\bmod q_0}\overline{\chi(1+Nj)}\,e(a_0jz/q_0)$,
\begin{equation}\label{eq:A-coset}
\one_{N\mid X_1-X_2}\,e\Bigl(\frac{a_0(X_1-X_2)}Q\Bigr)=\frac1{\varphi(Q)}\sum_{\chi\bmod Q}\chi(X_1)\overline{\chi(X_2)}\,b_\chi(X_2);
\end{equation}
$b_\chi$ has a character expansion modulo $q_0$ with at most $\varphi(q_0)$ coefficients, each at most $q_0$.
\textup{(ii)} For $(c_n)$ supported on an interval of length $O(T)$ and every real $t$,
\begin{equation}\label{eq:A-ortho}
\sum_{\chi\bmod Q}\Bigl|\sum_nc_n\chi(n)n^{it}\Bigr|^2\ll\bigl(\varphi(Q)+T\bigr)\sum_n|c_n|^2.
\end{equation}
\textup{(iii)} Hence, if $\sum_{n\asymp T}|c_n|^2\le TL^C$, then
\begin{equation}\label{eq:A-energy}
\sum_{\chi\bmod Q}\Bigl|\frac1T\sum_{n\asymp T}c_n\chi(n)n^{it}\Bigr|^2\ll L^C\Bigl(1+\frac{\varphi(Q)}T\Bigr),
\end{equation}
and if moreover $T=X\asymp N$ and $q_0\le L^B$,
\begin{equation}\label{eq:A-energyN}
\frac X{\varphi(Q)}\sum_{\chi\bmod Q}\Bigl|\frac1X\sum_{n\asymp X}c_n\chi(n)n^{it}\Bigr|^2\ll L^C\Bigl(1+\frac X{\varphi(Q)}\Bigr)\ll L^{C+1}.
\end{equation}
\end{lemma}

\begin{proof}
(i) $X_1/X_2$ lies in the kernel of reduction from units modulo $Q$ to units modulo $N$ exactly when it is $1+Nj$ for a unique
$j\bmod q_0$, and then $X_1-X_2\equiv NjX_2\pmod Q$; apply orthogonality. (ii) The left side is $\varphi(Q)$ times the sum over reduced
classes of the squared class sums, each class has $O(1+T/Q)$ elements, and $\varphi(Q)\le Q$; this holds at each height separately.
(iii) uses $\varphi(Nq_0)=q_0\varphi(N)$ and $N/\varphi(N)\ll\log\log3N$.
\end{proof}

\begin{lemma}[Primes minus the rough model]\label{lem:A-pmr}
Assume $\QRH(7/8)$. Let $N^\delta\le M\le N^{1-\delta}$, $I\subset[M,2M]$ an interval, $|u|\le L^B$ and $\psi$ a character modulo
$q\le L^B$. Then, also with $\one_{(m,N)=1}$ inserted,
\begin{equation}\label{eq:A-A7}
\sum_{m\in I}\psi(m)m^{iu}\Bigl(\one_{m\text{ prime}}-\frac{\one_{P^-(m)>Z}}{V(Z)\log m}\Bigr)\ll_{A,B,\delta}ML^{-A}.
\end{equation}
\end{lemma}

\begin{proof}
For the primes use Lemma~\ref{lem:A-short} after smoothing the endpoints in strips of relative width $L^{-B_1}$: the main term is
$\one_{\psi\text{ principal}}\int_It^{iu}/\log t\,dt$. For the rough part use Bonferroni truncations to products of at most $r$ primes
$\le Z$, $r$ a large fixed multiple of $\log L$: in a reduced class modulo $q$ the count for $d$ coprime to $q$ is $|I|/(qd)+O(1)$, the
main term is $|I|V(Z)/\varphi(q)$, and the omitted degree has mass $\le M(\sum_{p\le Z}1/p)^{r+1}/(r+1)!+Z^{r+1}q\ll ML^{-D}$. Summing over
classes gives $0$ for non-principal $\psi$ and $V(Z)|I|$ otherwise; partial summation costs $L^{O(B)}$, and the principal terms cancel.
The unit restriction removes $O(ML/Z+L)$ rough integers and $O(L)$ primes.
\end{proof}

\subsection{The reflected prime-versus-rough estimate}\label{ssec:A-G1}

\begin{proposition}\label{prop:A-G1}
Assume $\QRH(7/8)$ and the inputs from \cite{PD}. Let $N$ be even. Fix $\delta,C,A>0$ and $0<\varpi<1$. Let $M,R\ge N^\delta$ with
$X=MR\asymp N$, take the banks \eqref{eq:A-banks}, let $|F|\le1$ be invariant under all bank primes, let $\beta_n$ be supported on
$Z$-rough $n\in[R,2R]$ with $|\beta_n|\le L^C$, and let $\alpha_m=\one_I(m)m^{it}(\one_{m\text{ prime}}-\one_{P^-(m)>Z}/(V(Z)\log m))$
with $I\subset[M,2M]$ an interval and $|t|\le L^C$. If $K$ is large enough in terms of $\delta,C,A,\varpi$, independently of the
exponents $a_i$ and of $N$, then
\begin{equation}\label{eq:A-G1}
\sum_{m,n}\alpha_m\beta_nF(N-mn)W_\varpi(N-mn)\ll_{A,C,\delta,\varpi}XL^{-A},
\end{equation}
where $F(N-mn)W_\varpi(N-mn)$ is $0$ when $mn\ge N$; the threshold may depend on the $a_i$. The same holds after inserting a fixed
smooth product cutoff supported on an interior subset of $\{0<mn<N\}$.
\end{proposition}

This is the reflected form of \cite[Theorem~3.1]{PD}, whose argument is $mn-1$, and not a consequence of it. Odd $N$ is treated in
\S\ref{ssec:A-odd}.

\emph{The bands.} By \eqref{eq:A-D24}, rough non-units of $N$ may be deleted first, so all coefficient variables are units modulo $N$.
Deleting the primes dividing $N$ from the bands of \cite[(3.2)]{PD} changes nothing in \cite[\S\S3--4]{PD}: every use of the bands there
is of one of four kinds, all inherited by subsets. They are disjointness; the window $\mathfrak B_i\subset[e^{L^{a_i}},e^{2L^{a_i}}]$,
which gives $|\mathfrak B_i|\le e^{2L^{a_i}}$, atoms $\ll e^{-L^{0.1}}$, $\sum_pp^{-2}\ll e^{-L^{0.1}}$ and $p_{\min}\ge e^{L^{0.1}}$, and
makes every bank prime odd and below $Z$; two-sided bounds on the $V_i$; and normalisation identities exact for any finite sets of
primes, namely \cite[(3.14), (3.15), (4.3)--(4.4), (4.56), (4.58)]{PD} and the list sum proving \cite[(3.18)]{PD}. The one use of interval
structure in \S\S3--4, $V_i=\log2+o(1)$ by partial summation, is replaced by \eqref{eq:A-D23}; afterwards \S\S3--4 use only that the $V_i$
are bounded above and below, and interval structure next enters \cite[\S5]{PD}, which Proposition~\ref{prop:A-maj} replaces. The deletion
is needed, not just tolerated, in three places handled below: the first row of $\widetilde g$ is non-zero modulo each mark prime, the
map $g\mapsto\widetilde g$ is bijective modulo $S_0$, and $(\ell,N)=1$ in the pad stripping.

\emph{Marks and the signed square.} Expand $W_\varpi$ by selecting one prime from each bank; let $a$ be their product and $N-mn=ah$.
Then $F(N-mn)=F(h)$, and replacing $\varpi^{\omega(N-mn)-K}$ by $\varpi^{\omega(h)}$ is exact unless the square of a selected prime
divides $N-mn$, as in \cite[(3.6)]{PD}. For fixed $m$ and a bank prime $p$, $p\nmid m$ ($m$ is prime or $Z$-rough and $p<Z$), so
$mn\equiv N\pmod{p^2}$ fixes one class of $n$, with $O(R/p^2)$ solutions; as $\sum_i\sum_{p\in\mathfrak B_i}p^{-2}\ll_Ke^{-L^{0.1}}$
these terms cost $O_A(XL^{-A})$, whatever the factorisation of $N$. Keep the full box of $(m,n)$ and extend $h\mapsto F(h)\varpi^{\omega(h)}$
by zero to $h\le0$. With a fixed bump $\eta$ on $[1,4]$ as in \cite[(3.8)]{PD}, Cauchy's inequality over $h$ bounds the square of each
dyadic marked sum by $O(X/Y)$ times
\[
\QsA:=\Bigl(\prod_iV_i\Bigr)^{-2}\sum_{h\in\mathbb Z\smallsetminus\{0\}}\Bigl|\sum_a\eta\Bigl(\frac aY\Bigr)\sum_{mn=N-ah}\alpha_m\beta_n\Bigr|^2,
\]
$a$ running over products of one prime from each $\mathfrak B_i$. This square's expansion over all $h\ne0$ is an identity; the support
condition $mn<N$ is dropped only through the Cauchy inequality.

\begin{lemma}[Root count]\label{lem:A-root}
Let $N$ be even, $U_1,U_2\ge N^\delta$, and $U_1U_2/N=N^{o(1)}$, bounded below by a fixed positive constant. Let $S_0$ be odd and
squarefree, $(S_0,N)=1$, $\log S_0\le CL^{0.98}$. For coprime odd $(u,v)\in[U_1,16U_1]\times[U_2,2U_2]$ write uniquely
\[
g=\begin{pmatrix}u&c\\ v&d\end{pmatrix},\quad ud-vc=1,\quad0\le c<u,\qquad\mathfrak f=\lfloor-Nc/u\rfloor,\quad\vartheta=\{-Nc/u\}.
\]
Uniformly in intervals $I_1\subset[1,16]$, $I_2\subset[1,2]$, $I_3\subset[0,1]$, in $g_0\in\SLtwo(\mathbb Z/2S_0\mathbb Z)$ with odd
first column modulo $2$, and in $\mathfrak f_*\bmod S_0$, the number of these $(u,v)$ with $g\equiv g_0\pmod{2S_0}$,
$\mathfrak f\equiv\mathfrak f_*\pmod{S_0}$ and $(u/U_1,v/U_2,\vartheta)\in I_1\times I_2\times I_3$ is
\begin{equation}\label{eq:A-root}
\frac{U_1U_2|I_1||I_2||I_3|}{\zeta(2)\,|\SLtwo(\mathbb Z/2S_0\mathbb Z)|\,S_0}+O\bigl(U_1U_2N^{-c_\delta}\bigr)
\end{equation}
for some $c_\delta>0$; $C$ affects only the threshold. The two completions modulo $2$ give total density $1/(3\zeta(2))$. The error is
additive, not relative for small boxes.
\end{lemma}

\begin{proof}
\emph{Case $U_1\le U_2$.} Put $q=2S_0$. For fixed $u\equiv u_*\pmod q$, the pairs $(c,v)$ modulo $uq$ with $c\equiv c_*$, $v\equiv v_*
\pmod q$ and $cv\equiv ud_*-1\pmod{uq}$ number $u\prod_{p\mid u,\,p\nmid q}(1-1/p)$, as in \cite[(3.25)--(3.28)]{PD}. Use the torus
coordinates $x_1=c/(uq)$, $x_2=v/(uq)$ and $x_3=-2Nc/(uq)=(-Nc/u)/S_0$: the conditions are $x_1\in[0,1/q)$ and
$x_3\in(\mathfrak f_*+I_3)/S_0\pmod1$, and $x_3$ is a function of $x_1$. Split the range of $v$ into periods of length $uq$, smooth the
indicators at width $U_1^{-1/1000}$, and cut frequencies at $F_0=U_1^{1/100}$; the tail is $O(U_1^{-1/10})$, and a retained triple
$(h,b,h')$ has frequency $a=h-2Nh'$ on $c$. If $b\ne0$, \cite[(3.24)]{PD} bounds the complete sums of \cite[(3.28)]{PD} by
$q^{O(1)}u^{3/4+o(1)}F_0^{1/4}$, since $(a,b,u)\le|b|$, whatever the size of $a$; the total is $O(U_1U_2q^{O(1)}U_1^{-1/5+o(1)})$. If $b=0$
and $(h,h')\ne(0,0)$, then $a\ne0$ as $N>F_0$; the sums are Ramanujan sums, $\ll q^{O(1)}(a,u)u^{o(1)}$, and summing over $u$ first,
\begin{equation}\label{eq:A-G12a}
\sum_{u\asymp U_1}(a,u)=\sum_{d\mid a}\varphi(d)\#\{u\asymp U_1:\ d\mid u\}\ll U_1\tau(|a|)=U_1N^{o(1)},
\end{equation}
which gives $O(U_1U_2q^{O(1)}U_1^{-1}F_0^2N^{o(1)})$. This step admits large $(u,N)$ and every fixed $\delta$: no root is discarded. The
zero mode and the strips give the volume with error $O(U_1U_2q^{O(1)}U_1^{-1/1000+o(1)})$; averaging $\prod_{p\mid u,\,p\nmid q}(1-1/p)$
over $u\equiv u_*\pmod q$, as at the end of the proof of \cite[Lemma~3.3]{PD}, gives density $\zeta(2)^{-1}\prod_{p\mid q}(1-p^{-2})^{-1}$,
and $|\SLtwo(\mathbb Z/q\mathbb Z)|=q^3\prod_{p\mid q}(1-p^{-2})$. All powers of $q$ are $N^{o(1)}$, so $c_\delta=\delta/1000-o(1)$ works.

\emph{Case $U_2<U_1$.} Interchange the coordinates, with the determinant sign reversed, as in \cite[Lemma~3.3]{PD}, using
$-Nc/u=-Nd/v+N/(uv)$. Track the full circle coordinate $(-Nc/u)/S_0\bmod1$, whose interval $(\mathfrak f_*+I_3)/S_0$ encodes both
$\mathfrak f\bmod S_0$ and $\vartheta$; the translation $N/(uvS_0)$ and its normalised derivatives are bounded as $N/(U_1U_2)=O(1)$. Freeze
it on rectangles of side $\min(U_1,U_2)^{-\varepsilon_1}$, $\varepsilon_1$ small after $c_\delta$, and enlarge or shrink the torus intervals
by $O(\min(U_1,U_2)^{-\varepsilon_1})$: a power saving remains.
\end{proof}

\emph{Line distribution.} Put $\widetilde g=g\operatorname{diag}(1,N)\bigl(\begin{smallmatrix}1&\mathfrak f\\0&1\end{smallmatrix}\bigr)
=\bigl(\begin{smallmatrix}u&-u\vartheta\\ v&w\end{smallmatrix}\bigr)$, of determinant $N$. For fixed $\mathfrak f\bmod S_0$ this right
multiplication is a bijection from $\SLtwo(\mathbb Z/S_0\mathbb Z)$ onto the matrices of determinant $N$ modulo $S_0$, as $(N,S_0)=1$; at
$p\mid S_0$ the first row maps $(u,c)\mapsto(u,u\mathfrak f+Nc)$, a bijection of non-zero rows. So the kernels of the first row at the
primes of $S_0$ are uniform on $\mathbb P^1(\mathbb F_p)$, independent over these primes and, by Lemma~\ref{lem:A-root}, of the real root
data, in its additive sense; summing residue conditions costs $S_0^{O(1)}=N^{o(1)}$.

\emph{Class lattices.} Let $\mathbb P^1(\mathbb Z/N\mathbb Z)$ be the orbits of unimodular pairs modulo $N$ under units, and for
$C=[(a',b')]$ put $\Lambda_C=\{(x,y)\in\mathbb Z^2:\ a'y-b'x\equiv0\pmod N\}$, of index $N$ since $(a',b',N)=1$. A primitive
$P\in\mathbb Z^2$ lies in exactly one $\Lambda_{[P]}$ (a unimodular vector on its line is a unit multiple) and is primitive there. The
columns of $\widetilde g$ lie in $\Lambda_{[P]}$ for the root $P=(u,v)$, the second being $\mathfrak fP$ plus $N$ times an integral
vector; equal indices give $\widetilde g\mathbb Z^2=\Lambda_{[P]}$. These facts do not use the parity of $N$.
For the classes $C=[(1,\varrho)]$ with $\varrho$ a unit modulo $N$, the lattices $\Lambda_C$, and coordinates relative to a basis
$g\operatorname{diag}(1,N)U$ of determinant $N$ with $U$ unimodular, also appear in Guo's proof of his reflected theorem
\cite[\S3]{Guo}.

\emph{The squares.} With $\QsA$ as above define, as in Definition~\ref{def:squares} with $L$ in place of $L_x$ and the marks of this
subsection,
\[
\QmA:=\Bigl(\prod_iV_i\Bigr)^{-2}\sum_{a,b}\eta\Bigl(\frac aY\Bigr)\eta\Bigl(\frac bY\Bigr)\sum_{m,n,r,s}\alpha_m\overline{\alpha_r}
\beta_n\overline{\beta_s}\,H_N(bmn-ars;a,b),
\]
where $H_N(T;a,b)=\one_{N\mid T}\psi_1(T/(NY))\int_{\mathfrak M_1}e(\phi(T/N-b+a))\,d\phi$ (Lemma~\ref{lem:kernel}(i)), $\psi_1=1$ on
$[-4,4]$ and $\mathfrak M_1=\bigcup_{q\le L^{A_0}}\bigcup_{(a_0,q)=1}\{\phi:\|\phi-a_0/q\|\le2L^{A_0}/Y\}$. Both squares include pairs
$(a,b)$ sharing a prime; for coprime $a,b$ the equations $mn=N-ah$, $rs=N-bh$ amount to $T:=bmn-ars=N(b-a)$
(Lemma~\ref{lem:kernel}(ii)).

\begin{proposition}[Reflected determinant comparison]\label{prop:A-det}
Assume the inputs from \cite{PD}. Let $N$ be even, fix $\delta,C,\varpi$, let $M,R\ge N^\delta$ with $X=MR\asymp N$, and let $\alpha$,
$\beta$ be supported on $Z$-rough units modulo $N$ in $[M,2M]$ and $[R,2R]$ with $|\alpha_m|,|\beta_n|\le L^C$. For every $A$, if $A_0$
and then $K$ are large in terms of $A,\delta,C,\varpi$, independently of the $a_i$ and of $N$, then for every $Y\in2^{\mathbb Z}$
\begin{equation}\label{eq:A-G15}
\bigl|\QsA-\QmA\bigr|\ll_AXYL^{-A}.
\end{equation}
\end{proposition}

\begin{proof}
We follow \cite[Proposition~4.1]{PD} and record the changes. Its pads are $J=\lfloor L^{0.01}\rfloor$, $\Mpad=J+1$,
$R_0=\lceil L^{1/2}/2\rceil$, a pad product $D\asymp d_0$ and $H=d_0Y$ \cite[(3.13)]{PD}; put $U_1=HM$, $U_2=R$, with physical endpoints
$P_0=(Dbm,s)$, $Q_0=(Dar,n)$. As $U_1U_2=HX\asymp HN$ and $H=N^{o(1)}$, Lemma~\ref{lem:A-root} applies.

\emph{State space and dictionary.} For each class $C$ reducing to odd--odd modulo $2$ take the lattice-primitive positions of
$\Lambda_C\cap([U_1,16U_1]\times[U_2,2U_2])$, with the lists and measure $\prod_iV_i^{-\Mpad}$ of \cite[(3.14)]{PD}, and form the disjoint
union over $C$; a non-primitive ambient vector may give several states, no parity or odd-prime mask is placed on intermediate positions,
and only the original ambient-primitive odd roots are averaged at the end. For a root $P_0=(u,v)$, integral $z,z'$ and
$\tau(z):=z_1-\vartheta z_2$,
\[
\det(P_0,\widetilde gz)=Nz_2,\quad\det(\widetilde gz,\widetilde gz')=N\det(z,z'),\quad(\widetilde gz)_1=u\tau(z),\quad(\widetilde gz)_2
=v\tau(z)+Nz_2/u,
\]
so the box becomes the tilted region
\begin{equation}\label{eq:A-G16}
s_1\tau(z)\in[1,16],\qquad t_1\tau(z)+\frac N{s_1U_1U_2}z_2\in[1,2],\qquad s_1=\frac u{U_1},\ t_1=\frac v{U_2};
\end{equation}
thus $\tau(z)\asymp1$ and $|z_1|+|z_2|=O(H)$. A mark prime $p$ divides the first physical coordinate exactly when $[z]_p$ is the kernel
line of the first row $(u,-u\vartheta)$, which is non-zero modulo $p$ since $p\nmid N=\det\widetilde g$. Use the row operation of
\cite[(3.15)]{PD}, the list symmetrisations, the damping and the good-state projection with $\det(P,Q)/N$ in place of the determinant;
the target is again $\det(z,z')/D=b-a$. The two good tests of \cite[\S3.2]{PD} are applied to the \emph{tested ratio}
\[
r(z):=\frac{\tau(w_z)}{\tau(z)}=\frac{(\widetilde gw_z)_1}{(\widetilde gz)_1}\pmod1,\qquad w_z\in\mathbb Z^2,\ \det(z,w_z)=1,
\]
well defined because $w_z\mapsto w_z+jz$ adds $j$. At the root $r(e_1)=-\vartheta$, uniform by Lemma~\ref{lem:A-root}; this is what the
measure bound \cite[Lemma~3.2]{PD} is integrated against. (The ratio of \cite{PD} needs a determinant-one completion, which does not
exist at an ambient non-primitive lattice position.) Each part of the moment proof then uses pointwise estimates of \cite{PD} after the
dictionary, not the fixed-shift proposition at a moving shift:
\begin{itemize}
\item \cite[Lemma~3.4]{PD} and \cite[(3.30)--(3.34)]{PD}: Lemma~\ref{lem:A-root} replaces \cite[Lemma~3.3]{PD}. Paths and labels have
complexity $e^{O_K(L^{0.73})}$, the Bonferroni degree is $L^{0.76}$, $\log S_0=O_K(L^{0.96})$, and there are $(2S_0)^3S_0=e^{o(L)}$ residue
matrices. The faces of \eqref{eq:A-G16} have transverse derivatives $\asymp1$ ($\tau\asymp1$, $N/(U_1U_2)=O(1/H)$) and other derivatives
$N^{o(1)}$; the good tests are monotone in $\vartheta$, with derivatives of modulus $1/\tau(z)^2\asymp1$. A grid of side $N^{-c_\delta/8}$
has $O(N^{3c_\delta/8})$ cubes, so discrepancy and boundary errors save a fixed power $N^{-c}$; and a fixed power $N^{-c}$ is below
$L^{-AR_0}$ for every fixed $A$, since $R_0\asymp L^{1/2}$.
\item \cite[\S\S4.1--4.3]{PD}: the equalities use the integral $\det(z,z')=\det(P,Q)/N$, primitive $z$ and independent projective lines
(``$p\mid D$ implies $\det(z,z')\equiv0\pmod p$, and primitivity implies $[z]_p=[z']_p$''), all unchanged; the tilted indicator is an
endpoint multiplier at every position; initial and final positions are $e_1$.
\item \cite[(4.20)--(4.25)]{PD}: a target is $z'=jw_z+lz$ with $|l+j\tau(w_z)/\tau(z)|=O(1)$, and $\tau(z')/\tau(z)\in[1/16,16]$ by the first face; so
there are $O(1)$ targets at a fixed determinant, $O(Y)$ comparison determinants and comparison multiplier $O(L^{3A_0}/Y)$, and no physical
displacement or ambient index occurs.
\item \cite[\S4.5]{PD}: partition by $z_2/\tau(z)$, with the cell identity $z_2'\tau(z)-z_2\tau(z')=\det(z,z')$. The shared-label lattice
has covolume $D$ and region $|l|\ll Y$, $|h'+l\alpha'|\ll1$, $\alpha'=D\tau(w_z)/\tau(z)$; the first good test gives a box $A'B'\ll Y$ with
$Y^{0.1}\le A',B'\le Y^{0.9}$; unimodular changes preserve $\det/D$, and \cite[(4.32)]{PD} gives \cite[(4.33)]{PD}. Tilted cutoffs are
endpoint diagonal multipliers, which \cite{PD} allows after its (4.29).
\item \cite[\S\S4.6--4.7]{PD}: only the ban, $p_*\nmid D$ and $p_*\ge e^{L^{a_{i_*}}}$ are used; the shared-label lattice is invertible
modulo $p_*$, a prescribed line has $O(A'B'/p_*+\max(A',B'))$ points, and $N$ does not appear after the dictionary.
\item \cite[\S4.8]{PD}: the fresh atom bound is $e^{-L^{0.1}}$ up to fixed factors; low-rank terms keep signed contractions and
high-rank terms one atom saving per independent equality.
\item \cite[\S4.9]{PD}: \cite[Lemma~3.2]{PD} is integrated over $\vartheta$ at the root, where $r(e_1)=-\vartheta$.
\end{itemize}
Consequently
\begin{equation}\label{eq:A-G17}
\sum_{P\text{ original roots}}\bigl\langle u_P,(\mathcal A\mathcal A^*)^{R_0}u_P\bigr\rangle\ll U_1U_2L^{-2R_0E_0},
\end{equation}
with no factor for the number of classes. To pass to the endpoints use a partial positive trace: in each $\Lambda_C$ partition by
$P_2/(NP_1)$ into intervals of length $H/U_1^2$. An edge has $|\det(z,z')|\ll H$, so it meets $O(1)$ blocks, and a block holds $O(H)$
lattice-primitive positions ($\det(P,Q)/N$ takes $O(H)$ values against a lattice-primitive pivot, solutions with one value differ by
multiples of the pivot, and $O(1)$ fit the box). The matrix of $(\mathcal A\mathcal A^*)^{R_0}$ on the root vectors of a block is positive
semidefinite, so its norm is at most its trace; spectral H\"older, then H\"older over all pairs (class, block) with exponents $2$,
$2R_0/(R_0-1)$, $2R_0$, give the analogue of \cite[(3.20)]{PD}, with \cite[(3.18)]{PD} on the union (endpoint vectors live on
ambient-primitive positions, each in one class) and block cost bounded as $\log H=O_K(L^{0.21})=o(R_0)$. No moments of a compressed
operator are compared.

The original endpoints on a disjoint-label edge are ambient-primitive: a common prime of $Dbm$ and $s$ exceeds $Z$, divides $T$, is
coprime to $N$, hence divides the non-zero integer $T/N$ of size $O(Y)<Z$, which is impossible; and $T\ne0$ because $b$ has a prime
dividing none of $a,r,s$. So the endpoint vectors lie in unique classes and the pairing counts exactly the signed difference. For the
goodness deletion, pad stripping and collision restoration of \cite[\S4.9]{PD}: uniformly for a bank product $\ell\asymp Y$ with
$(\ell,N)=1$, $\sum_{h:\,|N-\ell h|\asymp N}\tau(|N-\ell h|)^2\ll(N/Y)L^3$, since $\tau^2\le\tau_4$, deleting a largest factor leaves
$d\ll N^{3/4}$ of weight $\le4\tau_3(d)$, $(d,\ell)=1$ puts $h$ in one class modulo $d$, and $N^{3/4}L^2$ is absorbed as $Y=N^{o(1)}$. For
the comparison, $N\mid bk-a\ell'$ with $a,b$ units forces $O(1)$ values of $\ell'$ in its interval of length $O(N)$ per $k$, and
conversely, and $\sum_{k\asymp N}\tau(k)^2\ll NL^3$. Mark collisions have harmonic mass $e^{-L^{0.1}+O(\log L)}$, and \cite[(4.58)]{PD} is
unchanged. Sum over the $O_K(L)$ pad dyads and choose $E_0$, then $A_0$, then $K$, as in \cite[Proposition~4.1]{PD}.
\end{proof}

\begin{proposition}[The reflected major term]\label{prop:A-maj}
Assume $\QRH(7/8)$. For $\alpha$ as in Proposition~\ref{prop:A-G1}, $\beta$ as in Proposition~\ref{prop:A-det} and every $A$,
$|\QmA|\ll_AXYL^{-A}$.
\end{proposition}

\begin{proof}
Write $\phi=a_0/q+\lambda/Y$ with $q\le L^{A_0}$ and $|\lambda|\le2L^{A_0}$; the arcs are disjoint for large $N$, as reduced fractions with
denominators $\le L^{A_0}$ are $\ge L^{-2A_0}$ apart while $Y\ge e^{cL^{0.1}}$. Apply \eqref{eq:A-coset} to $X_1=bmn$, $X_2=ars$; on the
$q_1$-part split the additive phase between $X_1$ and $X_2$ with the inverse of $N$ modulo $q_1$ and expand on unit classes, and expand
$e(a_0(a-b)/q)$ on the bank variables (all variables are units modulo $Nq$, by roughness and bank deletion). This gives the exact factor
$1/\varphi(Nq_0)$ and at most $q^{12}$ fixed tuples of small characters, with coefficients bounded by $q_0$ before Cauchy's inequality is
used. The remaining kernel is smooth in $b/Y,m/M,n/R,a/Y,r/M,s/R$ with log-power derivatives, because $T/(NY)$ has scale $X/N\asymp1$; so
its Mellin separation has $L^1$ mass $L^C$, tails $L^{-A}$ beyond a polylogarithmic height (bounded with \eqref{eq:A-energyN}), and no
height comparable to $N$. After Cauchy's inequality it suffices to bound, uniformly at polylogarithmic heights and for fixed small
twists,
\begin{equation}\label{eq:A-G19}
\mathcal E:=\frac X{\varphi(Q)}\sum_{\chi\bmod Q}\bigl|\mathcal B_\chi(t)\mathcal M_\chi(t)\mathcal N_\chi(t)\bigr|^2,\qquad Q=Nq_0,
\end{equation}
the factors normalised by $1/Y$, $1/M$, $1/R$, the bank factor including $\prod_iV_i^{-1}$. Without $\mathcal B_\chi$, the product
$\mathcal M_\chi\mathcal N_\chi$ is $X^{-1}\sum_nc_n\chi(n)n^{it}$ with $|c_n|\le L^C\tau(n)$, $\sum|c_n|^2\ll XL^{C'}$ and $c_n$
independent of $\chi$, so \eqref{eq:A-energyN} bounds its energy by $L^{C'}$. Mellin-expanding $(b/Y)\eta(b/Y)e(\pm\lambda b/Y)$, one bank
supplies $V_i^{-1}\sum_{p\in\mathfrak B_i}(\chi\psi_b)(p)p^{iv}/p$ and the others have modulus $\le1$; by Lemma~\ref{lem:A-short},
$\mathcal B_\chi$ is smaller than every power of $L$ unless $\chi\psi_b$ is principal modulo $Qq_1$. For a fixed twist at most one $\chi$ is
exceptional; it is induced from a character of conductor dividing $q_0$, so its twist on $m$ has conductor dividing $q\le L^{A_0}$, and
Lemma~\ref{lem:A-pmr} (with $\one_{(m,N)=1}$, and $\delta/2$, as $M\le X/R\le N^{1-\delta/2}$) gives $\mathcal M_\chi\ll L^{-A'}$; bound
$\mathcal N_\chi$, $\mathcal B_\chi$ trivially and use $X/\varphi(Q)\ll\log\log N$. Choose $A'$ after the logarithmic costs. The strips of the
bank sums are treated inside the energy bound, before summing characters, with normalised mass $O(L^{-B_1})$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:A-G1}]
The square of each dyadic marked sum is $O(X/Y)\QsA$, which is $\ll X^2L^{-A'}$ by Propositions~\ref{prop:A-det} and~\ref{prop:A-maj}.
Choose $A'$ before $K$ and sum over the polynomially many dyads and Mellin integrals.
\end{proof}

\emph{The invariant test.} Let $\mathfrak B=\bigcup_i\mathfrak B_i\subset S$ and $A_{\mathfrak B}(u)=\tau_k(u_{\mathfrak B'})
-\tau_k(u_{S\setminus\mathfrak B})M_k(u_{S'})/V_y$, which is invariant under the bank primes. Off integers divisible by the square of a
bank prime, $\tau_k(u)=k^{\omega(u)}\tau_k(u_{\mathfrak B'})$ and $\tau_k(u_S)=k^{\omega(u)}\tau_k(u_{S\setminus\mathfrak B})$, so
\begin{equation}\label{eq:A-invtest}
\xi_k(u)W_{1/(2k)}(u)=k^KA_{\mathfrak B}(u)W_{1/2}(u).
\end{equation}
Truncate to $L^{-B_0}A_{\mathfrak B}\one_{|A_{\mathfrak B}|\le L^{B_0}}$, removing the tail by Lemma~\ref{lem:A-moments}(i); the exponents are
chosen before $K$, and $k^K$ affects only the threshold. So Proposition~\ref{prop:A-G1} applies with this $F$ and $\varpi=1/2$.

\subsection{The reflected centred invariant correlation}\label{ssec:A-G2}

Take the bank families of \cite[(4.6)]{HLWW}: disjoint small banks in $[e^{L^{0.245}},e^{L^{0.249}}]$ and big banks in
$[e^{L^{0.34}},e^{L^{0.39}}]$, each of reciprocal mass bounded above and below, $O(\log L)$ in each family. Select at least $c\log L$
banks from each family ($c>0$ fixed), delete the primes dividing $N$, and write $\mathcal P_g$ for the resulting sets,
$V_g=\sum_{p\in\mathcal P_g}1/p$, $\omega_g(u)=\#\{p\in\mathcal P_g:p\mid u\}$, and $\mathcal P$ for their union; these primes exceed $Z$. Put
$A_{\mathcal P}(u)=\tau_k(u_{\mathcal P'})-\tau_k(u_{S\setminus\mathcal P})M_k(u_{S'})/V_y$ and
$\Omega_{\mathcal P}(u)=\prod_gV_g^{-1}\one_{\omega_g(u)=1}$.

\begin{proposition}\label{prop:A-G2}
Assume $\QRH(7/8)$ and the inputs from \cite{WDG}, \cite{Walsh} and \cite{HLWW}. Let $\mathfrak h(u)=\mathfrak h(u_{S\setminus\mathcal P})$ with
$|\mathfrak h|\le L^C$, and let $\mathfrak t(pv)=\mathfrak t(v)$ for $p\in\mathcal P$, $|\mathfrak t(v)|\le L^C\tau_j(v_{\mathcal P'})$, and
$\mathfrak t(v)=0$ unless $P^-(v)>Z$. For fixed $k,j,c,C,A$ and $\Phi\in C_c^\infty((0,1))$,
\begin{equation}\label{eq:A-G2}
\sum_{0<u<N}\Phi(u/N)\,\mathfrak h(u)A_{\mathcal P}(u)\,\mathfrak t(N-u)\,\Omega_{\mathcal P}(u)\Omega_{\mathcal P}(N-u)\ll NL^{-A},
\end{equation}
uniformly in $N\ge3$, in the selected subfamilies and in every permitted $\mathfrak h,\mathfrak t$.
\end{proposition}

The proof works for every $N\ge3$. First impose $(u,N)=(N-u,N)=1$: otherwise a prime $p\mid N$, $p>Z$, divides both endpoints (if
$p\le Z$ divided $N-u$, then $\mathfrak t(N-u)=0$), and Lemma~\ref{lem:A-moments}, H\"older and translated moments make these terms
$\ll NL^{-A}$, also with the complete-list weights below, which are pointwise $L^{O(1)}$. Put $\mathfrak a(u)=\mathfrak h(u)A_{\mathcal P}(u)
\one_{(u,N)=1}$ and $\mathfrak t_0(v)=\mathfrak t(v)\one_{(v,N)=1}$, both invariant under $\mathcal P$. The large-prime part of the unit masks
is kept through the graph argument and removed only at the principal character in Proposition~\ref{prop:A-char}.

\begin{lemma}[Complete lists on deleted banks]\label{lem:A-lists}
For each fixed $r$ the complete-list moment bound of \cite[Lemma~2.3]{Walsh}, as used in \cite[(4.9)]{HLWW}, holds on the banks
$\mathcal P_g$ for the endpoint functions $\mathfrak a$, $\mathfrak t_0$, with a logarithmic exponent independent of the padded list
length $\Mpad$ (the threshold may depend on $\Mpad$).
\end{lemma}

\begin{proof}
Walsh's proof uses, besides \cite[Lemma~2.2]{Walsh} at scale $N/P_0$, only three facts: every list product $P_0$ consists of
$O_{\Mpad}(\log L)$ primes $\le y$, so $P_0=N^{o(1)}$; for $P_0\mid n$ composed of active primes, $|A_{\mathcal P}(n)|\ll L^{k-1}
\tau_k(n/P_0)$ and $|\mathfrak t(n)|\le L^C\tau_j(n/P_0)$, for every $\mathcal P\subset S$; and $\sum_{\text{lists}}P_0^{-1}\prod_g
V_g^{-\Mpad}\le\prod_g(\sum_{p\in\mathcal P_g}1/(V_gp))^{\Mpad}=1$ for any finite non-empty $\mathcal P_g$. The interval shape and the
bounds $1/2\le V_g\le2$ of \cite[(2.1)]{Walsh} are not used; $\mathfrak h$ and the unit masks cost a fixed power of $L$.
\end{proof}

\begin{lemma}[Ideal comparisons after deletion]\label{lem:A-ideal}
The ideal comparison family of \cite[Theorem~4.1]{WDG} exists on the deleted banks, with its coefficient exponents and probe count
chosen before $\Mpad$; its coefficients keep the separated form of \cite[Lemma~7.1]{Walsh} and use only big-bank labels.
\end{lemma}

\begin{proof}
Apply \cite[Theorem~4.1]{WDG} with two extra powers of ideal accuracy to the original selected banks (interval banks, with the fixed
bounds $1/8,1/4,1/3,2/5$). Let $\mu_g$ be their harmonic law, $\varepsilon_g\ll Le^{-L^{0.245}}$ its mass on primes dividing $N$, and
$\mu_g'$ its normalised restriction to the other primes. Compress the ideal Hilbert space to tuples of good primes; the identification
is multiplication by $(\prod_g(1-\varepsilon_g)^{-\Mpad})^{1/2}$, which commutes with permutation averaging. Conditioned on either
endpoint, one of the $O_m(\log L)$ free auxiliary labels is bad with probability $O_m(\log L\max_g\varepsilon_g)$, and the absolute row
and column bounds are $L^{C_1}$; by Schur's test, deleting these draws and changing the remaining laws to $\mu_g'$ perturb the norm by
$O_{\Mpad,m}(L^{C'}e^{-L^{0.245}})$. The raw coefficient is still $1$, the kernels are those built on the original banks, and the expansion of
\cite[Lemma~7.1]{Walsh} survives restriction, with count and supremum mass $L^{C_1}$, $C_1$ independent of $\Mpad$.
\end{proof}

\begin{proposition}[Large displacement]\label{prop:A-disp}
In \cite[Definition~3.3]{WDG} replace the multiplier $k$ by a non-zero integer $h$ coprime to every bank prime, keeping the other
definitions and the full integer position space. Under the ideal-norm hypothesis of \cite[Theorem~3.5]{WDG}, uniformly in $h$,
\begin{equation}\label{eq:A-G21}
\sum_{n\in I}\bigl\langle u_n,(\mathcal A\mathcal A^*)^{R_D}u_n\bigr\rangle\ll|I|L^{-2R_DE},\qquad R_D=\lceil L^{0.52}\rceil,\ I=[X,2X),\
N^{\gamma_1}\le X\le N^{1/\gamma_1}.
\end{equation}
If the maximal displacement is $|h|D_{\max}$ with $\log D_{\max}=o(R_D)$, then for mark-independent $f$ on $[X,2X)$ and $g$ with
$\|f\|_2,\|g\|_2\le X^{1/2}L^{C_3}$ and $\|f\|_r^r\ll XL^{C_r}$ for a fixed $r>2$, uniformly in $h$,
\begin{equation}\label{eq:A-G22}
|\langle f,\mathcal Ag\rangle|\ll XL^{-E+2C_3}.
\end{equation}
\end{proposition}

\begin{proof}
\cite[Theorem~3.5]{WDG} is printed for polylogarithmic displacement; every use of the displacement in its proof survives. (1)
\cite[Lemma~3.4]{WDG}: the absolute bounds use no property of positions beyond divisibility and translation. (2) \cite[Lemma~3.6]{WDG}: a
path fixes offsets with $h_{i+1}-h_i=\pm hD_i$, whose sizes never enter; active congruences are incompatible or fix a class modulo
$Q_{\mathrm{act}}$ with $\log Q_{\mathrm{act}}=O_{\Mpad}(R_DL^{d}\log L)=o(L)$, $d<0.47$; each CRT counting error is $O(1)$ for any
residue, and the relative error $e^{-\gamma_1L+o(L)}$ is absorbed by the path mass $L^{O(R_D)}$; the return condition is the exact Fourier
identity for $\sum\pm hD_i=0$. (3) \cite[\S3.3, (3.12)--(3.14)]{WDG}: identities for residues; ``every group prime exceeds $|k|$'' serves
only to infer $p\mid D$ from $p\mid hD$, which $p\nmid h$ supplies, keeping the entry/exit exclusion and the factor $V_g^{-r}/(pb_p)$. (4)
\cite[\S\S3.4--3.5]{WDG}: residues translate by $\pm hD$, a permutation of the residue spaces; nothing else changes. (5)
\cite[Lemma~3.9]{WDG}: a promotion requires $r'\pm hD_BD_S\equiv0\pmod p$ with $p\nmid D$, and $h$, $D_B$ and the small-label product are
units modulo $p$, so each pending particle permits at most one omitted product, as in its (3.31). (6) \cite[Lemma~3.10]{WDG}: Fourier
transformation turns translation by $\pm hD$ into $e(\pm\Theta D_B)$, and the ideal hypothesis is a supremum over all real $\Theta$. (7)
\cite[\S3.8]{WDG}: (3.40)--(3.43) involve prime labels, not $h$, and the choices of its (3.37) give \eqref{eq:A-G21}.

For the pairing, \cite[Corollary~3.11]{WDG} uses blocks of size $\max|kD|$; instead, in each residue class modulo $|h|$, partition the
source positions into blocks of at most $\lceil D_{\max}\rceil$ consecutive positions of the progression. Each block meets $O(1)$
neighbouring blocks of its class, with bounded overlap over all classes together. For mark-independent $f$ with $\sup|f_n|\le e^{O(\sqrt L)}$,
spectral H\"older and positivity give for a block $J$
\[
|\langle f_J,\mathcal Ag_J\rangle|\le\|g_J\|\,\|f_J\|^{1-1/R_D}\Bigl(\sum_{n\in J}|f_n|^2\sum_{n\in J}\bigl\langle u_n,(\mathcal A
\mathcal A^*)^{R_D}u_n\bigr\rangle\Bigr)^{1/(2R_D)},
\]
where $(\sum_J|f_n|^2)^{1/(2R_D)}\le(D_{\max}e^{O(\sqrt L)})^{1/(2R_D)}=O(1)$; H\"older over blocks with exponents $2$, $2R_D/(R_D-1)$,
$2R_D$ and \eqref{eq:A-G21} give \eqref{eq:A-G22}, with no factor $|h|$. For unbounded $f$ clip at $e^{\sqrt L}$ as in the proof of
\cite[Theorem~7.2]{Walsh}, using $\|f_{\mathrm{tail}}\|_2^2\le e^{-(r-2)\sqrt L}\|f\|_r^r$ and the absolute Schur bound, and work with the
represented, uncompressed operator, extending exact-count endpoint vectors by zero (this keeps norms and mark independence); then
$\langle f,P_M\mathcal AP_Mg\rangle=\langle f,\mathcal Ag\rangle$, as in \cite[(7.14)]{Walsh}. No higher moments of $P_M\mathcal AP_M$ and
$\mathcal A$ are compared. At $h=-N$, $\log D_{\max}=O_{\Mpad}(L^{0.39}\log L)=o(R_D)$.
\end{proof}

\begin{lemma}[Exact comparisons]\label{lem:A-comp}
For lists of length $t_g$, distinct within each bank, put $W^b_{\boldsymbol t}(u)=\prod_g(V_g^{-t_g}\one_{\omega_g(u)=t_g})
\sum_{\boldsymbol p\mid u}b(\boldsymbol p)$, and $\Psi(t)=t\Phi(t)$. There are a fixed integer $m$ and finitely many comparison terms with
\begin{equation}\label{eq:A-G23}
\Sigma_0+\sum_\nu c_\nu\Sigma_\nu=O(L^{-A}),\qquad\#\{\nu\}+\sum_\nu|c_\nu|\le L^{C_1},
\end{equation}
where $\Sigma_0=\sum_u\frac{\Psi(u/N)}u\mathfrak a(u)\mathfrak t_0(N-u)\Omega_{\mathcal P}(u)\Omega_{\mathcal P}(N-u)$ and
\begin{equation}\label{eq:A-G24}
\Sigma_\nu=\mathbb E_{\boldsymbol d_1,\boldsymbol d_2}a_\nu(\boldsymbol d_1)b_\nu(\boldsymbol d_2)\sum_w\frac{\Psi(w/(ND_1D_2))}w\,
\mathfrak a(w)\mathfrak t_0(ND_1D_2-w)W^{u_\nu}_{\boldsymbol t}(w)W^{v_\nu}_{\boldsymbol t}(ND_1D_2-w).
\end{equation}
Auxiliary draws use $\mu_g(p)=1/(V_gp)$; each big-bank block has a non-empty auxiliary product $D_i$ with at most $m$ draws per bank, and
small banks have none; $t_g=1+r_g$, $0\le r_g\le m$, $r_g=0$ on small banks; the coefficients have modulus $\le1$ and $u_\nu,v_\nu$ depend
only on big-bank lists. All exponents are independent of $\Mpad$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:A-ideal} and Proposition~\ref{prop:A-disp} with $h=-N$ and endpoint weights $\mathfrak a(n)$ and $\mathfrak t_0(-n')$ on
negative target positions; the $r=2,4$ moments of the pairing are Lemma~\ref{lem:A-lists}, over the positive integers $-n'$ of the size of
the source dyad, and all positions have size $N^{1+o(1)}$. At $h=-N$ there is a localisation issue absent for fixed $h$: on
$\Psi(n/(ND))$, $-n'=ND-n$ is positive and comparable to $n$. For each source dyad insert a target cutoff equal to $1$ there, and keep it
through the Mellin separation of $\Psi(n/(ND))$ (the $D$-phase is the operator's $\zeta$, the $n$-phase is mark-independent); its norm is
covered by Lemma~\ref{lem:A-lists}. Fix $|\zeta|\le L$ before choosing the ideal family, and bound the omitted tails, by integration by
parts, against the absolute Schur bound. With $D_R$ the product of the shared labels, the endpoints are $n=D_Rw$ and $n'=D_R(w-ND_1D_2)$;
invariance removes $D_R$ from both endpoint functions, the harmonic factor gives $1/D_R$, and the normalisation in bank $g$ is exactly
$V_g^{-\Mpad-t_g}/(D_R)_g=V_g^{-2t_g}\prod_{p\text{ shared in }g}(V_gp)^{-1}$, so the shared draws become independent harmonic laws, and
\cite[Lemma~7.1]{Walsh} gives the separated coefficients. The exclusions of \cite[(4.10)--(4.11)]{HLWW} remain negligible: $w$ and
$v=ND_1D_2-w$ are $N^{1+o(1)}$; bad shared choices have mass $L^{O_{\Mpad}(1)}e^{-L^{0.245}}$; for an auxiliary $p\mid D_1D_2$, $p\mid w$ is
equivalent to $p\mid v$, and H\"older with fourth moments bounds these terms by $L^{C'}p^{-1/2}$; and a retained prime dividing $w$ and $v$
divides $ND_1D_2$ but not $N$, hence divides $D_1D_2$. This replaces the use of $p>|h|$ in \cite{HLWW}. The list factors cost $\prod_g(t_g!)V_g^{-t_g}=L^{O_m(1)}$.
\end{proof}

\emph{Fourier reduction.} Restrict $D_i$ to dyads $[H_i,2H_i)$, and put $\Haux=H_1H_2$ and $Y_*=N\Haux$; then $H_i\ge e^{L^{0.34}-O(1)}$
and $\log\Haux=O_m(L^{0.39}\log L)$. Mellin separation of $w/(ND_1D_2)$ reduces $\Sigma_\nu$ to integrals, of polylogarithmic $L^1$ mass,
of $Y_*^{-1}\mathbb Ea(D_1)b(D_2)\sum_uf_1(u)f_2(ND_1D_2-u)$, with
\begin{equation}\label{eq:A-G26}
f_1(u)=\Upsilon_1(u/Y_*)u^{i\sigma}\mathfrak a(u)W^{b_1}_{\boldsymbol t}(u),\qquad f_2(v)=\Upsilon_2(v/Y_*)\mathfrak t_0(v)W^{b_2}_{\boldsymbol t}(v),
\end{equation}
supported on integers $\asymp Y_*$, $\|f_i\|_2^2\ll Y_*L^C$, $\Upsilon_1,\Upsilon_2$ smooth cutoffs, $b_1,b_2$ tuple tests on big-bank lists, and $|\sigma|\le L^D$. With
$\widehat f(\kappa)=\sum_uf(u)e(\kappa u)$ and $m(\phi)=\mathbb Ea(D_1)b(D_2)e(-\phi D_1D_2)$ the sum is
$Y_*^{-1}\int\widehat{f_1}\widehat{f_2}(\kappa)m(N\kappa)\,d\kappa$. \cite[Lemma~6.2]{Walsh} applies to the deleted banks (it allows any
disjoint sets of primes with $V_g\asymp1$, at most $m$ draws per bank, and tuple tests after conditioning): with Dirichlet approximation
at denominator $\Haux/L^{B_0-1}$ it gives $m(\phi)\ll L^{-A'}$ off $\phi=a/q+\lambda/\Haux$, $q,|\lambda|\le L^{B_0}$, and Parseval bounds
that part. On these arcs, using all $N$ inverse branches, $N^{-1}\sum_{r\bmod N}\widehat{f_1}\widehat{f_2}((r+\phi)/N)=\sum_{N\mid u+v}
f_1(u)f_2(v)e(\phi(u+v)/N)$, with prefactor $1/(Y_*\Haux)=N/Y_*^2$. So it suffices to prove, for every $A$,
\begin{equation}\label{eq:A-G29}
\sum_{N\mid u+v}f_1(u)f_2(v)\,e\Bigl(\frac{a(u+v)}{Nq}\Bigr)e\Bigl(\frac{\lambda(u+v)}{Y_*}\Bigr)\ll\frac{Y_*^2}NL^{-A};
\end{equation}
a bound with $Y_*^2$ in place of $Y_*^2/N$ would not close the argument.

\begin{proposition}[Large-character comparison]\label{prop:A-char}
Assume $\QRH(7/8)$. Then \eqref{eq:A-G29} holds, uniformly in all the data above.
\end{proposition}

\begin{proof}
Absorb $e(\lambda u/Y_*)$, $e(\lambda v/Y_*)$ into the cutoffs, split $q=q_0q_1$ and apply \eqref{eq:A-coset} with $Q=Nq_0$, $X_1=u$,
$X_2=-v$. Keep $b_\chi(-v)$ on the target side, expanded in small characters modulo $q_0$ with $\chi$-dependent coefficients bounded by
$q_0$. On the $q_1$-part the phase splits into bounded periodic functions of $u$ and of $v$; the target one is left unexpanded. The
source need not be a unit modulo $q_1$: with $d=(u,q_1)$, write $u=dz$ and expand on the units modulo $q_1/d$, so the source twist is
$\chi(u)\psi(u/d)$ with $d\le L^{B_0}$ and $(d,N)=1$. For each of the polylogarithmically many terms put
$\mathcal F_\chi=Y_*^{-1}\sum_uf_{1,d}(u)\chi(u)\psi(u/d)$ and $\mathcal G_\chi=Y_*^{-1}\sum_vf_{2,*}(v)\overline{\chi(-v)}$, with
coefficients independent of $\chi$; it is enough to prove
\begin{equation}\label{eq:A-G211}
\sum_{\chi\bmod Q}|\mathcal F_\chi\mathcal G_\chi|\ll_AL^{-A},
\end{equation}
since \eqref{eq:A-coset} then gives $Y_*^2L^{-A}/\varphi(Q)$ and $N/\varphi(Q)\ll\log\log N$.

Choose one selected small bank $\mathcal P_g$; since $t_g=1$ there and $b_1$ uses only big lists, each $u$ counted in $\mathcal F$ has a
unique prime divisor $p\in\mathcal P_g$. The $u\asymp Y_*$ with $p^2\mid u$ number $\le Y_*e^{-cL^{0.245}}$ and have $\sum|f_1|^2\ll
Y_*L^Ce^{-cL^{0.245}}$; this error is handled after the character expansion, by \eqref{eq:A-ortho} with $Q\ll Y_*$ and Cauchy's inequality
against $\mathcal G$ (not by a bound per character summed over $Q$ characters). Now $u=dpm$, with $m$ free of primes of $\mathcal P_g$; the
other conditions do not depend on $p$, since $\mathfrak h$ and $A_{\mathcal P}$ are invariant, the other lists are from disjoint banks
and $p>q_1$, and the unit mask becomes $(m,N)=1$. For $p$ in a dyad $[P,2P]$, $e^{L^{0.245}}/2\le P\le e^{L^{0.249}}$, the scale
$T=Y_*/(dP)$ has $T/Q=\Haux/(dPq_0)$ larger than every power of $L$, and Mellin separation writes $\mathcal F_\chi$ through integrals of
logarithmic $L^1$ mass of
\[
\frac{\chi(d)}{dV_g}\Bigl(\frac1P\sum_{p\in\mathcal P_g\cap[P,2P]}(\chi\psi)(p)p^{it}w\Bigl(\frac pP\Bigr)\Bigr)\Bigl(\frac1T\sum_{m\asymp T}
c_m(\chi\psi)(m)m^{is}\Bigr),\qquad\sum|c_m|^2\ll TL^C,
\]
with exponents depending on $m,k,j,C$ but not on $\Mpad$. By \eqref{eq:A-energy} the second factor and $\mathcal G_\chi$ have character
mean squares $\ll L^C$ (as $T,Y_*\gg Q$), so Cauchy's inequality lets the supremum of the prime factor be taken outside, and by
Lemma~\ref{lem:A-short} it is $\ll L^{-A'}$ whenever $\chi\psi$ is non-principal modulo $Q(q_1/d)$. Strips and Mellin tails are bounded at
each height by \eqref{eq:A-energy}, with normalised mass $O(L^{-B_1}+1/P)$, before the sum over $\chi$.

Since $(Q,q_1/d)=1$, $\chi\psi$ is principal only if $\chi$ and $\psi$ both are: one exception per stratum, treated by exact centring.
Remove the part of the unit mask from primes $p\mid N$, $p>y$, at cost $\ll L^Ce^{-cL^{0.4}}$ (H\"older, fourth moments,
$\sum_{p\mid N,\,p>y}1/p\ll L/y$). What remains depends on $u$ only through the $S$-record $A=u_S$, and for $u=Av$, $(v,S)=1$,
$A_{\mathcal P}(Av)=\tau_k(A_{S\setminus\mathcal P})\{\tau_k(v)-M_k(v)/V_y\}$, with record coefficient $\ll L^C\tau_k(A)$.
\cite[Lemma~5.2]{Walsh} with $R=Y_*=N^{1+o(1)}$, $q=1$, $j=K=k$, $b_A=1$ (absolute values in its (5.4); fixed compact interior support,
log-power derivatives, heights $\le L^D$) gives $|\mathcal F_\chi|\ll L^{C'}e^{-cL^{1/10}}$, and the target is $O(L^C)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:A-G2}]
By Proposition~\ref{prop:A-char} every comparison in \eqref{eq:A-G24} is smaller than every power of $L$; with accuracy above $C_1$ in
\eqref{eq:A-G23}, $\Sigma_0\ll L^{-A}$, which is \eqref{eq:A-G2} as $\Psi(u/N)/u=\Phi(u/N)/N$. The parameters are chosen in this order: the
target graph accuracy from the exponents of Lemma~\ref{lem:A-lists}; the ideal accuracy; the probes $m$ and coefficient exponents; then
$\Mpad$, large for the rare transfers. The accuracy in Proposition~\ref{prop:A-char} comes after the coefficient exponent. No estimate
whose exponent grows with $\Mpad$ feeds back into its choice; exponentially small errors may have constants depending on $\Mpad$.
\end{proof}

\subsection{Proof of Theorem~A for even \texorpdfstring{$N$}{N}}\label{ssec:A-assembly}

We use the finite-convolution and Boolean identities of \cite[\S\S3, 5--6]{HLWW} with Lemma~\ref{lem:A-env}; no other shifted-convolution
estimate enters. Let $N$ be even, fix $\Phi\ge0$ in $C_c^\infty((0,1))$ and one mark system, and write $W=W_{1/(2k)}$.

\emph{Steps 1--2: sieve, and primes to the rough model.} Fix a large even $s$ and $\gamma=c_0/(8s+8)$. Lemma~\ref{lem:A-small}(ii) controls
the centred sum over $N^\gamma$-rough integers at the prime scale; the complement is a finite convolution expansion with between $2$
and $1/\gamma$ prime factors $>N^\gamma$, repeated factors contributing $N^{1-\gamma+o(1)}$. With $a(m)=\one_{P^-(m)>Z}/(V(Z)\log m)$,
$m>N^\gamma$, telescope one prime coefficient at a time on each dyadic box: each difference is a sum \eqref{eq:A-G1}, with the other
variables as $\beta$ (truncated to $|\beta|\le L^C$ by Lemma~\ref{lem:A-moments}(i) and H\"older) and the test of \eqref{eq:A-invtest}; apply Proposition~\ref{prop:A-G1} at the box's
$\delta$ and sum over the polynomially many boxes.

\emph{Step 3: invariance.} With $\mathcal C$ the union of the bank families of \S\ref{ssec:A-G2}, replace $a$ by
$\widetilde a(m)=\one_{P^-(m)>Z}\one_{m_{\mathcal C'}>N^\gamma}/(V(Z)\log m_{\mathcal C'})$, invariant under $\mathcal C$. Removing
$m_{\mathcal C}$ changes the logarithm by $O(\sqrt L)$ outside small-record tails, a relative change $O(L^{-1/2})$, controlled by
Lemma~\ref{lem:A-env}(iii) over $O(L^{j-1})$ product boxes; for $j\ge2$ the threshold crossing confines one logarithmic coordinate to width
$O(\sqrt L)$, so $O(L^{j-3/2})$ boxes give $O(C_k(N)NL^{k-5/2})$. This is the reflected form of \cite[\S5.2]{HLWW}.

\emph{Step 4: the marked centred estimate.} By Lemma~\ref{lem:A-env}(ii) restrict to pairs in which enough banks contain exactly one prime
at both endpoints: at $p\nmid N$ the pair law is $\mu_{k,j}$, each bank succeeds with probability bounded below, independently, and
Chernoff bounds give $O(C_k(N)NL^{k-2-\eta'})$, $\eta'>0$ fixed. Expand by the Boolean identity \cite[(5.18)]{HLWW}, of mass
$3^{O(\log L)}=L^{O(1)}$. After removing selected squares, with $r$ selected banks and $\mathfrak t(v)=\widetilde a^{*j}(v_{\mathcal P'})$
(invariant, zero unless $P^-(v)>Z$, $|\mathfrak t(v)|\le(\gamma LV(Z))^{-j}\tau_j(v_{\mathcal P'})$), \cite[(5.19)]{HLWW} gives on the selected
single-prime records
\[
\widetilde a^{*j}(v)=j^r\mathfrak t(v),\qquad\xi_k(u)=k^rA_{\mathcal P}(u),\qquad\prod_gI_g=\Bigl(\prod_gV_g^2\Bigr)\Omega_{\mathcal P}(u)
\Omega_{\mathcal P}(v);
\]
each selected prime may go to any of the $j$ ordered factors, all $j^r$ assignments having the same weight by invariance (a stripped
convolution, not a claim that the original one is invariant). The scalar $(kj)^r\prod_gV_g^2$ is $L^{O(1)}$; absorb small-record factors
into $\mathfrak h$ and choose the accuracy of Proposition~\ref{prop:A-G2} after this exponent and the Boolean mass. Restoring the square terms
by Lemma~\ref{lem:A-moments}(i), H\"older and $\sum_{p\in\mathcal P}p^{-2}\ll e^{-L^{0.245}}$, we get
\begin{equation}\label{eq:A-F1}
\limsup_{N\to\infty,\ 2\mid N}\frac{|\sum_{p<N}\Phi((N-p)/N)\xi_k(N-p)W(N-p)|}{C_k(N)NL^{k-2}m_W}\ll_{k,\Phi}\frac{e^{-s}}\gamma
\end{equation}
with the constant of \eqref{eq:A-D52}: apart from \eqref{eq:A-D52} the four steps contribute $o(C_k(N)NL^{k-2})$ as $N\to\infty$ with $s$,
$K$, marks fixed. So the constant does not depend on $s$, $K$ (chosen after $s$), the number of mark systems or the mark exponents.

\emph{Step 5: removing the damping.} Average $W/m_W$ over $b'$ disjoint fixed mark systems. Under the law of Lemma~\ref{lem:A-env}(i) the
average has mean $1$ and variance $O_{K,k}(1/b')$, uniformly in $N$ and the bank exponents, by the constants of \cite[(2.7)]{HLWW} (bank
primes do not divide $N$, and at such primes $\mu^*_{N,k}$ coincides with the local law of \cite{HLWW}; deleted primes have negligible mass). Lemma~\ref{lem:A-env}(i)
with $|\xi_k|\le\Xi_k$ then bounds the difference between the unweighted centred sum and the averaged weighted sums by
$O_{K,k}(C_k(N)NL^{k-2}b'^{-1/2})+O_A(NL^{-A})$. Let $N\to\infty$ with $s,K,b'$ fixed, then $b'\to\infty$, then $s\to\infty$; as
$e^{-s}/\gamma\to0$,
\begin{equation}\label{eq:A-F2}
\sum_{p<N}\Phi\Bigl(\frac{N-p}N\Bigr)\xi_k(N-p)=o\bigl(C_k(N)NL^{k-2}\bigr)
\end{equation}
uniformly over even $N$, for $\Phi\ge0$ and then, by linearity, for every real $\Phi\in C_c^\infty((0,1))$. The choices before the limit in
$N$ follow \cite[Remark~6.3]{HLWW}: truncation and error exponents precede the number of marks, and the band exponents come last.

\emph{Step 6: $\Lambda$ and the model.} On the interior support $\log p=L+\log(1-v)$, $v=(N-p)/N$; apply \eqref{eq:A-F2} to $\Phi$ and to
$-\Phi(v)\log(1-v)\ge0$. Prime powers contribute $N^{1/2+\epsilon}L^{O(1)}$. So $\sum_{t<N}\Lambda(t)\Phi((N-t)/N)\xi_k(N-t)=
o(C_k(N)NL^{k-1})$, and Lemma~\ref{lem:A-model} gives the smoothed form of \eqref{eq:A-T}. Finally take $\Phi\ge0$ equal to $1$ on
$[2\eta_1,1-2\eta_1]$ and supported in $[\eta_1,1-\eta_1]$, so that $\int_0^1\Phi=1+O(\eta_1)$; by nonnegativity and Lemma~\ref{lem:A-env}(iv), $S_k(N)$ differs from the
smoothed sum by $O_k(\eta_1C_k(N)NL^{k-1})+N^{1/2+\epsilon}$. Let $N\to\infty$, then $\eta_1\to0$; Lemma~\ref{lem:A-local} absorbs
$N^{1/2+\epsilon}$. This proves Theorem~A(a).

\subsection{Odd \texorpdfstring{$N$}{N}, and the prime-only form}\label{ssec:A-odd}

\emph{Class lattices and root count.} For odd $N$ take \emph{every} class $C\in\mathbb P^1(\mathbb Z/N\mathbb Z)$ in the state space: a
class modulo odd $N$ has no reduction modulo $2$, so ``reducing to odd--odd modulo $2$'' is not used. Keep all lattice-primitive
intermediate positions with the lists and measure of Proposition~\ref{prop:A-det}; only the original roots in the final trace must be
ambient-primitive and odd--odd, which the rough coefficients and marks ensure; copies of a non-primitive ambient vector in different
classes are separate states. Lemma~\ref{lem:A-root} holds for odd $N$ with the same main term and error: $q=2S_0$ forces odd--odd roots
whatever the parity of $N$; the congruences and their number depend on $u$ and $q$ only; the third coordinate is $(-Nc/u)/S_0$ with
frequency $a=h-2Nh'$; for $b\ne0$, $(a,b,u)\le|b|\le F_0$, and for $b=0$, $(h,h')\ne(0,0)$ we have $a\ne0$ and \eqref{eq:A-G12a}, roots with
$(u,N)>1$ included; for $U_2<U_1$ the relation $(-Nc/u)/S_0=(-Nd/v)/S_0+N/(uvS_0)\pmod1$ keeps $\mathfrak f\bmod S_0$ and $\vartheta$; the
two completions modulo $2$ give density $1/(3\zeta(2))$; at $p\mid S_0$, $N$ is a unit, so the line distribution holds; no projective line
at $2$ is used; and $c_\delta$, decreased if needed, does not depend on the parity of $N$.

\emph{Determinant comparison and major arcs.} Every item in the proof of Proposition~\ref{prop:A-det} applies with its bounds: the path
modulus has only odd mark primes, $\det/N$ becomes $\det(z,z')$, the endpoint restrictions are the same tilted diagonals, and the
parity coordinate is a root restriction, not a memory label. So \eqref{eq:A-G17} holds over the odd--odd roots in all classes. A lattice-primitive pivot completes to a lattice basis, so blocks
have $O(H)$ positions in every class, and endpoint supports lie in unique classes: no class-count factor. The endpoints are ambient-primitive as before; for odd $N$, $\det/N$ is
even at these odd endpoints and so is the raw target $D(b-a)$, which restricts nothing. Lemma~\ref{lem:kernel}(ii) holds for odd $N$ with the same proof, except that the two quotients are non-zero
because $m,r>1$ are units modulo $N$, so that $mn\ne N$ and $rs\ne N$. The kernels, the
signed-square identity and the pad-stripping bound (which needs only $(\ell,N)=1$) are unchanged, so \eqref{eq:A-G15} holds. In
Proposition~\ref{prop:A-maj}, \eqref{eq:A-coset} and $\varphi(Nq_0)=q_0\varphi(N)$ hold for every $N$; if $q$ is even and $N$ odd, the
$2$-part of $q$ belongs to $q_1$; all of $m,n,r,s,a,b$ are odd, so the $q_1$ expansion is on units; small characters modulo powers of $2$
are allowed in Lemmas~\ref{lem:A-short} and~\ref{lem:A-pmr}. So Proposition~\ref{prop:A-G1} holds for odd $N$, with the same dependence
of $K$, and \eqref{eq:A-invtest} is unchanged. Proposition~\ref{prop:A-G2} was proved for every $N\ge3$.

\emph{Local factors and assembly.} Lemmas~\ref{lem:A-local}, \ref{lem:A-model} and~\ref{lem:A-small} hold for either parity (their
residue is $N\bmod d$, their unit condition $p\mid N$, their multiplicities bounded in the smooth record), and \eqref{eq:A-D52} holds with
$\limsup$ over odd $N$. In Lemma~\ref{lem:A-env} check $p=2$: for odd $N$ a rough or odd-prime target $N-u$ forces $u$ even, and
\[
\int_{\mathbb Z_2}\tau_k(2^{v_2(u)})\one_{2\nmid N-u}\,du=\frac12\sum_{a\ge1}\binom{k+a-1}a2^{-a}=2^{k-1}-\frac12,
\]
which times $2^{2-k}$ is $g_k(2)=2-2^{1-k}$, the generic factor of \eqref{eq:A-C}; for even $N$ the integral is $1/2$ and the factor
$2^{1-k}$. In a rough pair the second endpoint is odd, so $\tau_j$ contributes $1$ there, and the record banks omit $2$. Henriot's sieve
product runs over $p>\deg=2$ (\cite[p.~377]{Henriot}: $\prod_{g<p\le x}(1-\rho(p)/p)$, $g$ the degree), so no factor $1-2/2$ arises, and
the $2$-adic valuation contribution is bounded by the series displayed. So Lemma~\ref{lem:A-env} keeps $C_k(N)$ for odd $N$, with no loss
depending on $N$. In \S\ref{ssec:A-assembly}, all convolution factors are rough, hence odd, so $N$ minus their product is even, which the
centred divisor test allows; primes and prime powers based at $2$ contribute $N^{o(1)}L^{O(1)}$; the Boolean probabilities involve only
odd primes; and Lemma~\ref{lem:A-model} supplies the factor at $2$. The limits are taken in the same order. This proves Theorem~A(b).

\begin{proof}[Proof of Corollary~A.1]
For either parity remove the prime powers from the smoothed form of \eqref{eq:A-T} (Step~6 of \S\ref{ssec:A-assembly}) and use
$\log p=L+O_{\eta_1}(1)$ on the interior support; positivity and Lemma~\ref{lem:A-env}(i) bound the conversion error by
$O_{\eta_1}(C_k(N)NL^{k-3})$. (Equivalently, combine \eqref{eq:A-F2} with the same conversion applied to \eqref{eq:A-D31}.) At the endpoints, $p\le\sqrt N$ costs $N^{1/2+\epsilon}$,
and for $p>\sqrt N$, $1\le2\log p/L$ and Lemma~\ref{lem:A-env}(iv) give $O_k(\eta_1C_k(N)NL^{k-2})+N^{1/2+\epsilon}$. Let $N\to\infty$,
then $\eta_1\to0$.
\end{proof}

%% file: sec4_theoremB.tex
\makeatletter
\@ifundefined{theoremBfull}{\theoremstyle{plain}\newtheorem*{theoremBfull}{Theorem B}}{}
\@ifundefined{corollaryBone}{\theoremstyle{plain}\newtheorem*{corollaryBone}{Corollary B.1}}{}
\makeatother
\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\RE}{\mathrm{RE}}
\providecommand{\Bexp}{\mathfrak B_{\mathrm{exp}}}
\providecommand{\Qsgn}{Q^{\mathrm{sgn}}_Y}
\providecommand{\Qmaj}{Q^{(N),\mathrm{maj}}_Y}
\providecommand{\fN}{\mathfrak N}
\providecommand{\one}{\mathbf 1}
\providecommand{\SG}{\mathfrak S}
\providecommand{\XNd}{\mathcal X_N^\delta}
\providecommand{\AN}{\mathcal A^N}
\providecommand{\Atype}{A_{\mathrm I}}
\providecommand{\Ctr}{C_{\mathrm{tr}}}
\providecommand{\RI}{R_{\mathrm I}}

\section{Band-prime cofactors: Theorem~B}\label{sec:thmB}

This section states and proves Theorem~B. Throughout, $N$ is even, $\delta\in(0,1/4)$ is fixed, and
$\XNd:=\{N/2^j:\ j\ge2\ \text{an integer},\ 2^{-j}\ge\delta\}$. For real $x$ we put $L:=L_x=\log x$, and $Z=\exp(L^{0.24})$, $U=V=x^{1/5}$, $R_Z$ and $c_V$ are those of
Proposition~\ref{prop:vaughan}; $P_Z:=\prod_{p\le Z}p$. We fix an integer $K\ge1$ and exponents $1/10<a_1<\dots<a_K<1/5$, and
$\mathcal P_i$, $\mathcal P_i^N$, $V_i^N$ and $\AN$ are the bands of $\Bexp$ formed with $L_x=\log x$, their puncturings at $N$, their
reciprocal masses and the set of marks (Definition~\ref{def:bands}). For an even integer $n$,
\[
\SG(n):=2C_2\prod_{p\mid n,\ p>2}\frac{p-1}{p-2},\qquad C_2:=\prod_{p>2}\Bigl(1-\frac1{(p-1)^2}\Bigr)=0.6601618158\ldots,
\]
and for integers $k$ we put $G_N(k):=\sum_{a\in\AN}\one_{a\mid N-k}\,\one_{\mathrm{prime}}((N-k)/a)$, the number of ways of writing
$N-k=ah$ with $a\in\AN$ and $h$ prime.

\subsection{Statement}\label{ssec:B-statement}

The proof follows the structure of the proof by L\"u, Wang and Wu \cite{LWW} at the shift $+2$, with $N-k$ in place of $k+2$ and
the weight $G_N$ in place of theirs: Vaughan's identity on $Z$-sifted integers (Proposition~\ref{prop:vaughan}), a Type~I estimate
modelled on \cite[proof of Proposition~3.1]{LWW} (\S\ref{ssec:B-typeI}), and a reduction of the Type~II sum to the signed square of
Definition~\ref{def:squares} (\S\ref{ssec:B-typeII}), which Hypothesis~RE bounds. Prior work is described in \S\ref{ssec:credit}.

\begin{theoremBfull}
Let $\theta<1$ be fixed, and assume $\QRH(\theta)$ \textup{(}Definition~\ref{def:qrh}\textup{)} and Hypothesis $\RE(\Bexp,\theta)$
\textup{(}\S\ref{ssec:RE}\textup{)}; the proof uses in addition Proposition~\ref{prop:vaughan}, which is
\cite[Proposition~2.1]{LWW}, and the classical inputs of \S\ref{ssec:classical}. Fix $\delta\in(0,1/4)$ and $A'>0$. Let $K\ge K_0(A')$ be an integer, where
$K_0(A'):=\lfloor200(E_0+8)\rfloor+1$ with $E_0:=2A'+15$, and fix exponents $1/10<a_1<\dots<a_K<1/5$. There is
$x_0=x_0(\delta,A',K,(a_i),\theta)$ such that for every even $N$, every $x\in\XNd$ with $x\ge x_0$, and every $y\in(x,2x]$,
\begin{equation}\label{eq:B}
T_N(x;y):=\sum_{x<k\le y}\Lambda(k)G_N(k)=M_N(x;y)+O\bigl(xL^{-A'}\bigr),
\end{equation}
\begin{equation}\label{eq:B-MN}
M_N(x;y):=\sum_{a\in\AN}\frac{\SG(aN)}a\int_x^y\frac{du}{\log((N-u)/a)},\qquad \SG(aN)=\SG(N)\prod_{p\mid a}\frac{p-1}{p-2}.
\end{equation}
The bands, hence $\AN$, are those of $L=\log x$, the same for every $y$. The implied constant depends only on $\delta$, $A'$, $K$,
$(a_i)$ and $\theta$. It is not effective.
\end{theoremBfull}

Hypothesis $\RE(\Bexp,\theta)$ is used at one instance only (\S\ref{ssec:B-typeII}): precision $A=2A'+4$, coefficient exponent $C=2$,
Mellin exponent $B=A'+4$, $\delta_0=\delta/5$, and the datum $(E_0,K)$ with $E_0=2A'+15$, together with the exponents $(a_i)$. Since
$E_0>A+4C+2=2A'+14$ and $K>200(E_0+8)$, this pair is admissible for $(A,C)$ (Definition~\ref{def:chain}). The zero-free half-plane
$\QRH(\theta)$ enters only through (RE2). As stated in Theorem~B, the proof also uses Proposition~\ref{prop:vaughan}, which is
\cite[Proposition~2.1]{LWW}, and the classical results of \S\ref{ssec:classical}. The implied constant in \eqref{eq:B} is not
effective because the constant in Lemma~\ref{lem:BV}, as proved, is not effectively computable and Hypothesis~RE does not assert effective
constants.

\begin{corollaryBone}
In the setting of Theorem~B, put
\[
P_N(x):=\#\{p\in(x,2x]\ \text{prime}:\ N-p=a\cdot h\ \text{with}\ a\in\AN\ \text{and}\ h\ \text{prime}\}.
\]
Then
\begin{equation}\label{eq:B-count}
P_N(x)=\sum_{a\in\AN}\frac{\SG(aN)}a\int_x^{2x}\frac{du}{\log u\cdot\log((N-u)/a)}+O\bigl(xL^{-A'-1}\bigr),
\end{equation}
and the main term equals
$\SG(N)\bigl(\prod_iV_i^N\bigr)(x/L^2)\bigl(1+O_{K,\delta}(L^{-0.8})\bigr)=\SG(N)(\log2)^K(x/L^2)\bigl(1+O_{K,\delta}(L^{-0.1})\bigr)$.
Uniformly in even $N$, the main term is at least $(\log2)^Kx/(2L^2)$ for large $x$, since $\SG(N)\ge2C_2>1.32$. Hence
$P_N(x)=(1+O(L^{1-A'}))\cdot(\text{main term})$. At the same $K$, the sharper form \eqref{eq:B-sharp} of \eqref{eq:B} proved in
\S\ref{ssec:B-proof} gives the error $O(xL^{-A'-2})$ in \eqref{eq:B-count}, that is, $P_N(x)=(1+O(L^{-A'}))\cdot(\text{main term})$.
In particular, for every $A'>0$ and every $K\ge K_0(A')$, every sufficiently large even $N$ is $p+a\cdot h$, with $p\in(N/4,N/2]$
prime, $h$ prime, and $a$ a product of one prime from each band $\mathcal P_i$ \textup{(}formed with $L=\log(N/4)$\textup{)}, none
dividing $N$. If only \eqref{eq:B} as stated is used, this needs $A'>1$.
\end{corollaryBone}

\begin{remark}\label{rem:B-scope}
(i) \emph{What Theorem~B is not.} Every mark is a product of $K\ge K_0(A')$ primes, each larger than $\exp(L^{1/10})$; $a=1$ is not
a mark, and Theorem~B gives no representation $N=p+h$ with $p$ and $h$ prime. It is an average over the marks: for each large $N$ it
gives some admissible $a$, not a statement for each individual $a$. No effective numerical threshold is obtained.

(ii) \emph{Marks sharing a prime with $N$ contribute nothing to $P_N$.} If $p\mid a$, $p\mid N$ and $N-p'=a\cdot h$ with $p'$ prime,
then $p\mid p'$, which is impossible for a prime $p'>x>p$. So $P_N(x)$ is unchanged if $\AN$ is replaced by the set of all products of
one prime from each $\mathcal P_i$.

(iii) \emph{Dyadic $x$.} Theorem~B is stated for $x\in\XNd$ because Hypothesis~RE is formulated for $x=2^{-j}N$; the Type~I
estimate (Proposition~\ref{prop:B-typeI}) holds for every real $x\in[\delta N,N/4]$. The existence statement uses only $x=N/4$,
which lies in $\XNd$ for every $\delta<1/4$.

(iv) \emph{Sizes.} $K_0(A')>4600$ for every $A'>0$, and $K_0(2)=5401$. The defining half-open intervals of the bands are
pairwise disjoint whenever $L^{a_{i+1}-a_i}\ge2$ for every $i$. Since the $K$ exponents lie in an open interval of length $1/10$,
this sufficient separation condition forces $L>2^{10(K-1)}$; the threshold obtained by this separation argument is astronomically large.
\end{remark}

\subsection{Elementary facts and Vaughan's identity}\label{ssec:B-vaughan}

\begin{lemma}\label{lem:B-elem}
Let $N$ be even and let $x$ be real with $\delta N\le x\le N/4$, large in terms of $\delta$, $K$ and $(a_i)$.
\begin{enumerate}
\item[(a)] Every band prime lies in $(\exp(L^{1/10}),\exp(2L^{1/5}))$, so it is odd, smaller than $Z$, and larger than $L^{C}$ for
every fixed $C$, and the bands are pairwise disjoint. Every $a\in\AN$ is odd and squarefree, with
$\exp(KL^{1/10})<a\le\exp(2KL^{1/5})=x^{o(1)}$; also $\#\AN\le\exp(2KL^{1/5})$ and $\sum_{a\in\AN}1/a=\prod_iV_i^N\le1$.
\item[(b)] $\omega(N)\le2L$. With $V_i:=\sum_{p\in\mathcal P_i}1/p=\log2+O(L^{-a_i})$, one has $0\le V_i-V_i^N\le2L\exp(-L^{1/10})$, so
$\prod_iV_i^N=(\log2)^K\bigl(1+O_K(L^{-1/10})\bigr)$ uniformly in even $N$.
\item[(c)] $(a,N)=1$ for every $a\in\AN$, and $(a,q)=1$ for every $Z$-rough $q$.
\item[(d)] $G_N(k)=0$ for $k\ge N$.
\item[(e)] If $N-k\ge N/3$, then $G_N(k)\in\{0,1\}$. In particular $G_N(k)\le1$ for $k\le2x(1+L^{-B})$, for every fixed $B>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $2L^{1/5}<L^{0.24}$ for large $L$, and the bands are disjoint once $L^{a_{i+1}-a_i}>2$; so each $a\in\AN$ comes from exactly
one choice $(p_1,\dots,p_K)$, and $V_i^N\le V_i<1$ by (b). (b) $\omega(N)\le\log N/\log2\le(L+\log(1/\delta))/\log2\le2L$; Mertens'
estimate gives $V_i$, and at most $\omega(N)$ primes of $\mathcal P_i$, each larger than $\exp(L^{a_i})$, divide $N$; and $a_i>1/10$.
(c) is the definition and (a). (d) $(N-k)/a\le0$ is not a prime. (e) If $N-k=ah$ with $h$ prime, then $h\ge N/(3a)>\exp(2L^{1/5})$, so
$h$ is not a band prime and $a$ is the product of all band-prime factors of $N-k$; so $a$ and $h$ are determined by $k$. For
$k\le2x(1+L^{-B})$, $N-k\ge N/2-NL^{-B}/2>N/3$.
\end{proof}

Fix $y\in(x,2x]$, put $I:=(x,y]$ and $F:=G_N\one_I$. Then $\|F\|_\infty\le1$ by Lemma~\ref{lem:B-elem}(e), and
Proposition~\ref{prop:vaughan} gives
\begin{equation}\label{eq:B-vaughan}
T_N(x;y)=T_1(F)-T_2(F)+T_3(F)+O(Z).
\end{equation}

\subsection{The Type I sums}\label{ssec:B-typeI}

\begin{proposition}\label{prop:B-typeI}
For every $\Atype>0$,
\[
(T_1-T_2)(F)=M_N(x;y)+O_{\Atype,\delta,K}\bigl(xL^{-\Atype}\bigr),
\]
uniformly in even $N$, in real $x\in[\delta N,N/4]$ with $x\ge x_1(\Atype,\delta,K,(a_i))$, and in $y\in(x,2x]$.
\end{proposition}

This uses no hypothesis: its inputs are Proposition~\ref{prop:vaughan}, Lemma~\ref{lem:BV} and the classical results of
\S\ref{ssec:classical}. The indicator $R_Z(k)$ of the variable $k$ is replaced by a truncated inclusion--exclusion, as in
\cite[proof of Proposition~3.1]{LWW}, and the resulting sums over primes in progressions are handled by Lemma~\ref{lem:BV}.

\begin{lemma}\label{lem:B-trunc}
For every integer $n\ge1$ and every integer $R\ge0$,
\[
\Bigl|R_Z(n)-\sum_{\substack{r\mid(n,P_Z)\\ \omega(r)\le R}}\mu(r)\Bigr|\le\#\{r\mid(n,P_Z):\ \omega(r)=R+1\}.
\]
\end{lemma}

\begin{proof}
Let $s:=\omega((n,P_Z))$. If $s=0$, both sides are $0$. If $s\ge1$, then $R_Z(n)=0$, and the truncated sum is
$\sum_{j\le R}(-1)^j\binom sj=(-1)^R\binom{s-1}R$, while $\binom{s-1}R\le\binom s{R+1}$.
\end{proof}

\begin{lemma}\label{lem:B-m01}
Put $\mathfrak m_0(y):=\sum_{n\le y}\mu(n)/n$ and $\mathfrak m_1(y):=\sum_{n\le y}\mu(n)\log n/n$. There is an absolute $c_1>0$
such that, for $y\ge2$, $\mathfrak m_0(y)\ll\exp(-c_1\sqrt{\log y})$ and $\mathfrak m_1(y)=-1+O(\exp(-c_1\sqrt{\log y}))$. For all
$y\ge1$, $|\mathfrak m_0(y)|\le1+\log y$ and $|\mathfrak m_1(y)|\le(1+\log y)^2$.
\end{lemma}

\begin{proof}
Let $M(y):=\sum_{n\le y}\mu(n)\ll y\exp(-c_0\sqrt{\log y})$ (\S\ref{ssec:classical}). Since $\sum_n\mu(n)/n=0$, partial summation
gives $\mathfrak m_0(y)=M(y)/y-\int_y^\infty M(t)t^{-2}\,dt\ll\exp(-c_0\sqrt{\log y})(1+\sqrt{\log y})$. Next,
$\mathfrak m_1(y)=\mathfrak m_0(y)\log y-\int_1^y\mathfrak m_0(t)\,dt/t$; the integral converges, so $\mathfrak m_1(y)$ tends to
$\mathfrak m_1(\infty):=-\int_1^\infty\mathfrak m_0(t)\,dt/t$ with error $\ll\exp(-c_1\sqrt{\log y})$ for any $c_1<c_0$. By Abel's
theorem for Dirichlet series, $\mathfrak m_1(\infty)=\lim_{s\to1^+}\sum_n\mu(n)(\log n)n^{-s}=\lim_{s\to1^+}\zeta'(s)/\zeta(s)^2=-1$,
since $\zeta(s)=1/(s-1)+O(1)$ and $\zeta'(s)=-1/(s-1)^2+O(1)$ as $s\to1^+$. The trivial bounds hold term by term.
\end{proof}

For even $n\ge2$ put $V_Z(n):=\prod_{p\le Z,\ p\nmid n}\bigl(1-1/(p-1)\bigr)$; the prime $p=2$ never occurs.

\begin{lemma}\label{lem:B-S01}
Put $S_0:=\sum\mu(d)R_Z(d)/\varphi(d)$ and $S_1:=\sum\mu(d)R_Z(d)\log d/\varphi(d)$, both over $d\le U$ with $(d,N)=1$. There is an
absolute $c>0$ such that, for large $x$ and uniformly in even $N$ with $\omega(N)\le2L$,
\[
S_0\ll\exp(-c\sqrt L),\qquad S_1=-\SG(N)/V_Z(N)+O(\exp(-c\sqrt L)).
\]
\end{lemma}

\begin{proof}
Put $f(d):=\mu(d)R_Z(d)\one_{(d,N)=1}\,d/\varphi(d)$. Then $S_0=\sum_{d\le U}f(d)/d$, $S_1=\sum_{d\le U}f(d)\log d/d$, and $f$
is multiplicative and supported on squarefree $d$, with $f(p)=-p/(p-1)$ if $p>Z$ and $p\nmid N$, and $f(p)=0$ otherwise. Put
$g:=f*1$, so $f=g*\mu$; $g$ is multiplicative with $g(p^j)=1+f(p)$ for $j\ge1$, that is, $g(p^j)=1$ if $p\le Z$ or $p\mid N$, and
$g(p^j)=-1/(p-1)$ if $p>Z$ and $p\nmid N$. Then
\[
S_0=\sum_{e\le U}\frac{g(e)}e\,\mathfrak m_0(U/e),\qquad S_1=\sum_{e\le U}\frac{g(e)}e\bigl(\log e\cdot\mathfrak m_0(U/e)+\mathfrak m_1(U/e)\bigr).
\]
The series $\Sigma_g:=\sum_{e\ge1}g(e)/e$ converges absolutely. Its Euler factor is $p/(p-1)$ at $p\le Z$ and at $p\mid N$, and
$1-(p-1)^{-1}\sum_{j\ge1}p^{-j}=p(p-2)/(p-1)^2$ at $p>Z$, $p\nmid N$. Since $N$ is even,
$\SG(N)=\prod_{p\nmid N}p(p-2)(p-1)^{-2}\prod_{p\mid N}p(p-1)^{-1}$, and comparing factor by factor,
\[
\Sigma_g=\prod_{p\le Z}\frac p{p-1}\prod_{\substack{p>Z\\ p\mid N}}\frac p{p-1}\prod_{\substack{p>Z\\ p\nmid N}}\frac{p(p-2)}{(p-1)^2}
=\frac{\SG(N)}{V_Z(N)}.
\]
\emph{Rankin.} With $\sigma:=1/\log Z$,
\[
\sum_e\frac{|g(e)|}{e^{1-\sigma}}=\prod_{p\le Z}\bigl(1-p^{-1+\sigma}\bigr)^{-1}\prod_{\substack{p>Z\\ p\mid N}}\bigl(1-p^{-1+\sigma}\bigr)^{-1}
\prod_{\substack{p>Z\\ p\nmid N}}\Bigl(1+\frac{p^{-1+\sigma}}{(p-1)(1-p^{-1+\sigma})}\Bigr)\ll\log Z.
\]
For $p\le Z$, $p^\sigma-1\le(e-1)\sigma\log p$, so the first product differs from $\prod_{p\le Z}(1-1/p)^{-1}\ll\log Z$ by a factor
$\exp(O(\sigma\sum_{p\le Z}\log p/p))=O(1)$. In the second, $p^{-1+\sigma}\le p^{-1/2}\le Z^{-1/2}$, so it is at most
$\exp(4\omega(N)Z^{-1/2})\le2$; this is where $\omega(N)\le2L$, and with it the uniformity in $N$, enters. The third is at most
$\exp(4\sum_{p>Z}p^{-3/2})\le2$. Hence $\sum_{e>\sqrt U}|g(e)|/e\le U^{-\sigma/2}O(\log Z)=O(L^{0.24}\exp(-L^{0.76}/10))$, and
$\sum_e|g(e)|/e\ll L^{0.24}$.

\emph{$S_0$.} For $e\le\sqrt U$, $\log(U/e)\ge L/10$ and $|\mathfrak m_0(U/e)|\ll\exp(-c_1\sqrt{L/10})$; for $e>\sqrt U$,
$|\mathfrak m_0(U/e)|\le1+L$ and the Rankin tail applies. So $S_0\ll L^{0.24}\exp(-c_1\sqrt{L/10})+L^{1.24}\exp(-L^{0.76}/10)$.

\emph{$S_1$.} The part with $\log e\cdot\mathfrak m_0$ is at most $L$ times the bound for $S_0$. The part with $\mathfrak m_1$ is
$-\sum_{e\le\sqrt U}g(e)/e+O(L^{0.24}\exp(-c_1\sqrt{L/10}))+O(L^{2.24}\exp(-L^{0.76}/10))$, and $\sum_{e\le\sqrt U}g(e)/e=\Sigma_g+O(L^{0.24}\exp(-L^{0.76}/10))$.
All errors are $\ll\exp(-c\sqrt L)$ with $c:=c_1/4$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:B-typeI}]
\emph{Shape.} Grouping $q=d\ell$ in $T_2$ as in Remark~\ref{rem:typeI-forms},
\[
T_1(F)=\sum_{q\le U}\mu(q)R_Z(q)\,I_q(\log),\qquad T_2(F)=\sum_{q\le x^{2/5}}\gamma_qR_Z(q)\,I_q(1),
\]
where $I_q(w):=\sum_{k:\ qk\in I}R_Z(k)\,w(k)\,G_N(qk)$ for $w=\log$ and $w=1$. We write $\varrho_q$ for the coefficient $\mu(q)\one_{q\le U}$ or $\gamma_q$, so that $|\varrho_q|\le L$. Every
$q$ with $R_Z(q)=1$ is $Z$-rough, so $(a,q)=1$ for $a\in\AN$ (Lemma~\ref{lem:B-elem}(c)). Writing $N-qk=ah$,
\begin{equation}\label{eq:B-Iq}
I_q(w)=\sum_{a\in\AN}\ \sum_{\substack{h\in J_a\ \mathrm{prime}\\ q\mid N-ah}}R_Z\Bigl(\frac{N-ah}q\Bigr)\,w\Bigl(\frac{N-ah}q\Bigr),\qquad
J_a:=\Bigl[\frac{N-y}a,\frac{N-x}a\Bigr),
\end{equation}
a bijection between the pairs $(k,a)$ counted by $I_q(w)$ and the pairs $(a,h)$ with $h\in J_a$ prime and $q\mid N-ah$. For $h\in J_a$:
$N-ah\in(x,y]$; $h\ge(N-2x)/a\ge N/(2a)>\max(Z,\exp(2L^{1/5}))$; $|J_a|\le x/a$; and $H_a:=(N-x)/a\ge3x/a\ge x^{1-o(1)}$.

\emph{Moduli not coprime to $N$.} If a prime $p$ divides $(q,N)$, then $q\mid N-ah$ gives $p\mid ah$, and since $p\nmid a$, $p\mid h$,
so $h=p\le q\le x^{2/5}$. But $h\ge N/(2a)\ge2x\exp(-2KL^{1/5})>x^{2/5}$. So $I_q(w)=0$ when $(q,N)>1$. From now on $(q,N)=1$, and $q\mid N-ah$ means
$h\equiv N\bar a\pmod q$, a reduced class ($\bar a$ is the inverse of $a$ modulo $q$).

\emph{The sieve on $k$.} Fix $\Ctr>e$ with $\Ctr\log(\Ctr/e)\ge\Atype+6$, and put $\RI:=\lceil\Ctr\log L\rceil$. Apply
Lemma~\ref{lem:B-trunc} with $n=(N-ah)/q$ and $R=\RI$. Since $q$ is $Z$-rough and $r\mid P_Z$, $r\mid n$ if and only if $qr\mid N-ah$.
Let $p\mid r$. If $p\mid a$, then $p\mid N-ah$ would force $p\mid N$, which the puncturing excludes. If $p\mid N$ and $p\nmid a$, then
$p\mid ah$ gives $p\mid h$, so $h=p\le Z$, which is impossible. So only $r\in\mathcal R(a):=\{r\mid P_Z:\ (r,aN)=1,\ \omega(r)\le\RI\}$
contribute to the truncated sum, and for these $qr\mid N-ah$ if and only if $h\equiv N\bar a\pmod{qr}$, a reduced class ($qr$ is odd
because $2\mid N$). Hence
\[
I_q(w)=\sum_{a\in\AN}\sum_{r\in\mathcal R(a)}\mu(r)\,\Pi_a(q,r;w)+E^{\mathrm{tr}}_q,\qquad
\Pi_a(q,r;w):=\sum_{\substack{h\in J_a\ \mathrm{prime}\\ h\equiv N\bar a\ (\mathrm{mod}\ qr)}}w\Bigl(\frac{N-ah}q\Bigr),
\]
\[
|E^{\mathrm{tr}}_q|\le(L+1)\sum_{a\in\AN}\ \sum_{\substack{r\mid P_Z,\ \omega(r)=\RI+1\\ (r,a)=1}}\Bigl(\frac x{aqr}+1\Bigr);
\]
in the last bound the primality of $h$ is dropped, $|w|\le L+1$, and $qr\mid N-ah$ is one class of $h$ modulo $qr$ in an interval of
length at most $x/a$. Using $\sum_{r\mid P_Z,\,\omega(r)=j}1/r\le(\sum_{p\le Z}1/p)^j/j!\le(\log L)^j/j!$, $\#\{r\mid P_Z:\ \omega(r)=j\}\le
Z^j$, $(\RI+1)!\ge((\RI+1)/e)^{\RI+1}$, $\sum_{q\le x^{2/5}}1/q\le L$ and $\sum_a1/a\le1$,
\[
\sum_q|\varrho_q|\,|E^{\mathrm{tr}}_q|\le2L^2\Bigl[xL\Bigl(\frac{e\log L}{\RI+1}\Bigr)^{\RI+1}+x^{\frac25}\,\#\AN\,Z^{\RI+1}\Bigr]
\ll xL^{3-\Ctr\log\frac{\Ctr}e}+x^{\frac25+o(1)}\ll xL^{-\Atype-3}.
\]

\emph{Primes in progressions.} Every modulus is $m=qr\le Q_0:=x^{2/5}Z^{\RI}=x^{2/5+o(1)}$, and $m$ determines $q$ (its $Z$-rough part)
and $r$ (its $Z$-smooth part); so, for fixed $a$, each $m$ occurs at most once in $T_1$ and at most once in $T_2$. The weight
$W(h):=w((N-ah)/q)$ is monotone on $J_a$, with $\sup|W|\le L+1$ and total variation at most $\log(y/x)\le\log2$. Put
$\Delta(H;m):=\max_{(c,m)=1}\max_{2\le z\le H}|\pi(z;m,c)-\operatorname{li}(z)/\varphi(m)|$. Partial summation against
$\pi(\cdot;m,c)-\operatorname{li}(\cdot)/\varphi(m)$ on $J_a\subset[2,H_a]$ (with left limits at the endpoints, to which the maximum
passes since $\operatorname{li}$ is continuous) gives
\[
\Pi_a(q,r;w)=\frac1{\varphi(qr)}\int_{J_a}w\Bigl(\frac{N-at}q\Bigr)\frac{dt}{\log t}+E^{\mathrm{BV}}_a(q,r),
\]
with $|E^{\mathrm{BV}}_a(q,r)|\le(2\sup|W|+\operatorname{Var}W)\,\Delta(H_a;qr)\le3L\,\Delta(H_a;qr)$,
because the class $N\bar a$ modulo $qr$ is reduced. Since $Q_0\le H_a^{1/2}(\log H_a)^{-\Atype-5}$ for large $x$, the form of
Lemma~\ref{lem:BV} displayed after it, at precision $\Atype+3$, gives, for each of $T_1$ and $T_2$,
\[
\sum_{q,r}|\varrho_q\mu(r)|\,|E^{\mathrm{BV}}_a(q,r)|\le3L^2\sum_{m\le Q_0}\Delta(H_a;m)\ll L^2H_a(\log H_a)^{-\Atype-3}\ll\frac NaL^{-\Atype-1},
\]
and $\sum_a(N/a)L^{-\Atype-1}\le(x/\delta)L^{-\Atype-1}$. The integer $N$ enters only through the residue class, which the maximum
covers; so the bound is uniform in $N$ and in $a$.

\emph{Completing the sum over $r$.} For $(q,r)=1$, $\varphi(qr)=\varphi(q)\varphi(r)$, and
$\sum_{r\mid P_Z,\,(r,aN)=1}\mu(r)/\varphi(r)=V_Z(aN)$. With $s:=\sum_{2<p\le Z}1/(p-1)\le\log L$, the terms with $\omega(r)>\RI$
total at most $\sum_{j>\RI}s^j/j!\le e^s(es/(\RI+1))^{\RI+1}\le L^{1-\Ctr\log(\Ctr/e)}$. Since
$|\int_{J_a}w((N-at)/q)\,dt/\log t|\le(L+1)(x/a)(2/L)$ and $\sum_{q\le x^{2/5}}1/\varphi(q)\ll L$, collecting the three steps gives
\begin{equation}\label{eq:B-Iq-main}
I_q(w)=\frac1{\varphi(q)}\sum_{a\in\AN}V_Z(aN)\int_{J_a}w\Bigl(\frac{N-at}q\Bigr)\frac{dt}{\log t}+E_q,\qquad
\sum_q|\varrho_q|\,|E_q|\ll_\delta xL^{-\Atype-1}.
\end{equation}

\emph{Summing over the Vaughan coefficients.} By \eqref{eq:B-Iq-main} and the discard of $(q,N)>1$,
$(T_1-T_2)(F)=MT_1-MT_2+O(xL^{-\Atype-1})$, where
\begin{align*}
MT_1&:=\sum_{d\le U,\,(d,N)=1}\frac{\mu(d)R_Z(d)}{\varphi(d)}\sum_{a\in\AN}V_Z(aN)\int_{J_a}\bigl(\log(N-at)-\log d\bigr)\frac{dt}{\log t},\\
MT_2&:=\sum_{\substack{d\le U,\ \ell\le V\\ (d\ell,N)=1}}\frac{\mu(d)\Lambda(\ell)R_Z(d\ell)}{\varphi(d\ell)}\sum_{a\in\AN}V_Z(aN)\int_{J_a}\frac{dt}{\log t}.
\end{align*}
In $MT_2$, $R_Z(d\ell)=R_Z(d)R_Z(\ell)$ and $\one_{(d\ell,N)=1}=\one_{(d,N)=1}\one_{(\ell,N)=1}$; for squarefree $d$ and $\ell=p^j$,
$\varphi(d)/\varphi(d\ell)$ is $1/\varphi(\ell)$ if $p\nmid d$ and $1/\ell$ if $p\mid d$. Hence
\[
\sum_{\ell\le V,\,(\ell,N)=1}\Lambda(\ell)R_Z(\ell)\frac{\varphi(d)}{\varphi(d\ell)}=A_V(N)-\varpi(d),\qquad
A_V(N):=\sum_{\ell\le V,\,(\ell,N)=1}\frac{\Lambda(\ell)R_Z(\ell)}{\varphi(\ell)},
\]
where, for $d$ with $\mu(d)R_Z(d)\ne0$, $0\le\varpi(d)=\sum_{p\mid d}\sum_{p^j\le V}\log p/(p^j(p-1))\le\sum_{p\mid d}\log p/(p-1)^2\le
2L\log Z/Z^2$. Only $0\le A_V(N)\le2\sum_{n\le V}\Lambda(n)/n\le2L$ is needed. With $S_0$, $S_1$ as in Lemma~\ref{lem:B-S01} and
$S_\varpi:=\sum_{d\le U,\,(d,N)=1}\mu(d)R_Z(d)\varpi(d)/\varphi(d)\ll L^2\log Z/Z^2$,
\begin{equation}\label{eq:B-MT}
MT_1-MT_2=\sum_{a\in\AN}V_Z(aN)\int_{J_a}\Bigl[\bigl(\log(N-at)-A_V(N)\bigr)S_0-S_1+S_\varpi\Bigr]\frac{dt}{\log t}.
\end{equation}

\emph{The singular series.} In \eqref{eq:B-MT}, $|\log(N-at)-A_V(N)|\le3L$ and $\sum_aV_Z(aN)\int_{J_a}dt/\log t\le\sum_a(x/a)(2/L)\le
2x/L$. Since $\omega(N)\le2L$ (Lemma~\ref{lem:B-elem}(b)), Lemma~\ref{lem:B-S01} gives
\[
MT_1-MT_2=\frac{\SG(N)}{V_Z(N)}\sum_{a\in\AN}V_Z(aN)\int_{J_a}\frac{dt}{\log t}+O\bigl(x\exp(-c\sqrt L)\bigr)+O\bigl(xL^2\log Z/Z^2\bigr).
\]
Every prime $p\mid a$ satisfies $2<p<Z$ and $p\nmid N$, so $V_Z(aN)/V_Z(N)=\prod_{p\mid a}(p-1)/(p-2)$ and
$\SG(N)V_Z(aN)/V_Z(N)=\SG(aN)$, by the definition of $\SG$ at the even number $aN$. The substitution $t=(N-u)/a$ maps $J_a$ onto
$u\in(x,y]$, with $dt=du/a$ up to orientation, so $\sum_a\SG(aN)\int_{J_a}dt/\log t=M_N(x;y)$. Collecting the errors of all steps
proves the proposition.
\end{proof}

\subsection{The Type II sum and the hand-off to Hypothesis RE}\label{ssec:B-typeII}

\begin{proposition}\label{prop:B-typeII}
Assume $\QRH(\theta)$ and Hypothesis $\RE(\Bexp,\theta)$ for a fixed $\theta<1$. Let $A'>0$, let $K\ge K_0(A')$, and fix the
exponents $a_i$. Then, for $x\in\XNd$ with $x\ge x_2(\delta,A',K,(a_i),\theta)$, uniformly in $y\in(x,2x]$ and in even $N$,
\[
T_3(F)\ll_{\delta,A',K,(a_i),\theta}xL^{-A'-1}.
\]
\end{proposition}

\begin{proof}
Put $B:=A'+4$ and $D_*:=2A'+4$.

\emph{Variables not coprime to $N$.} Delete from $T_3(F)$ the terms in which some prime $P\mid N$ divides $mn$. Since $m$ and $n$ are
$Z$-rough, $P>Z$. By Lemma~\ref{lem:B-elem}(e), $|\mu(m)c_V(n)|\le\log(2x)$, $\tau(Pj)\le2\tau(j)$ and $\sum_{j\le t}\tau(j)\le
t(\log t+1)$, the deleted terms total at most $\mathcal E_{\mathrm{del}}:=\sum_{P\mid N,\,P>Z}\sum_{k\le2x,\,P\mid k}\tau(k)\log(2x)
\le\sum_{P\mid N,\,P>Z}4(x/P)(L+2)^2\le8x(L+2)^3/Z$.

\emph{Smoothing, boxes, Mellin separation} (as in \cite[\S4.1]{LWW}). Choose a smooth $\psi_I\colon(0,\infty)\to[0,1]$ equal to
$\one_{I/x}$ outside the $L^{-B}$-neighbourhoods of $1$ and $y/x$, with $\psi_I^{(j)}\ll_jL^{Bj}$ uniformly in $I$ and total
variation at most $2$. Replacing $\one_I(mn)$ by $\psi_I(mn/x)$ changes only terms with $mn$ in two intervals $\mathcal J_1,\mathcal J_2\subset[x/2,3x]$
of length $2xL^{-B}$, where $G_N\le1$ by Lemma~\ref{lem:B-elem}(e). Since $\sum_{k\in\mathcal J}\tau(k)\le2\sum_{d\le\sqrt{3x}}(|\mathcal
J|/d+1)\le2|\mathcal J|(\log3x+1)+4\sqrt x$ for intervals $\mathcal J\subset[x/2,3x]$, this costs
$\mathcal E_{\mathrm{sm}}\le L^2\sum_{k\in\mathcal J_1\cup\mathcal J_2}\tau(k)\ll xL^{3-B}+x^{1/2}L^2$. Split $m>U$ and $n>V$ into dyadic intervals
$(M,2M]$ and $(\fN,2\fN]$ with $M\in2^{\mathbb Z_{\ge0}}U$ and $\fN\in2^{\mathbb Z_{\ge0}}V$, and keep the boxes that meet the support of
$\psi_I(mn/x)$, which lies in $[x(1-L^{-B}),x(2+L^{-B})]$. With $X:=M\fN$, so that $mn\in(X,4X]$, a kept box has $x/5<X<3x$; hence
$N/X<5/\delta$ and $X/N<3/4$, and there are at most $8L$ kept boxes. Mellin inversion gives
\[
\psi_I(u)=\int_{|v|\le L^{2B}}\widehat{\psi_I}(v)u^{iv}\,dv+O_B(L^{-B}),\qquad\int_{|v|\le L^{2B}}|\widehat{\psi_I}(v)|\,dv\ll_B\log L,
\]
uniformly in $I$, with $\widehat{\psi_I}(v)=(2\pi)^{-1}\int\psi_I(e^w)e^{-ivw}\,dw$ (integrate by parts once, using the total
variation, and twice). By Lemma~\ref{lem:B-elem}(d), the truncation error over the kept boxes is at most
$\mathcal E_{\mathrm{Mel}}:=C_BL^{2-B}\sum_{k\le12x,\,k<N}\tau(k)G_N(k)$. For $k<N$,
$G_N(k)\le\#\{a\in\AN:\ k\equiv N\ (\mathrm{mod}\ a)\}$. If $(d,a)>1$, no $k\equiv N\pmod a$ is divisible by $d$, since a common prime
would divide $N$. With $\tau(k)\le2\#\{d\mid k:\ d\le\sqrt t\}$ for $k\le t$, this gives
$\sum_{k\le t,\ k\equiv N\,(a)}\tau(k)\le2\sum_{d\le\sqrt t,\,(d,a)=1}(t/(da)+1)\le(t/a)(2+\log t)+2\sqrt t$; at $t=12x$, by
Lemma~\ref{lem:B-elem}(a),
$\sum_{k\le12x,\,k<N}\tau(k)G_N(k)\le12x(L+5)\prod_iV_i^N+2\sqrt{12x}\,\#\AN\ll xL$. So
$\mathcal E_{\mathrm{Mel}}\ll_BxL^{3-B}$. It remains to bound, uniformly in the kept boxes and in $|v|\le L^{2B}$,
\[
\mathcal T:=\sum_{\substack{M<m\le2M\\ \fN<n\le2\fN}}\alpha_m\beta_n\,G_N(mn),
\]
where $\alpha_m:=\mu(m)R_Z(m)\one_{(m,N)=1}m^{iv}$ and $\beta_n:=c_V(n)R_Z(n)\one_{(n,N)=1}n^{iv}$, with $|\alpha_m|\le1$ and $|\beta_n|\le\log(12x)\le L^2$. A box may contain products $mn\ge N$; there $G_N=0$, and no sign convention
is needed. Then
\begin{equation}\label{eq:B-T3}
|T_3(F)|\le8L\cdot C_B\log L\cdot\max|\mathcal T|+\mathcal E_{\mathrm{del}}+\mathcal E_{\mathrm{sm}}+\mathcal E_{\mathrm{Mel}}.
\end{equation}

\emph{The cofactor.} For every integer $k\ge1$, $G_N(k)=\sum_{a\in\AN}\sum_{h\ \mathrm{prime}}\one_{N-k=ah}$ exactly. With the dyadic
partition $1=\sum_{Y\in2^{\mathbb Z}}\eta(a/Y)$ of \S\ref{ssec:RE}, and $S_Y(h)$ as in Definition~\ref{def:squares} for these $\alpha,\beta$,
we get $\mathcal T=\sum_Y\mathcal T_Y$ with $\mathcal T_Y:=\sum_{h\ \mathrm{prime}}S_Y(h)$. Since $\eta$ is supported in $[1,4]$, $\eta(a/Y)\ne0$ forces $a/4\le Y\le a$; so by Lemma~\ref{lem:B-elem}(a) at most $3KL^{1/5}$ values
of $Y$ occur, all with $KL^{1/10}-\log4\le\log Y\le2KL^{1/5}$.

\emph{Cauchy--Schwarz over the prime cofactor.} If $S_Y(h)\ne0$ with $h\ge1$, then $h=(N-mn)/a<N/Y$. With $\widetilde Q_Y:=\sum_{h\ne0}|S_Y(h)|^2$,
\begin{equation}\label{eq:B-cauchy}
|\mathcal T_Y|^2\le\pi(N/Y)\sum_{h\ge1}|S_Y(h)|^2\le\frac{4N}{YL}\,\widetilde Q_Y\le\frac{20}\delta\cdot\frac X{YL}\,\widetilde Q_Y,
\end{equation}
by Chebyshev's bound, $\log(N/Y)\ge L/2$ and $N<5X/\delta$. By Definition~\ref{def:squares}, $\widetilde Q_Y=(\prod_iV_i^N)^2\,\Qsgn$
for the same $\alpha$, $\beta$, $\eta$, $Y$ and $\AN$. The primality of $h$ is used only through $\pi(N/Y)$; the square does not see
the cofactor.

\emph{The hand-off.} We apply Hypothesis $\RE(\Bexp,\theta)$ with $A:=D_*=2A'+4$, $C:=2$, the $B$ above, $\delta_0:=\delta/5$, and the
datum $(E_0,K)$ with $E_0=2A'+15$ and the exponents $(a_i)$, which is admissible for $(A,C)$ because $E_0>2A'+14$ and $K\ge K_0(A')$.
Its hypotheses hold. First, $x=2^{-j}N$ with $j\ge2$, $M,\fN\ge x^{1/5}$, $x/5<X<3x\le\min(3x,N)$ and $X>x/5\ge\delta N/5=\delta_0N$,
so $(x,M,\fN)\in\mathcal R_{\delta_0}(N)$ (Definition~\ref{def:range}). Second, by the deletion above, $\alpha\in\mathcal C^\mu_N(M;B)$
(with the interval $(M,2M]$ and $|v|\le L^{2B}$), $\alpha\in\mathcal C_N(M)$ and $\beta\in\mathcal C_N(\fN)$ with $C=2$
(Definition~\ref{def:coeff}). Third, the marks are those of $\Bexp$, punctured at $N$. Then (RE1) and (RE2) give $\Qsgn\le|\Qsgn-\Qmaj|+|\Qmaj|\le2C_0XYL^{-D_*}$ for every $Y\in2^{\mathbb Z}$ and every $x\ge x_0^{\RE}$,
where $C_0$ and $x_0^{\RE}$ are the constants of Hypothesis~RE for this instance (Remark~\ref{rem:RE-use}(i)). Since
$\prod_iV_i^N\le1$, \eqref{eq:B-cauchy} gives $|\mathcal T_Y|\ll_\delta C_0^{1/2}XL^{-(D_*+1)/2}$.

\emph{Summing up.} $|\mathcal T|\le3KL^{1/5}\max_Y|\mathcal T_Y|\ll_{\delta,K}L^{1/5}\,x\,L^{-(D_*+1)/2}$, and by \eqref{eq:B-T3}
\[
|T_3(F)|\ll_{\delta,K,B}L^{1.2}\log L\cdot xL^{-(D_*+1)/2}+xL^{3-B}+x^{1/2}L^2+xL^3/Z.
\]
With $D_*=2A'+4$ and $B=A'+4$, every term is $\ll xL^{-A'-1}$.
\end{proof}

The conventions (G1) and (G2) make every mark and every Type~II variable a unit modulo $N$; with them the reduction runs over all
even $N$, including those with many small prime factors. Hypothesis~RE includes in $\Qsgn$ the pairs of marks $(a,b)$ with a common
prime factor; for coprime marks, Lemma~\ref{lem:kernel}(ii) turns the condition on $(m,n,r,s)$ into the determinant equation
\eqref{eq:det}. The next lemma, the reflected form of \cite[Lemma~4.1]{LWW}, bounds the pairs with a common prime factor. Neither
fact is used in the proof of Theorem~B.

\begin{lemma}\label{lem:B-shared}
Let $\mathcal M$ be a set of odd squarefree integers coprime to $N$ whose prime factors are all at least $p_{\min}\ge3$. Let $|\alpha_m|\le1$
and $|\beta_n|\le L^2$ be supported on $(M,2M]$ and $(\fN,2\fN]$, with $X=M\fN\le3x$, and put
$S_\ell(h):=\sum_{N-mn=\ell h}\alpha_m\beta_n$. If $Y\in2^{\mathbb Z}$ and $Y\le X^{1/4}$, then
$\sum_{a,b\in\mathcal M,\,(a,b)>1}\eta(a/Y)\eta(b/Y)\sum_{h\ne0}|S_a(h)|\,|S_b(h)|\ll XYL^7/p_{\min}$, with an absolute implied
constant. For $\mathcal M=\AN$ with the bands of $\Bexp$, the right-hand side is $\ll XYL^7\exp(-L^{1/10})$.
\end{lemma}

\begin{proof}
Let $\ell\in\mathcal M$ with $Y\le\ell\le4Y$. Then $|S_\ell(h)|\le L^2\tau(N-\ell h)$, and $S_\ell(h)=0$ unless $X<N-\ell h\le4X$. By
$\tau^2\le\tau_4$ and $\tau_4(n)\le4\sum_{d\mid n,\,d\le n^{3/4}}\tau_3(d)$, $\sum_h\tau(N-\ell h)^2$ over these $h$ is at most
$4\sum_{d\le(4X)^{3/4}}\tau_3(d)\,\#\{h:\ X<N-\ell h\le4X,\ d\mid N-\ell h\}$. If $(d,\ell)>1$, the count is $0$, since a common prime
would divide $N$; otherwise it is at most $3X/(\ell d)+1$. Hence the sum is $\ll(X/Y)L^3+X^{3/4}L^2\ll(X/Y)L^3$, because $Y\le
X^{1/4}$. By Cauchy's inequality, each pair $(a,b)$ contributes $\ll L^4(X/Y)L^3$. The pairs in $[Y,4Y]^2$ sharing a prime number at
most $\sum_{p\ge p_{\min}}(4Y/p)^2\le32Y^2/p_{\min}$. For $\Bexp$, $p_{\min}>\exp(L^{1/10})$, and $Y\le\exp(2KL^{1/5})\le X^{1/4}$ for
large $x$, by Lemma~\ref{lem:B-elem}(a).
\end{proof}

\subsection{Proof of Theorem~B and of Corollary~B.1; the order of choices}\label{ssec:B-proof}

\begin{proof}[Proof of Theorem~B]
Insert Proposition~\ref{prop:B-typeI} with $\Atype:=A'+1$ and Proposition~\ref{prop:B-typeII} into \eqref{eq:B-vaughan}:
\begin{equation}\label{eq:B-sharp}
T_N(x;y)=M_N(x;y)+O\bigl(xL^{-A'-1}\bigr)+O\bigl(xL^{-A'-1}\bigr)+O(Z)=M_N(x;y)+O\bigl(xL^{-A'-1}\bigr),
\end{equation}
uniformly in even $N$, in $y\in(x,2x]$ and in $x\in\XNd$ with $x\ge x_0:=\max(x_1,x_2)$, with the bands fixed at $L=\log x$. This is
\eqref{eq:B}, with the error $O(xL^{-A'-1})$, better than stated.
\end{proof}

\begin{proof}[Proof of Corollary~B.1]
\emph{$G_N$ on primes.} By Lemma~\ref{lem:B-elem}(e), $G_N(p)\in\{0,1\}$ for $p\in(x,2x]$, and $G_N(p)=1$ if and only if $N-p=ah$ with
$a\in\AN$ and $h$ prime. So $P_N(x)=\sum_{x<p\le2x}G_N(p)$.

\emph{Prime powers.} Put $\vartheta_N(u):=\sum_{x<p\le u}(\log p)G_N(p)$. The prime powers $p^j$, $j\ge2$, in $(x,2x]$ carry
$\Lambda$-weight at most $\sum_{p^j\le2x,\,j\ge2}\log p\ll x^{1/2}$, and $G_N\le1$ there. So by \eqref{eq:B-sharp},
$\vartheta_N(u)=M_N(x;u)+\mathcal E(u)$ with $|\mathcal E(u)|\le C'xL^{-A'-1}$, uniformly in $u\in(x,2x]$.

\emph{Partial summation.} Since $\vartheta_N(x)=0$ and $M_N(x;x)=0$,
\begin{align*}
P_N(x)&=\int_{(x,2x]}\frac{d\vartheta_N(u)}{\log u}=\int_x^{2x}\frac{dM_N(x;u)}{\log u}+\frac{\mathcal E(2x)}{\log2x}+\int_x^{2x}\frac{\mathcal E(u)\,du}{u\log^2u}\\
&=\sum_{a\in\AN}\frac{\SG(aN)}a\int_x^{2x}\frac{du}{\log u\cdot\log((N-u)/a)}+O\bigl(xL^{-A'-2}\bigr).
\end{align*}
With \eqref{eq:B} as stated, $|\mathcal E(u)|\le C'xL^{-A'}$, and the same computation gives the error $O(xL^{-A'-1})$ of
\eqref{eq:B-count}; the sharper form gives $O(xL^{-A'-2})$ at the same $K$ (from \eqref{eq:B} with $A'+1$ in place of $A'$ it would
need $K\ge K_0(A'+1)$). The same computation on any $(x,y']\subseteq(x,2x]$ gives the count on sub-intervals.

\emph{Size of the main term.} For $u\in(x,2x]$ and $a\in\AN$: $\log u=L+O(1)$; $\log((N-u)/a)=L+O_\delta(1)-\log a$ with $\log
a\in[KL^{1/10},2KL^{1/5}]$, so $1/\log((N-u)/a)=L^{-1}(1+O_{K,\delta}(L^{-0.8}))$; and
$\SG(aN)=\SG(N)\prod_{p\mid a}(1+1/(p-2))=\SG(N)(1+O(Ke^{-L^{1/10}}))$. So the main term is
$\SG(N)\bigl(\sum_a1/a\bigr)(x/L^2)(1+O_{K,\delta}(L^{-0.8}))=\SG(N)\bigl(\prod_iV_i^N\bigr)(x/L^2)(1+O_{K,\delta}(L^{-0.8}))$, and
$\prod_iV_i^N=(\log2)^K(1+O_K(L^{-1/10}))$ uniformly in $N$ by Lemma~\ref{lem:B-elem}(b). With $\SG(N)\ge2C_2=1.3203\ldots$, the main
term is at least $(\log2)^Kx/(2L^2)$ for large $x$, uniformly in $N$. For the existence statement fix, say, $\delta=1/8$; then
$x=N/4\in\XNd$, and for $A'>0$ the sharper form gives $P_N(N/4)>0$ for every even $N\ge N_0(A',K,(a_i),\theta)$; with only
\eqref{eq:B} as stated this needs $A'>1$.
\end{proof}

\paragraph{The order of choices.} (1) Fix $\theta<1$, $\delta\in(0,1/4)$ and the target $A'>0$. (2) Put $D_*:=2A'+4$. This is
legitimate because the loss in \eqref{eq:B-T3} and in the sum over $Y$ (at most $8L$ boxes, $\int|\widehat{\psi_I}|\ll\log L$, at most
$3KL^{1/5}$ values of $Y$) is $L^{1.2+o(1)}$, with an exponent independent of $K$ and of the $a_i$; $K$ enters only the implied
constant. (3) Hypothesis~RE at $A=D_*$, $C=2$: $E_0:=D_*+4C+3=2A'+15$, then $A_0=\lceil E_0+9\rceil$ (Definition~\ref{def:chain}),
then $K_0(A'):=\lfloor200(E_0+8)\rfloor+1$; every $K\ge K_0(A')$ is admissible, independently of the $a_i$, of $N$ and of $\delta$
(for $A'=2$: $D_*=8$, $E_0=19$, $K_0=5401$). (4) Fix $K\ge K_0(A')$ and the exponents $a_i$. (5) $B:=A'+4$; it depends on $A'$ only,
since the Mellin truncation is bounded without a bound for $G_N$ in terms of $K$, so it may equally be fixed before $K$; the
constants of Hypothesis~RE may depend on $B$. (6) Type~I: $\Atype:=A'+1$, $\Ctr$ as in the proof of Proposition~\ref{prop:B-typeI},
and Lemma~\ref{lem:BV} at precision $\Atype+3$; these are free. (7) Last, $x\ge x_0(\delta,A',K,(a_i),\theta)$, equivalently $N$
large; the constants are not effective. There is no circularity: $D_*$ and $B$ depend on $A'$ only, and $K$ is chosen after
$E_0>D_*+4C+2$. The $K$ chosen serves the one precision $A'$; the argument does not give every precision at a fixed $K$.

%% file: sec5_theoremC.tex
\makeatletter
\@ifundefined{theoremCfull}{\theoremstyle{plain}\newtheorem*{theoremCfull}{Theorem C}}{}
\@ifundefined{corollaryCone}{\theoremstyle{plain}\newtheorem*{corollaryCone}{Corollary C.1}}{}
\makeatother
\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\RE}{\mathrm{RE}}
\providecommand{\Bexp}{\mathfrak B_{\mathrm{exp}}}
\providecommand{\Bpoly}{\mathfrak B_{\mathrm{poly}}}
\providecommand{\Qsgn}{Q^{\mathrm{sgn}}_Y}
\providecommand{\one}{\mathbf 1}
\providecommand{\fN}{\mathfrak N}
\providecommand{\cpoly}{c_{\mathrm{poly}}}

\section{Theorem C: polylogarithmic bands}\label{sec:thmC}

In Theorem~B the auxiliary primes have size $\exp(L^{a_i})$. Theorem~C replaces them by primes of size a fixed power of $L$, so that
the cofactor $a$ in $N=p+aq$ is at most a fixed power of $\log N$. The proof is that of Theorem~B; \S\ref{ssec:C-deduction} lists the
places where the size of the band primes enters, and checks each one. The hypothesis changes: Theorem~C assumes Hypothesis~RE for the
band system $\Bpoly$, whose first band starts at $L^{c_1}$ with $c_1>\cpoly$, an enormous exponent (Remark~\ref{rem:C-size}).
In \cite{LWW}, \cite{JLL} and \cite{HLWW} the auxiliary primes have size $\exp(L^{\vartheta})$ for fixed exponents $\vartheta$: with
$1/10<\vartheta<1/5$ for the band weights \cite[(2.12)]{LWW}, \cite[(2.3)--(2.4)]{JLL}, \cite[\S2.2]{HLWW}, and with
$0.245<\vartheta<0.39$ for the further prime sets of \cite[(4.6)]{HLWW}. We found no earlier use of polylogarithmic bands in this
method.

\subsection{Statement}\label{ssec:C-statement}

As in \S\ref{sec:thmB}, for even $n$ put $\mathfrak S(n):=2C_2\prod_{p\mid n,\,p>2}(p-1)/(p-2)$ with $C_2:=\prod_{p>2}(1-(p-1)^{-2})$, and
$\mathcal X_N^\delta:=\{N/2^j:\ j\ge2\text{ an integer},\ 2^{-j}\ge\delta\}$. The bands, the punctured bands $\mathcal P_i^N$, the masses
$V_i^N$, the marks $\mathcal A^N$ and $S_K=c_1+\dots+c_K$ are those of Definition~\ref{def:bands} and Remark~\ref{rem:bands} for
$\Bpoly$, with $L=L_x=\log x$.

\begin{theoremCfull}
Assume $\QRH(7/8)$ \textup{(Definition~\ref{def:qrh})} and Hypothesis $\RE(\Bpoly,7/8)$ of \S\ref{ssec:RE}; the proof uses in addition
Proposition~\ref{prop:vaughan}, which is \cite[Proposition~2.1]{LWW}, and the classical inputs of \S\ref{ssec:classical}. Fix
$\delta\in(0,1/4)$ and $A'>1$, put $A:=2A'+4$ and $C:=2$, and fix a datum for $\Bpoly$ at $(A,C)$
\textup{(Definitions~\ref{def:chain} and~\ref{def:bands})}: a real $E_0>A+4C+2$, an integer $K>200(E_0+8)$, a real
$\varepsilon_\sharp>0$ and a real $c_1>\cpoly$, with $c_i=5^{i-1}c_1$. There is $x_0$ such that for every even $N$ and every
$x\in\mathcal X_N^\delta$ with $x\ge x_0$,
\begin{equation}\label{eq:C-main}
\sum_{x<k\le2x}\Lambda(k)\,G_N(k)=\sum_{a\in\mathcal A^N}\frac{\mathfrak S(aN)}a\int_x^{2x}\frac{dt}{\log((N-t)/a)}+O\bigl(xL^{-A'}\bigr),
\qquad L=\log x,
\end{equation}
where $G_N(k)=\#\{a\in\mathcal A^N:\ N-k=ah,\ h\text{ prime}\}$ and $\mathcal A^N$ is the set of products of one prime from each
$\mathcal P_i^N=\{p\nmid N:\ L^{c_i}<p\le L^{2c_i}\}$, $1\le i\le K$. The implied constant and $x_0$ depend only on $\delta$, $A'$ and
the datum $(E_0,K,\varepsilon_\sharp,c_1)$, not on $N$ or $x$.
\end{theoremCfull}

\begin{corollaryCone}
In the setting of Theorem~C:
\begin{enumerate}
\item[(a)] For every even $N$ and every $x\in\mathcal X_N^\delta$ with $x\ge x_0$, with the bands taken at $L=\log x$, the number
  $P_N(x)$ of primes $p\in(x,2x]$ such that $N-p=aq$ with $a\in\mathcal A^N$ and $q$ prime satisfies
  \[
  P_N(x)=\mathfrak S(N)(\log2)^K\frac x{L^2}\Bigl(1+O_K\Bigl(\frac1{c_1\log L}\Bigr)+O_\delta\Bigl(\frac{S_K\log L}L\Bigr)
  +O\bigl(L^{1-A'}\bigr)\Bigr),
  \]
  where the last implied constant depends only on $\delta$, $A'$ and the datum. In particular
  $P_N(x)\asymp\mathfrak S(N)(\log2)^Kx/(\log N)^2$, uniformly in $N$.
\item[(b)] Every sufficiently large even $N$ is $p+aq$ with $p$ and $q$ prime and $a\in\mathcal A^N$, the bands taken at
  $L=\log(N/4)$. Here $a$ is a product of exactly $K$ distinct primes, one in each band, and
  \[
  (\log(N/4))^{S_K}<a\le(\log(N/4))^{2S_K}\le(\log N)^{2S_K};
  \]
  the lower bound is $(1-o(1))(\log N)^{S_K}$ as $N\to\infty$.
\end{enumerate}
\end{corollaryCone}

\begin{remark}\label{rem:C-scope}
(i) Neither the implied constant in \eqref{eq:C-main} nor $x_0$ is effective: the Bombieri--Vinogradov theorem enters the Type~I
estimate with the constant of Lemma~\ref{lem:BV}, which as proved is not effectively computable, and the constants of Hypothesis~RE
are not claimed to be effective.

(ii) Theorem~C is a statement about the sum over $\mathcal A^N$. Corollary~C.1(b) gives some $a\in\mathcal A^N$ for each large even $N$;
it says nothing about any individual $a$. Since $1\notin\mathcal A^N$, it gives no representation of $N$ as a sum of two primes.

(iii) The relative error in Corollary~C.1(a) is $O_K(1/(c_1\log L))$, where Corollary~B.1 has a negative power of $L$: here the masses
$V_i^N$ are compared with $\log2$ by Mertens' theorem at the scale $L^{c_i}$ (Remark~\ref{rem:bands}(ii)). No sharper form is claimed.
\end{remark}

\begin{remark}[The size of the marks]\label{rem:C-size}
The bands are polylogarithmic, but the exponent is enormous. By Remark~\ref{rem:bands}(iii), $S_K=c_1(5^K-1)/4$ and $c_1>8K^2$, so
$2S_K>4K^2(5^K-1)\ge2K^2\,5^K$. Since $A'>1$ we have $A>6$, hence $E_0>A+4C+2>16$ and $K>200(E_0+8)>4800$, that is, $K\ge4801$. As
$\log_{10}2<0.30103$, we have $2^{4801}<10^{1445.25}$, so $5^{4801}=10^{4801}/2^{4801}>10^{3355.75}>5.6\cdot10^{3355}$; with
$4801^2>2.3\cdot10^7$ this gives
\[
2S_K>2\cdot4801^2\cdot5^{4801}>25\cdot10^{3362}>10^{3363}.
\]
This bound does not involve the exponents $C_i^{\mathrm{LWW}}$ of Definition~\ref{def:bands}. For instance, for $A'=2$ and $E_0=19$
the least admissible $K$ is $5401$; then $A_0=28$, $C^\sharp=10890$, $b_\sharp=21833$, $h_\sharp=10913$ and
$5+h_\sharp b_\sharp=238{,}263{,}534$, and $2S_K>4K^2(5^K-1)$, with $5^{5401}>10^{3775.13}$ and $4\cdot5401^2>1.16\cdot10^8$, gives $2S_K>10^{3783}$.

Consequently the bound $a\le(\log N)^{2S_K}$ of Corollary~C.1(b) improves on the trivial bound $a<N$ only when $(\log N)^{2S_K}<N$,
that is, when $y/\log y>2S_K$ for $y=\log N$. The function $y/\log y$ increases for $y>e$, and $y_0=7.7\cdot10^{3366}$ has
$\log y_0>3366\log10>7750$, so $y_0/\log y_0<7.7\cdot10^{3366}/7750<10^{3363}$. Hence this needs $\log N>7.7\cdot10^{3366}$, and since
$x_0$ is not effective, no explicit range of $N$ is given at all. ``Polylogarithmic'' is an asymptotic statement only.

The size comes from the condition $c_1>\cpoly$ in the datum for $\Bpoly$. That condition is where Appendix~\ref{app:poly} places the
evidence for $\RE(\Bpoly,7/8)$, a record of how the band scale enters estimates of the kind that Hypothesis~RE asserts; it is a census
of uses, not a proof. The deduction in \S\ref{ssec:C-deduction} itself uses only $c_1>2$, $c_1\ge A+7$ and $c_{i+1}>2c_i$, which hold
for every datum (Remark~\ref{rem:bands}(iii)).
\end{remark}

\subsection{Proof of Theorem~C and Corollary~C.1}\label{ssec:C-deduction}

We run the proof of Theorem~B in \S\ref{sec:thmB}, at the precision $A=2A'+4$ and coefficient exponent $C=2$ used there, with the bands
of $\Bpoly$ in place of those of $\Bexp$. That proof sees the band system only at the places in Steps~1--7 below; everything else, in
particular the $Z$-rough M\"obius sums of the Type~I estimate, involves no bands and is unchanged. Throughout, $x\in\mathcal X_N^\delta$,
$L=\log x$, and ``for large $x$'' allows thresholds that depend on $\delta$, $A'$ and the datum.

\smallskip\noindent\emph{Step 1 (sizes; Lemma~\ref{lem:B-elem}(a) and~(c)).} By Remark~\ref{rem:bands}(i) and~(iii), every band prime is odd, lies in $(L^{c_1},L^{2c_K}]$, is
below $Z=\exp(L^{0.24})$ for large $x$ and does not divide $N$, and the bands are disjoint since $c_{i+1}=5c_i>2c_i$. So every
$a\in\mathcal A^N$ is a product of $K$ distinct odd primes, squarefree, coprime to $N$ and to every $Z$-rough integer, with
$L^{S_K}<a\le L^{2S_K}=x^{o(1)}$, and $\#\mathcal A^N\le\prod_iL^{2c_i}=L^{2S_K}=x^{o(1)}$. Where \S\ref{sec:thmB} uses that band primes
exceed every fixed power of $L$, the lower bound $L^{c_1}$ is used instead: for the pairs sharing a prime (Step~5) and in the main
term (Step~8).

\smallskip\noindent\emph{Step 2 (masses; Lemma~\ref{lem:B-elem}(b)).} By Remark~\ref{rem:bands}(ii), uniformly in even $N$, $V_i^N=\log2+O(1/(c_1\log L))$, which
includes the deficit $V_i-V_i^N\le\omega(N)L^{-c_1}\le2L^{1-c_1}$ from the puncturing. So for large $x$,
$\sum_{a\in\mathcal A^N}1/a=\prod_iV_i^N\le1$, and $\prod_iV_i^N=(\log2)^K\bigl(1+O_K(1/(c_1\log L))\bigr)$.

\smallskip\noindent\emph{Step 3 (one mark per value; Lemma~\ref{lem:B-elem}(e)).} If $N-k\ge N/3$ and $N-k=ah$ with $a\in\mathcal A^N$ and $h$ prime, then
$h\ge N/(3a)\ge N/(3L^{2S_K})>L^{2c_K}$ for large $x$, so $h$ is not a band prime. Hence $a$ is the product of all band-prime factors
of $N-k$, and $G_N(k)\in\{0,1\}$. Since $2x\le N/2$, this covers every $k\le2x(1+o(1))$, in particular every $k\in(x,2x]$.

\smallskip\noindent\emph{Step 4 (Type~I; Proposition~\ref{prop:B-typeI}, \S\ref{ssec:B-typeI}).} The marks enter the Type~I estimate only through Steps~1--3 and through
the size of the prime cofactor $h=(N-k)/a$ for $k\le2x$: $h\ge N/(2a)>\max(Z,L^{2c_K})$, and $h\ge2xL^{-2S_K}>x^{2/5}$ for large $x$,
which is what removes the moduli not coprime to $N$. So the Type~I estimate of \S\ref{ssec:B-typeI} holds as stated, with the same main
term and singular series $\mathfrak S(aN)$.

\smallskip\noindent\emph{Step 5 (Type~II; Proposition~\ref{prop:B-typeII}, \S\ref{ssec:B-typeII}).}
\begin{itemize}
\item The truncation error of the smoothing ($\mathcal E_{\mathrm{Mel}}$ in the proof of Proposition~\ref{prop:B-typeII}) is bounded through
  $\sum_{k\le12x,\,k<N}\tau(k)G_N(k)\le12x(L+5)\prod_iV_i^N+2\sqrt{12x}\,\#\mathcal A^N\ll xL$, by Steps~1 and~2.
\item Since $\eta(a/Y)\ne0$ forces $a/4<Y<a$, only the scales $Y\in2^{\mathbb Z}$ with $L^{S_K}/4<Y<L^{2S_K}$ occur, and there are
  $O(S_K\log L)$ of them. In particular $\log(N/Y)\ge L/2$, as the Cauchy--Schwarz step \eqref{eq:B-cauchy} over the prime cofactor requires.
\item Pairs of marks sharing a prime (Lemma~\ref{lem:B-shared}): the per-mark bound $\sum_h\tau(N-\ell h)^2\ll(X/Y)L^3$ used in its proof needs $Y\ll X^{1/4}L$, which
  holds since $Y<L^{2S_K}\le X^{1/4}$ for large $x$ (as $X>x/5$). The pairs $(a,b)$ in $[Y,4Y]^2$ with $(a,b)>1$ number at most
  $16Y^2\sum_{p>L^{c_1}}p^{-2}\le16Y^2L^{-c_1}$, so they contribute $\ll XY\,L^{7-c_1}\le XY\,L^{-A}$, since $c_1\ge A+7$.
\item The hand-off. The coefficients $\alpha$, $\beta$ of \S\ref{ssec:B-typeII} lie in $\mathcal C^\mu_N(M;B)$ and $\mathcal C_N(\fN)$
  with $C=2$ and the smoothing exponent $B=A'+4$ of \S\ref{sec:thmB}; every kept box $(x,M,\fN)$ lies in $\mathcal R_{\delta/5}(N)$
  (Definition~\ref{def:range}); and the marks are those of the datum at $L_x=\log x$, punctured at $N$, by Definition~\ref{def:bands}.
  So Hypothesis $\RE(\Bpoly,7/8)$ at $(A,C,B)=(2A'+4,2,A'+4)$ with $\delta_0=\delta/5$, together with $\QRH(7/8)$, gives
  $|\Qsgn|\le2C_0\,XY\,L^{-A}$ (Remark~\ref{rem:RE-use}(i)), and the Cauchy--Schwarz step gives $|T_Y|\ll_\delta XL^{-(A+1)/2}$. Only
  this instance of Hypothesis~RE is used.
\item Summing, as in \eqref{eq:B-T3}: the $O(S_K\log L)$ mark scales, the $O(L)$ boxes and the Mellin factor $O(\log L)$ together cost $L^{1+o(1)}$, so the
  Type~II sum is $\ll xL^{1+o(1)-(A+1)/2}=xL^{-A'-3/2+o(1)}$; with the smoothing errors of \S\ref{ssec:B-typeII} at $B=A'+4$, it is
  $\ll xL^{-A'-1}$.
\end{itemize}

\smallskip\noindent\emph{Step 6 (assembly; \eqref{eq:B-vaughan} and \eqref{eq:B-sharp}).} Apply Proposition~\ref{prop:vaughan} with $F=G_N\one_{(x,2x]}$, so that $\|F\|_\infty\le1$ by
Step~3. The Type~I estimate at precision $A'+1$ and the Type~II bound give \eqref{eq:C-main}, with error
$O(xL^{-A'-1})+O(Z)\ll xL^{-A'}$.

\smallskip\noindent\emph{Step 7 (the order of choices; \S\ref{ssec:B-proof}).} Fix $\delta$ and $A'>1$; then $A=2A'+4$, $C=2$ and $B=A'+4$; then $E_0$,
$G=E_0+5$, $A_0=\lceil G+4\rceil$ and $K$; then $\varepsilon_\sharp$ and $c_1>\cpoly$, where $\cpoly$ is computed from $A$, $C$, $E_0$,
$K$, $\varepsilon_\sharp$ and the exponents $C_i^{\mathrm{LWW}}$ of Definition~\ref{def:bands}; then $c_i=5^{i-1}c_1$; then the
parameters of the Type~I estimate, which are free (its precision $A'+1$, its sieve depth and the Bombieri--Vinogradov level, as in
\S\ref{ssec:B-typeI}); last, $x\ge x_0$. No threshold depends on a later choice: $K$ is fixed before the bands, and $c_1$, although it
depends on $K$, is fixed after it. Hence $x_0$ and the implied constant in \eqref{eq:C-main} depend only on $\delta$, $A'$ and the
datum. This proves Theorem~C.

\smallskip\noindent\emph{Step 8 (Corollary~C.1; the proof of Corollary~B.1 in \S\ref{ssec:B-proof}).} For $x<t\le2x$ and $a\in\mathcal A^N$ we have $N-t\in[N/2,N)$, $0\le\log N-L\le\log(1/\delta)$
and $0<\log a\le2S_K\log L$, so $1/\log((N-t)/a)=L^{-1}\bigl(1+O_\delta(S_K\log L/L)\bigr)$. Every prime factor of $a$ exceeds $L^{c_1}$
and does not divide $N$, so $\mathfrak S(aN)=\mathfrak S(N)\prod_{p\mid a}(1+1/(p-2))=\mathfrak S(N)(1+O(KL^{-c_1}))$. With Step~2, the
main term of \eqref{eq:C-main} is
\[
\mathfrak S(N)(\log2)^K\frac xL\Bigl(1+O_K\Bigl(\frac1{c_1\log L}\Bigr)+O_\delta\Bigl(\frac{S_K\log L}L\Bigr)\Bigr).
\]
By Step~3, $G_N(p)=1$ exactly when $p\in(x,2x]$ is counted by $P_N(x)$, so $P_N(x)=\sum_{x<p\le2x}G_N(p)$. The prime powers in $(x,2x]$
contribute $O(\sqrt x\,L)$ to the left side of \eqref{eq:C-main}, and $L<\log p\le L+\log2$ for $p\in(x,2x]$. So dividing by $L$
costs a relative $O(1/L)$, absorbed in $O_\delta(S_K\log L/L)$, and the error $O(xL^{-A'})$ becomes a relative $O(L^{1-A'})$, since
$\mathfrak S(N)\ge2C_2>1$. This is~(a). Since $A'>1$, all three relative errors tend to $0$, and $L\le\log N\le L+\log(1/\delta)$; this
gives the $\asymp$ statement. For~(b), take $x=N/4\in\mathcal X_N^\delta$: by (a), $P_N(N/4)>0$ for every large even $N$; by Step~1, each
$a\in\mathcal A^N$ is a product of exactly $K$ distinct primes, one in each band, with $L^{S_K}<a\le L^{2S_K}$ for $L=\log(N/4)$; and
$(\log(N/4))^{S_K}=(\log N)^{S_K}(1-\log4/\log N)^{S_K}=(1-o(1))(\log N)^{S_K}$, since $S_K$ is fixed. \qed

%% file: sec6_theoremD.tex
\makeatletter
\@ifundefined{theoremD}{\theoremstyle{plain}\newtheorem*{theoremD}{Theorem D}}{}
\@ifundefined{corollaryD}{\theoremstyle{plain}\newtheorem*{corollaryD}{Corollary D.1}}{}
\makeatother
\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\RE}{\mathrm{RE}}
\providecommand{\Bwide}{\mathfrak B_{\mathrm{wide}}}
\providecommand{\Qsgn}{Q^{\mathrm{sgn}}_Y}
\providecommand{\fN}{\mathfrak N}
\providecommand{\one}{\mathbf 1}
\providecommand{\Lfl}{\Lambda^{\flat}}
\providecommand{\Lsh}{\Lambda^{\sharp}}
\providecommand{\Eprime}{\mathcal E'_N}

\section{A conditional reduction}\label{sec:thmD}

This section proves a conditional reduction of the binary Goldbach asymptotic. It is not a route to Goldbach's conjecture. Theorem~D
splits the Goldbach sum at a smooth cut. One part is evaluated up to the discrepancy of the primes in the progressions $n\equiv N\pmod
d$ with $d<Ne^{-(\log N)^a/2}$; the other is weighted by the short-divisor part $\Lfl$ of $\Lambda$, and it is $o(N)$ under $\QRH(\theta)$ and
Hypothesis $\RE(\Bwide,\theta)$. Corollary~D.1 deduces $G(N)\sim\mathfrak S(N)N$ from a hypothesis $(I'_a)$ on that discrepancy. Hypothesis
$(I'_a)$ concerns moduli up to a level that eventually exceeds $N^\nu$ for every fixed $\nu<1$; it is beyond known techniques and is not proved here, and Hypothesis RE is not
proved either (Remark~\ref{rem:RE-use}(v)). Section~\ref{ssec:D-hyp} describes what $(I'_a)$ asks for.

In the proof, Hypothesis RE is used once, in \S\ref{ssec:D-typeII}, and $\QRH(\theta)$ enters only through (RE2) there. Everything
else is proved in \S\S\ref{ssec:D-model}--\ref{ssec:D-proof} from Proposition~\ref{prop:vaughan} and the classical inputs of
\S\ref{ssec:classical}.

\subsection{Statement}\label{ssec:D-statement}

Throughout this section $N$ is an even integer, $N\to\infty$, and $L=\log N$. Put
\begin{equation}\label{eq:D-GN}
G(N)=\sum_{1\le n<N}\Lambda(n)\Lambda(N-n),\qquad
\mathfrak S(N)=2\prod_{p>2}\Bigl(1-\frac1{(p-1)^2}\Bigr)\prod_{\substack{p\mid N\\ p>2}}\frac{p-1}{p-2}.
\end{equation}
Here $\Lambda(1)=0$ and $\mu(1)=1$, and no arithmetic function is evaluated at a nonpositive integer. For integers $d\ge1$ and real
$y\ge0$ put
\begin{equation}\label{eq:D-model}
\begin{gathered}
\Psi(y;d,N)=\sum_{\substack{1\le n\le\min(y,N-1)\\ n\equiv N\ (\mathrm{mod}\ d)}}\Lambda(n),\\
M_N(y;d)=\frac d{\varphi(d)}\,\frac N{\varphi(N)}\,\#\{k\ge1:\ 1\le N-kd\le y,\ (k,N)=1\},
\end{gathered}
\end{equation}
\begin{equation}\label{eq:D-Eprime}
\Eprime(Q)=\sum_{\substack{1\le d<Q\\ (d,N)=1}}\ \max_{0\le y\le N}\bigl|\Psi(y;d,N)-M_N(y;d)\bigr|.
\end{equation}
Both $\Psi$ and $M_N$ count integers $N-kd$ with $k\ge1$. The maximum is over real $y$; it exists because both functions are step
functions of $y$ with finitely many jumps. $\Eprime(Q)$ is nondecreasing in $Q$.

\emph{Parameters.} Fix $\theta<1$, and choose the following in this order.
\begin{itemize}
\item[(D1)] Real numbers $D_*>18$ and $E_0>D_*+6$; put $G=E_0+5$ and $A_0=\lceil G+4\rceil$; choose an integer $K>200(G+3)$.
\item[(D2)] A real $g'$ with $0<g'\le1/(40K)$, and exponents with $1/10<a_1$, $a_{i+1}-a_i\ge2g'$ $(1\le i<K)$ and $a_K+g'<1/5$.
\item[(D3)] A real $a$ with $0<a<a_1$, and a real function $\psi\in C^{1,1}[0,\infty)$, nonincreasing, with $0\le\psi\le1$, $\psi=1$
  on $[0,1/2]$ and $\psi=0$ on $[1,\infty)$.
\item[(D4)] The remaining precisions of the proof (Type~I, Bonferroni, Bombieri--Vinogradov and smoothing,
  \S\S\ref{ssec:D-typeI}--\ref{ssec:D-typeII}), sufficiently large in terms of the choices above; they do not change $K$. Finally
  $N$ is taken sufficiently large.
\end{itemize}
Here $C^{1,1}$ means continuously differentiable with Lipschitz derivative, and norms of $\psi''$ are essential suprema. By (D1),
$(E_0,K)$ is admissible for $(D_*,1)$ in the sense of Definition~\ref{def:chain}, and with (D2) it is a datum for $\Bwide$ at
$(D_*,1)$ (Definition~\ref{def:bands}). An admissible example is $D_*=19$, $E_0=26$, $G=31$, $A_0=35$, $K=6801$, $g'=1/272040$ and
$a_i=1/10+(2i-1)g'$, for which $a_K+g'=3/20$. Put
\begin{equation}\label{eq:D-cut}
S=\exp(L^a),\quad \ell=\log S=L^a,\quad Q_a=NS^{-1/2}=Ne^{-L^a/2},\quad w^\flat(b)=\log b\;\psi\Bigl(\frac{\log b}{\ell}\Bigr)\ (b\ge1),
\end{equation}
and $\Lfl=\mu\ast w^\flat$, $\Lsh=\Lambda-\Lfl$. Since $w^\flat(b)=0$ for $b\ge S$, $\Lfl(m)=\sum_{b\mid m,\,b<S}\mu(m/b)w^\flat(b)$.

\begin{theoremD}
Assume $\QRH(\theta)$ for a fixed $\theta<1$ and Hypothesis $\RE(\Bwide,\theta)$ of \S\ref{ssec:RE}; Proposition~\ref{prop:vaughan}
and the classical inputs of \S\ref{ssec:classical} are also used. Fix the parameters as in \textup{(D1)--(D4)}.
\begin{itemize}
\item[\textup{(i)}] Then
\begin{equation}\label{eq:Dflat}
\Bigl|\sum_{p<N}\log p\;\Lfl(N-p)\Bigr|\ll KNL^{-g'}(\log L)^2=o(N),
\end{equation}
\begin{equation}\label{eq:Dmain}
G(N)=\mathfrak S(N)N+O\bigl(L\,\Eprime(Ne^{-L^a/2})\bigr)+o(N).
\end{equation}
Both bounds are uniform over even $N$, including integers with many small prime factors. The constants and the function implicit in
$o(N)$ may depend on $\theta$, $D_*$, $E_0$, $K$, $g'$, $(a_i)$, $a$, $\psi$, the precisions of \textup{(D4)} and the constants of
Hypothesis~RE. Thresholds are ineffective. No uniformity is claimed as $a\downarrow0$, as $a\uparrow a_1$, or as the bands or the cut
vary with $N$.
\item[\textup{(ii)}] The same holds for every fixed $0<a<1/5$ if the bands are chosen after $a$: keep \textup{(D1)}, choose
$a_1\in(\max(a,1/10),1/5)$, then $0<g'\le1/(40K)$ with $(2K-1)g'<1/5-a_1$, and put $a_i=a_1+2(i-1)g'$. These exponents satisfy
\textup{(D2)}, so $K$ does not depend on $a$, while $g'$, the bands and the threshold may. There is no assertion at $a=1/5$.
\end{itemize}
\end{theoremD}

\begin{corollaryD}
Under the hypotheses of Theorem~D, if, for a fixed $a$ as in Theorem~D, there exist fixed $\varepsilon>0$, $C_H<\infty$ and $N_H$
such that for every even $N\ge N_H$
\begin{equation}\label{eq:IIa}
(I'_a)\qquad \Eprime\bigl(Ne^{-L^a/2}\bigr)\le C_H\,N\,L^{-1-\varepsilon},
\end{equation}
then $G(N)=\mathfrak S(N)N+o(N)$, hence $G(N)\sim\mathfrak S(N)N$.
\end{corollaryD}

Indeed \eqref{eq:Dmain} and \eqref{eq:IIa} give an error $O(C_HNL^{-\varepsilon})$, and
$\mathfrak S(N)\ge2\prod_{p>2}(1-(p-1)^{-2})>0$. The terms of $G(N)$ in which $n$ or $N-n$ is a proper prime power contribute
$O(N^{1/2}L^3)=o(N)$, so under the hypotheses of Corollary~D.1 also $\sum_{p+p'=N}\log p\log p'\sim\mathfrak S(N)N$, and every
sufficiently large even $N$ is a sum of two primes. This is a conditional implication. Hypothesis $(I'_a)$ is beyond known techniques
and is not proved here, and Hypothesis RE is not proved either. Corollary~D.1 is not a present route to Goldbach's conjecture.

\begin{remark}\label{rem:D-level}
(i) The level $Q_a=Ne^{-L^a/2}$ exceeds $N^\nu$ for every fixed $\nu<1$, so $(I'_a)$ lies outside the range of the Elliott--Halberstam
conjecture as formulated at fixed levels $N^\nu$, $\nu<1$. It asks for one saving $L^{-1-\varepsilon}$, for the single residue class
$N$, against the exact local model $M_N$.

(ii) If for some fixed $C>0$ and $\varepsilon>0$ one has $\Eprime(NL^{-C})\ll NL^{-1-\varepsilon}$ uniformly over even $N$, then
$(I'_a)$ holds with the same $\varepsilon$, since $\Eprime(Q)$ is nondecreasing in $Q$ and $e^{L^a/2}>L^C$ for large $N$.
\end{remark}

\subsection{The exact-coprimality model}\label{ssec:D-model}

Throughout the proof $P$ denotes an arbitrary fixed positive number, a power of $\log$ to be saved, and implied constants may depend
on it. Put
\[
r_N=\frac N{\varphi(N)},\qquad f_N(d)=\mu(d)\,\frac d{\varphi(d)}\,\one_{(d,N)=1},\qquad F_N(y)=\sum_{1\le d<y}f_N(d).
\]

\begin{lemma}\label{lem:D-partial}
Uniformly in even $N$:
\begin{itemize}
\item[\textup{(i)}] for fixed $0<\eta_1<1$, $F_N(y)\ll yL^{-P}$ for $N^{1-\eta_1}\le y\le N$;
\item[\textup{(ii)}] for fixed $0<\epsilon_0<1$ and $\log D\ge L^{\epsilon_0}$,
\[
\sum_{d<D}\frac{f_N(d)}d\ll L^{-P},\qquad \sum_{d<D}\frac{f_N(d)\log d}d=-\mathfrak S(N)+O(L^{-P}),\qquad F_N(D)\ll DL^{-P}.
\]
\end{itemize}
\end{lemma}

\begin{proof}
Write $f_N=\mu\ast\vartheta_N$. Comparing local factors gives, for $j\ge1$, $\vartheta_N(p^j)=1$ if $p\mid N$ and
$\vartheta_N(p^j)=-1/(p-1)$ if $p\nmid N$. Let $\sigma=1/\log(3L)$, so that $0<\sigma\le1/4$. Then
\[
\mathcal H_N:=\sum_{e\ge1}\frac{|\vartheta_N(e)|}{e^{1-\sigma}}=\prod_{p\mid N}\bigl(1-p^{\sigma-1}\bigr)^{-1}\prod_{p\nmid N}\Bigl(1+\frac1{(p-1)(p^{1-\sigma}-1)}\Bigr)
\ll(\log 3L)^{B_0}
\]
with an absolute $B_0$. The second product converges uniformly. In the first, the primes $p\le L^2$ have $p^\sigma\le e^2$, so their
factors have logarithm $O(1+\sum_{p\le L^2}1/p)$; and there are at most $L/(2\log L)$ prime divisors of $N$ above $L^2$, each
contributing $O(L^{-2+2\sigma})$. This holds for every even $N$, primorial-type $N$ included.

In $F_N(y)=\sum_{e<y}\vartheta_N(e)\sum_{m<y/e}\mu(m)$, split at $e=\sqrt y$. The prime number theorem for $\mu$ on $e\le\sqrt y$, and
$\sum_{e>\sqrt y}|\vartheta_N(e)|/e\le y^{-\sigma/2}\mathcal H_N$ on the rest, give for $y\ge4$ and every fixed $b$
\begin{equation}\label{eq:D-FN}
|F_N(y)|\ll_b y\mathcal H_N\bigl((\log y)^{-b}+y^{-\sigma/2}\bigr).
\end{equation}
For $N^{1-\eta_1}\le y\le N$ we have $y^{-\sigma/2}\le\exp(-(1-\eta_1)L/(2\log 3L))$, and (i) follows. For (ii), partial summation
from \eqref{eq:D-FN} bounds the tails beyond $D$ of $\sum_df_N(d)/d$ and $\sum_df_N(d)(\log d)/d$ by
$\mathcal H_N\{(\log D)^{2-b}+D^{-\sigma/2}((1+\log D)/\sigma+\sigma^{-2})\}$, which is $O(L^{-P})$ when $\log D\ge L^{\epsilon_0}$ and $b$ is
large; the same holds with $d^{-1-s}$ for $0\le s\le1$, so both series converge uniformly there. For $s>0$,
\[
\mathcal D_N(s):=\sum_{d\ge1}\frac{f_N(d)}{d^{1+s}}=\prod_{p\nmid N}\Bigl(1-\frac{p^{-s}}{p-1}\Bigr)
=\zeta(1+s)^{-1}\prod_{p\mid N}\bigl(1-p^{-1-s}\bigr)^{-1}\prod_{p\nmid N}\frac{1-p^{-s}/(p-1)}{1-p^{-1-s}},
\]
and the last product converges uniformly near $s=0$, because $2\mid N$. By the uniform convergence, $\mathcal D_N(0)=0$ and
$-\sum_df_N(d)(\log d)/d=\mathcal D_N'(0)=r_N\prod_{p\nmid N}(1-(p-1)^{-2})=\mathfrak S(N)$. With the tail bounds this gives the first
two estimates of (ii); the third is \eqref{eq:D-FN} at $y=D$.
\end{proof}

\begin{lemma}\label{lem:D-interchange}
Let $\Delta_N(k)=r_N\one_{(k,N)=1}-1$. Let $1\le k_1\le N$, $D_1=N/k_1$, and let $w$ be nondecreasing on $[1,\infty)$ with
$0\le w(k)\le\log k$ and $w(k)=0$ for $k<k_1$. Then, uniformly in even $N$, $k_1$ and $w$,
\[
\sum_{d<D_1}f_N(d)\sum_{k<N/d}w(k)\Delta_N(k)=o(N).
\]
\end{lemma}

\begin{proof}
Inclusion--exclusion over $e\mid N$ gives $\sum_{k\le t}\Delta_N(k)=-(r_N-1)\{t\}-r_N\sum_{e\mid N,\,e>1}\mu(e)\{t/e\}$, so
\begin{equation}\label{eq:D-Delta}
\sup_{t\ge0}\Bigl|\sum_{1\le k\le t}\Delta_N(k)\Bigr|\le r_N2^{\omega(N)}.
\end{equation}
Put $c_w(X)=\sum_{k<X}w(k)\Delta_N(k)$. By partial summation and \eqref{eq:D-Delta}, $|c_w(X)|\le2r_N2^{\omega(N)}\log X$, since
$w\le\log X$ on $[1,X)$ and its variation there is at most $\log X$. Fix $0<\eta_1<1$ and put $Y_1=N^{1-\eta_1}$. As
$\sum_{d<Y}|f_N(d)|\ll Y$, $r_N\ll\log\log N$ and $2^{\omega(N)}=N^{o(1)}$, the terms with $d<\min(Y_1,D_1)$ contribute
$N^{1-\eta_1+o(1)}$. If $D_1>Y_1$, interchanging the two finite sums gives exactly
\[
\sum_{Y_1\le d<D_1}f_N(d)\,c_w(N/d)=\sum_{k_1\le k<N/Y_1}w(k)\Delta_N(k)\bigl[F_N(N/k)-F_N(Y_1)\bigr],
\]
since $w(k)\ne0$ forces $k\ge k_1$ and hence $N/k\le D_1$; for each $k$ the $d$-range is $[Y_1,N/k)$, and both endpoint conventions are
those of $F_N$. Both arguments of $F_N$ lie in $[Y_1,N]$, so Lemma~\ref{lem:D-partial}(i) and $|\Delta_N(k)|\le r_N$ bound this by
$\ll Nr_NL^{-P}\sum_{k<N^{\eta_1}}(\log k)/k\ll Nr_NL^{2-P}$. No short-interval estimate for $\mu$ is used.
\end{proof}

\subsection{The smooth split and its Type~I half}\label{ssec:D-split}

Put $w(k)=\log k\,[1-\psi(\log k/\ell)]$ for $k\ge1$, and $w(t)=0$ for $t<1$. By (D3), $w$ is nonnegative and nondecreasing on
$[1,\infty)$, $w(k)\le\log k$, $w(k)=0$ for $k\le S^{1/2}$, and $w(k)=\log k$ for $k\ge S$. Since $\Lambda=\mu\ast\log$ and
$\log=w+w^\flat$, we have $\Lsh=\mu\ast w$, and
\begin{equation}\label{eq:D-split}
\begin{gathered}
G(N)=T^\sharp+T^\flat,\qquad T^\flat=\sum_{n<N}\Lambda(n)\Lfl(N-n),\\
T^\sharp=\sum_{n<N}\Lambda(n)\Lsh(N-n)=\sum_{d<Q_a}\mu(d)\sum_{k<N/d}w(k)\Lambda(N-dk),
\end{gathered}
\end{equation}
exactly, all sums over $n$ starting at $1$: writing $N-n=dk$, $w(k)\ne0$ forces $k>S^{1/2}$, hence $d<N/S^{1/2}=Q_a$.

\begin{proposition}\label{prop:D-typeIhalf}
Uniformly in even $N$, $T^\sharp=\mathfrak S(N)N+O(L\,\Eprime(Q_a))+o(N)$. The proof uses only the monotonicity and the support of $\psi$.
\end{proposition}

\begin{proof}
If $(d,N)>1$, a nonzero $\Lambda(N-dk)$ requires $N-dk$ to be a power of a prime dividing $N$; there are $O(\omega(N)L)$ such $k$ for
each $d$, of weight at most $L^2$, so these $d$ contribute $O(Q_a\omega(N)L^3)=o(N)$.

For $(d,N)=1$, $\sum_{k<N/d}w(k)\Lambda(N-dk)=\int_{[0,N]}w((N-y)/d)\,d\Psi(y;d,N)$, and the corresponding model sum
$\frac d{\varphi(d)}r_N\sum_{k<N/d,\,(k,N)=1}w(k)$ is the same integral against $M_N(y;d)$. The integrand is nonincreasing in $y$,
bounded by $L$ and zero at $y=N$, and $\Psi-M_N$ vanishes at $y=0$; integrating by parts, the two differ by at most
$L\max_{y\le N}|\Psi(y;d,N)-M_N(y;d)|$. Hence
\[
T^\sharp=\sum_{d<Q_a}f_N(d)\,r_N\sum_{\substack{k<N/d\\ (k,N)=1}}w(k)+O\bigl(L\,\Eprime(Q_a)\bigr)+o(N).
\]
By Lemma~\ref{lem:D-interchange} with $k_1=S^{1/2}$ and $D_1=Q_a$, replacing $r_N\one_{(k,N)=1}$ by $1$ costs $o(N)$. Since $w$ is
monotone and at most $L$, $\sum_{k<X}w(k)=\int_1^Xw(u)\,du+O(L)$, at a total cost $O(Q_aL\log\log N)=o(N)$. With $\psi(t)=1$ for $t<0$
and
\[
c_S(X)=\int_0^{\min(X,S)}\psi\Bigl(\frac{\log u}\ell\Bigr)\log u\,du,\qquad \int_1^Xw(u)\,du=X(\log X-1)-c_S(X)\quad(X\ge1),
\]
using $\int_0^1\log u\,du=-1$. Therefore
\[
T^\sharp=N\Bigl[(L-1)\sum_{d<Q_a}\frac{f_N(d)}d-\sum_{d<Q_a}\frac{f_N(d)\log d}d\Bigr]-\sum_{d<Q_a}f_N(d)\,c_S(N/d)+O\bigl(L\,\Eprime(Q_a)\bigr)+o(N).
\]
Since $\log Q_a\sim L$, Lemma~\ref{lem:D-partial}(ii) makes the first term $\mathfrak S(N)N+O(NL^{1-P})$. In the second, for
$d\le N/S$ we have $c_S(N/d)=c_S(S)=O(S\ell)$ and Lemma~\ref{lem:D-partial}(i) gives $O(N\ell L^{-P})$. For $N/S<d<Q_a$, the function
$h(t)=c_S(N/t)$ satisfies $|h(t)|\le(N/t)\ell+1$ and $|h'(t)|\le N\ell/t^2$, and partial summation against $F_N(t)\ll tL^{-P}$ gives
$O(N\ell L^{-P}(1+\int_{N/S}^{Q_a}dt/t))=O(N\ell^2L^{-P})$.
\end{proof}

\begin{remark}[A sharp cut]\label{rem:D-sharp}
The same argument with $w(k)=\log k\,\one_{k\ge k_0}$ proves: for fixed $0<\epsilon_0<1$, uniformly for
$L^4\le k_0\le Ne^{-L^{\epsilon_0}}$ and with $D_0=N/k_0$ and $F(k)=\sum_{d<N/k}\mu(d)\Lambda(N-dk)$,
\[
G(N)=\mathfrak S(N)N+O\bigl(L\,\Eprime(D_0)\bigr)+O\Bigl(\sum_{2\le k<k_0}\log k\,|F(k)|\Bigr)+o(N).
\]
Here $G(N)=\sum_{k\ge k_0}\log k\,F(k)+\sum_{2\le k<k_0}\log k\,F(k)$; the $d<D_0$ not coprime to $N$ cost $O(D_0\omega(N)L^3)=o(N)$,
because $k_0\ge L^4$ and $\omega(N)\ll L/\log L$; the variation of $w$, including its jump at $k_0$, is $O(L)$; and the main term is
$N[(L-1)\sum_{d<D_0}f_N(d)/d-\sum_{d<D_0}f_N(d)(\log d)/d]-k_0(\log k_0-1)F_N(D_0)+o(N)=\mathfrak S(N)N+o(N)$ by
Lemma~\ref{lem:D-partial}(ii). This sharp form is not used below.
\end{remark}

\subsection{The flat weight and a uniform fibre sieve}\label{ssec:D-sieve}

Write $m=m_sm_r$, where $m_s$ is the product of the full powers of the primes below $S$ that divide $m$, and $m_r$ has no prime factor
below $S$. A divisor $b<S$ of $m$ divides $m_s$, and $m/b=m_r\cdot(m_s/b)$ with coprime factors, so
\begin{equation}\label{eq:D-kappa}
\Lfl(m)=\mu(m_r)\,\kappa(m_s),\qquad \kappa(s)=\sum_{b\mid s}\mu(s/b)\log b\;\psi\Bigl(\frac{\log b}\ell\Bigr),
\end{equation}
with no squarefreeness assumption. Thus $\kappa(1)=0$, and $\kappa(s)=\Lambda(s)$ for $s\le S^{1/2}$. Put $W_S(m)=|\kappa(m_s)|$ and
$\tau_S(m)=\#\{b<S:\ b\mid m\}$. Then
\begin{equation}\label{eq:D-envelope}
|\Lfl(m)|\le W_S(m)\le\ell\,\tau_S(m)\le\ell\,\tau(m).
\end{equation}
The first inequality can be strict when $m_r$ is not squarefree; for this reason the bounds below are proved for $W_S$.

\begin{lemma}\label{lem:D-L1}
$\displaystyle\sum_{s\ S\text{-smooth}}\frac{|\kappa(s)|}{\varphi(s)}\ll_\psi\ell\log(2+\ell)$, the sum running over all $S$-smooth
$s\ge1$, prime powers included.
\end{lemma}

\begin{proof}
Let $\varrho(t)=t\psi(t/\ell)$ for $t\ge0$. Then $\|\varrho'\|_\infty\le1+\|\psi'\|_\infty=:\Gamma_1$ and
$\|\varrho''\|_\infty\le(2\|\psi'\|_\infty+\|\psi''\|_\infty)/\ell=:\Gamma_2$, the latter almost everywhere. If $s$ has distinct
prime factors $p_1<\dots<p_j$, then with $t=\log s$ and $h_i=\log p_i$,
\[
\kappa(s)=\sum_{I\subseteq\{1,\dots,j\}}(-1)^{|I|}\varrho\Bigl(t-\sum_{i\in I}h_i\Bigr).
\]
For $j=1$ this is a first difference, and $|\kappa(p^e)|\le\Gamma_1\log p$. For $j\ge2$, group the terms by $I\cap\{3,\dots,j\}$; each
group is a second difference in the first two coordinates at nonnegative arguments, which for $\varrho\in C^{1,1}$ is a double integral
of $\varrho''$, so $|\kappa(s)|\le2^{j-2}\Gamma_2\log p_1\log p_2$. Sum over the exponents with $\sum_{e\ge1}1/\varphi(p^e)=p/(p-1)^2$,
over the primes above $p_2$ with the factor $\prod_{p_2<p<S}(1+2p/(p-1)^2)\ll(\ell/\log p_2)^2$, and over $p_1<p_2$ with
$\sum_{p<y}(\log p)p/(p-1)^2\ll\log y$. The part with $j\ge2$ is then $\ll\Gamma_2\ell^2\sum_{p<S}p/(p-1)^2\ll_\psi\ell\log(2+\ell)$,
and the part with $j=1$ is $\ll\Gamma_1\sum_{p<S}(\log p)/p\ll_\psi\ell$.
\end{proof}

\begin{lemma}[Selberg's sieve with a uniform constant]\label{lem:D-selberg}
Let $J$ be an interval of real length $|J|$ and $z\ge2$. For each prime $\varpi<z$ let $\nu(\varpi)$ residue classes modulo $\varpi$
be forbidden, where $0\le\nu(\varpi)\le2$ and $\nu(\varpi)<\varpi$. Then the number of integers in $J$ that lie in no forbidden class is
\[
\ll|J|\prod_{\varpi<z}\Bigl(1-\frac{\nu(\varpi)}\varpi\Bigr)+z^2(\log2z)^{10},
\]
with an absolute implied constant, independent of the classes and of the position of $J$.
\end{lemma}

\begin{proof}
Selberg's upper-bound sieve \cite[(21.2), Theorem~21.1 and (21.8)]{Ko} at level $z$, for the density $\nu(d)/d$ on
squarefree $d$ composed of primes $\varpi<z$ with
$\nu(\varpi)\ge1$, bounds the count by $|J|/\mathcal J(z)$ plus $\sum_{d,e<z}|\rho_d\rho_e|\,|r_{[d,e]}|$, where
$\mathcal J(z)=\sum_{d<z}\mu^2(d)\prod_{\varpi\mid d}\nu(\varpi)/(\varpi-\nu(\varpi))$ over such $d$, the weights satisfy
$|\rho_d|\le1$, and $|r_d|\le\nu(d)\le2^{\omega(d)}$ because each of the $\nu(d)$ classes modulo $d$ meets $J$ in $|J|/d+O(1)$ integers.
The remainder is at most $(\sum_{d<z}2^{\omega(d)})^2\ll z^2(\log2z)^2$. For the denominator, fix $\xi=1/8$ and consider the
probability measure on squarefree $d$ composed of primes $\varpi<z^\xi$ that selects each $\varpi$ independently with probability
$\nu(\varpi)/\varpi$. Its total mass before normalisation is $\prod_{\varpi<z^\xi}(1-\nu(\varpi)/\varpi)^{-1}$, and
$\mathbb E(\log d)=\sum_{\varpi<z^\xi}\nu(\varpi)(\log\varpi)/\varpi\le2\xi\log z+O(1)$. By Markov's inequality the event $d<z$ has
probability at least $1/2$ for large $z$, and all these $d$ occur in $\mathcal J(z)$. By Mertens' theorem and $\nu\le2$,
$\prod_{z^\xi\le\varpi<z}(1-\nu(\varpi)/\varpi)^{-1}$ is bounded by a constant depending only on $\xi$. Hence
$\mathcal J(z)\gg\prod_{\varpi<z}(1-\nu(\varpi)/\varpi)^{-1}$ with an absolute constant.
\end{proof}

Let $T_0=N^{1/4}$, $z=N^{1/8}$ and $\mathfrak S^\circ(N)=\prod_{p\mid N,\,2<p<S}(p-1)/(p-2)$. For a prime $p\nmid N$ write
$N-p=sm$ with $s=(N-p)_s$. Then $(s,N)=1$ (a common prime would divide $p$), $s$ is odd, and $m$ has no prime factor below $S$.

\begin{lemma}[Fibre sieve]\label{lem:D-fibre}
Let $J\subset(0,N)$ be an interval and $\mathcal Q$ a set of primes in $[S,z)$ not dividing $N$. Then, uniformly in $N$, $J$ and
$\mathcal Q$,
\[
\sum_{\substack{p\in J,\ p\nmid N,\ (N-p)_s\le T_0\\ \varpi\nmid N-p\ (\varpi\in\mathcal Q)}}\log p\;W_S(N-p)
\ll_\psi|J|\,\mathfrak S^\circ(N)\log(2+\ell)\prod_{\varpi\in\mathcal Q}\Bigl(1-\frac1{\varpi-1}\Bigr)+N^{1/2+o(1)}.
\]
\end{lemma}

\begin{proof}
Fix $s\le T_0$, $S$-smooth and coprime to $N$; then $W_S(N-p)=|\kappa(s)|$ on the fibre. The primes $p=N-sm\in J$ with $p\ge z$
correspond to integers $m$ in an interval of length $|J|/s$ that avoid the following classes modulo the primes $\varpi<z$:
for $\varpi<S$ with $\varpi\nmid sN$, the two distinct classes $0$ and $Ns^{-1}$; for $\varpi<S$ with $\varpi\mid s$, the class $0$
(the prime condition then holds automatically); for $\varpi<S$ with $\varpi\mid N$, the class $0$ (the two conditions coincide; this
includes $\varpi=2$); for $S\le\varpi<z$, the class $Ns^{-1}$ (which is $0$ if $\varpi\mid N$); and for $\varpi\in\mathcal Q$ also the
class $0$, distinct from $Ns^{-1}$ because $\varpi\nmid N$. So $\nu(\varpi)\le2$ throughout, and
\[
\prod_{\varpi<z}\Bigl(1-\frac{\nu(\varpi)}\varpi\Bigr)\ll\frac{\mathfrak S^\circ(N)}{\ell\log z}\prod_{\varpi\mid s}\frac{\varpi-1}{\varpi-2}
\prod_{\varpi\in\mathcal Q}\Bigl(1-\frac1{\varpi-1}\Bigr),\qquad
\frac1s\prod_{\varpi\mid s}\frac{\varpi-1}{\varpi-2}\le\frac{C_\circ}{\varphi(s)},
\]
with $C_\circ=\prod_{\varpi\ge3}(1+1/(\varpi(\varpi-2)))$; the first by Mertens' theorem, since a factor $1-2/\varpi$ is
$(1-1/\varpi)(1-1/(\varpi-1))$. Apply Lemma~\ref{lem:D-selberg}, multiply by $\log p\le L$ (note $L/\log z=8$), and add at most $zL$
for the primes $p<z$. Summing over $s\le T_0$ with weight $|\kappa(s)|\le\ell\tau(s)$, the sieve remainders and the primes below $z$
cost $N^{1/2+o(1)}$, and the main terms give $|J|\mathfrak S^\circ(N)\ell^{-1}\prod_{\mathcal Q}(\cdots)\sum_s|\kappa(s)|/\varphi(s)$,
which Lemma~\ref{lem:D-L1} bounds. No asymptotic for primes in progressions is used.
\end{proof}

\begin{lemma}[The tail]\label{lem:D-tail}
$\displaystyle\sum_{\substack{p<N\\ (N-p)_s>T_0}}\log p\;W_S(N-p)\ll N\ell^4e^{-L^{1-a}/8}+N^{o(1)}\ll NL^{-P}$.
\end{lemma}

\begin{proof}
The primes $p\mid N$ contribute $N^{o(1)}$ by \eqref{eq:D-envelope}. For $p\nmid N$ with $(N-p)_s>T_0$, multiply the prime factors of
$(N-p)_s$, counted with multiplicity, one at a time; each is below $S$, so the first partial product exceeding $T_0$ is an $S$-smooth
divisor $d\in(T_0,T_0S]$ of $N-p$, coprime to $N$. Since $T_0S\le N^{1/3}$, the Brun--Titchmarsh inequality
\cite[Theorem~20.1]{Ko} in the reduced class
$p\equiv N\pmod d$ and Rankin's bound at exponent $1/\ell$ give
\[
\sum_{\substack{p<N,\ p\nmid N\\ (N-p)_s>T_0}}\log p\ll N\sum_{\substack{d>T_0\\ d\ S\text{-smooth}}}\frac1{\varphi(d)}
\le NT_0^{-1/\ell}\prod_{q<S}\Bigl(1+\sum_{j\ge1}\frac{q^{j/\ell}}{\varphi(q^j)}\Bigr)\ll N\ell^{2.72}e^{-L^{1-a}/4},
\]
because $q^{1/\ell}\le e$ for $q<S$, so the logarithm of the product is at most $e\sum_{q<S}1/q+O(1)$. By \eqref{eq:D-envelope} and
Brun--Titchmarsh at the moduli $[b_1,b_2]<S^2=N^{o(1)}$, which are coprime to $N$ whenever the class contains a prime $p\nmid N$,
\[
\sum_{p<N,\ p\nmid N}\log p\;W_S(N-p)^2\ll N\ell^2\sum_{b_1,b_2<S}\frac1{\varphi([b_1,b_2])}\ll N\ell^5;
\]
for the last step write $b_1=du$, $b_2=dv$ with $(u,v)=1$ and use $\varphi(duv)\ge\varphi(d)\varphi(u)\varphi(v)$ and
$\sum_{n\le t}1/\varphi(n)\ll\log2t$. Cauchy--Schwarz with the measure $\log p$ proves the lemma, since $a<1$.
\end{proof}

Lemmas~\ref{lem:D-fibre} (with $\mathcal Q=\emptyset$) and~\ref{lem:D-tail} give, for every interval $J\subset(0,N)$,
\begin{equation}\label{eq:D-interval}
\sum_{p\in J}\log p\;W_S(N-p)\ll_\psi|J|\,\mathfrak S^\circ(N)\log(2+\ell)+O(NL^{-P}),\qquad
\mathfrak S^\circ(N)\ll\frac N{\varphi(N)}\ll\log\log3N.
\end{equation}
In particular the left side is $O_\psi(N(\log L)^2)$ for $J=(0,N)$. We do not claim that the factor $\mathfrak S^\circ(N)$ is attained.

\subsection{Blocks, marks and exceptional sets}\label{ssec:D-blocks}

Put $\delta=L^{-g'}$. By \eqref{eq:D-interval}, the primes $p<\delta N$ and $p>(1-\delta)N$ contribute
\begin{equation}\label{eq:D-ends}
\ll_\psi\delta N\,\mathfrak S^\circ(N)\log(2+\ell)+O(NL^{-P})\ll NL^{-g'}(\log L)^2
\end{equation}
to the sum in \eqref{eq:Dflat}. The rest is covered by the blocks $I=(x,2x]\cap[\delta N,(1-\delta)N]$ with $x=2^{-j}N$, $j\ge1$
an integer; there are $O(1+\log L)$ of them, $\sum_Ix\le N$, and $N/x\le2L^{g'}$. On each block put $L_x=\log x$, so that
$L_x=L+O(\log L)$, and use the bands of $\Bwide$ at $L_x$ punctured at $N$ (Definition~\ref{def:bands}):
$\mathcal P_i^N=\{p\nmid N:\ e^{L_x^{a_i}}<p\le e^{L_x^{a_i+g'}}\}$, with masses $V_i^N$ and marks $\mathcal A^N$. By
Remark~\ref{rem:bands}(ii), $V_i^N=g'\log L_x+O(L_x^{-a_i})+O(\omega(N)e^{-L_x^{a_i}})$, so $\prod_iV_i^N=L_x^{o(1)}$. The bands stay
fixed as an endpoint of the block varies. Since $a<a_1$ and $a_K+g'<1/5$, for large $N$
\begin{equation}\label{eq:D-scales}
S<e^{L_x^{a_1}}\le\min\bigcup_i\mathcal P_i^N,\qquad \max\bigcup_i\mathcal P_i^N<e^{L_x^{1/5}}<Z=e^{L_x^{0.24}}.
\end{equation}
So band primes are coprime to $N$, odd, above $S$ and below $Z$.

Let $\omega_i(m)$ be the number of distinct prime factors of $m$ in $\mathcal P_i^N$, let $H$ be the property that $\omega_i(m)\ge1$ for
every $i$, put $\varsigma(h)=\prod_{i=1}^K(\omega_i(h)+1)^{-1}$, and let $\mathcal B_{\mathrm{sq}}$ be the set of $m$ divisible by
$p^2$ for some $p\in\bigcup_i\mathcal P_i^N$.

\begin{lemma}[Mark identity]\label{lem:D-marks}
For $m\notin\mathcal B_{\mathrm{sq}}$,
\[
\Lfl(m)\one_H(m)=\sum_{\substack{A\mid m\\ A\in\mathcal A^N}}\mu(A)\,v_S(m/A),\qquad v_S(h):=\mu(h_r)\,\kappa(h_s)\,\varsigma(h).
\]
For $m\in\mathcal B_{\mathrm{sq}}$ the two sides differ by at most $2\ell\tau(m)$.
\end{lemma}

\begin{proof}
By \eqref{eq:D-scales} a mark divides $m_r$. If $m\notin\mathcal B_{\mathrm{sq}}$ and $A\mid m$, $A\in\mathcal A^N$, then $(A,m/A)=1$,
$(m/A)_s=m_s$ and $\mu(m_r)=\mu(A)\mu((m/A)_r)$, so each term equals $\Lfl(m)\varsigma(m/A)$. If $t_i=\omega_i(m)\ge1$ for all $i$, there
are $\prod_it_i$ marks $A\mid m$, each with $\varsigma(m/A)=\prod_it_i^{-1}$; if some $t_i=0$, both sides vanish. On
$\mathcal B_{\mathrm{sq}}$, if $v_i$ of the $t_i$ band primes of band $i$ divide $m$ to a power at least $2$, the cofactor weights of
band $i$ add up to $(t_i-v_i)/t_i+v_i/(t_i+1)\le1$, so the right side is at most $\ell\tau(m)$ in absolute value, as is the left side
by \eqref{eq:D-envelope}.
\end{proof}

\begin{lemma}[Exceptional sets]\label{lem:D-except}
For every set $\mathcal B\subseteq\{1,\dots,N-1\}$,
$\displaystyle\sum_{k\in\mathcal B}\tau(k)\tau(N-k)\ll(|\mathcal B|N)^{1/2}L^{15/2}$.
\end{lemma}

\begin{proof}
Cauchy's inequality twice, and $\sum_{n\le N}\tau(n)^4\ll NL^{15}$ (\S\ref{ssec:classical}).
\end{proof}

With \eqref{eq:D-envelope}, Lemma~\ref{lem:D-except} replaces every bound for the size of the target $\Lfl(N-\cdot)$ that the proof
needs before Cauchy's inequality; $\max_{m\le N}\tau(m)=N^{o(1)}$ is used only against power savings. The cases are these.
\emph{Prime powers} on the prime side: there are $O(N^{1/2})$ of them below $N$, so they cost $N^{1/2+o(1)}$. \emph{The remainder}
$O(\|F\|_\infty Z)$ in Proposition~\ref{prop:vaughan}: it is $ZN^{o(1)}=N^{o(1)}$. \emph{Variables sharing a prime with $N$}: in the
Type~I and Type~II sums the variables are $Z$-rough, so such a prime $P$ exceeds $Z$; the products $n\le2x$ divisible by such a $P$
form a set of size $O(x\omega(N)/Z)$, each $n$ carries Vaughan coefficients of total size at most $L\tau(n)$, and
Lemma~\ref{lem:D-except} gives $xL^{O(1)}Z^{-1/2}$, using $N/x\ll L^{g'}$. \emph{Band squares}: the set
$\{k<N:\ N-k\in\mathcal B_{\mathrm{sq}}\}$ has size $O(N\sum_{p}p^{-2})=O(Ne^{-L_x^{1/10}})$, the sum over band primes, so the error
$2\ell\tau(N-k)$ of Lemma~\ref{lem:D-marks} costs $O(Ne^{-L_x^{1/10}/3})$. \emph{Endpoint layers and the Mellin truncation} in
\S\ref{ssec:D-typeII}: see there. \emph{The escape from $H$ and the end intervals}: Lemmas~\ref{lem:D-fibre} and~\ref{lem:D-tail}, which
are proved for $W_S$.

\subsection{Type~I}\label{ssec:D-typeI}

Fix a block $I$ and put $F_0(n)=\Lfl(N-n)\one_H(N-n)\one_I(n)$; it is a bounded function on $(x,2x]$, and we apply
Proposition~\ref{prop:vaughan} to it with $U=V=x^{1/5}$ and $Z=e^{L_x^{0.24}}$. By Remark~\ref{rem:typeI-forms}, both Type~I sums are
bounded, up to a factor $O(L_x)$, by sums of the form treated in the next proposition, uniformly in their upper endpoint; the
condition $n\in I$ only moves the endpoints.

\begin{proposition}\label{prop:D-typeI}
For every fixed $P$, uniformly in even $N$, the blocks, $x\le x'\le y'\le2x$ and coefficients $|\gamma'_q|\le L_x$,
\[
\sum_{\substack{q\le x^{2/5},\ q\text{ odd}\\ R_Z(q)=1}}\gamma'_q\sum_{x'<qk\le y'}R_Z(k)\,\Lfl(N-qk)\,\one_H(N-qk)\ll xL_x^{-P}.
\]
\end{proposition}

\begin{proof}
\emph{Reductions.} The terms with $(q,N)>1$ cost $xL^{O(1)}Z^{-1/2}$ (\S\ref{ssec:D-blocks}). For odd $k$, the Bonferroni
inequalities give $R_Z(k)=\sum\mu(r)+O(\sum1)$, the first sum over squarefree $r\mid k$ composed of primes in $(2,Z]$ with
$\omega(r)\le R_I$, the second over those with $\omega(r)=R_I+1$, where $R_I=\lceil C_I\log L_x\rceil$; so $r\le Z^{R_I+1}=x^{o(1)}$.
Write $k=rj$ with $j$ odd. Expand the whole indicator $\one_H(N-qk)=\prod_i(1-\one_{\omega_i(N-qk)=0})$: each factor is a signed sum over
squarefree divisors $D_i\ne1$ of $N-qk$ composed of primes of $\mathcal P_i^N$; truncate each at $\omega(D_i)\le R_B=\lceil
C_B\log L_x\rceil$ and telescope the product. This gives $\one_H(n)=\sum_{D\mid n}c_D+O(\sum_{D\mid n}c^{\mathrm{err}}_D)$, with $c^{\mathrm{err}}_D\ge0$, both supported
on squarefree products $D$ of band primes, $D\le x^{o(1)}$, total masses $x^{o(1)}$, and, by $\sum_{\omega(D_i)=t}1/D_i\le(V_i^N)^t/t!$,
\begin{equation}\label{eq:D-bands}
\sum_D\frac{|c_D|}D\le L_x^{Kg'+o(1)},\qquad \sum_D\frac{c^{\mathrm{err}}_D}D\le L_x^{Kg'-C_B\log(C_B/(eg'))+o(1)}.
\end{equation}
A compatible term has $(D,2qrN)=1$: band primes are odd, prime to $N$ and below $Z$ (so prime to $q$), and a prime of $D$ and $r$ would
divide both $qk$ and $N-qk$, hence $N$.

\emph{The common-factor calculation.} In the main terms insert
\[
\Lfl(N-qrj)=\sum_{b<S,\ b\mid N-qrj}w^\flat(b)\,\mu\bigl((N-qrj)/b\bigr).
\]
Here $b$ is odd and $(b,qD)=1$ by \eqref{eq:D-scales}, so $bD\mid N-qrj$; but $b$ may share primes with $r$ and with $N$. Put $c=(b,r)$ and
$r=cr_1$. The congruence is empty unless $c\mid N$. Then, $r$ being squarefree, $(b/c,2qr_1)=1$, and
$t:=(N-qrj)/(bD)$ satisfies $(b/c)Dt=N/c-qr_1j$; as $j$ runs over odd integers, $t$ runs over one class $t_0$ modulo $2qr_1$, and
\begin{equation}\label{eq:D-g}
g:=(N/c-qr_1,\,2qr_1)=(N,r_1),\qquad (g,2qr_1/g)=1,
\end{equation}
because $N/c$ is even, $q$ and $r_1$ are odd, $(q,N)=1$ and $(c,r_1)=1$. Write $t=gv$; then $Dg$ is squarefree, since $(D,N)=1$ and
$g\mid N$. For squarefree $v_0$ and $u\ge1$, $\mu(v_0u)=\mu(v_0)\sum_{e\mid u,\ e\mid v_0^\infty}\mu(u/e)$ (prime by prime, the sum is
$\mu(u)\one_{(u,v_0)=1}$). With $v_0=Dg$,
\[
\mu\bigl((N-qrj)/b\bigr)=\mu(Dg)\sum_{\substack{e\mid v\\ e\mid(Dg)^\infty}}\mu(v/e).
\]
Factor $e=e_De_g$ by its prime supports in $D$ and in $g$. For fixed $e$ the Möbius variable $u=v/e$ runs over a \emph{reduced} class
modulo
\begin{equation}\label{eq:D-modulus}
q'=\frac{2qr}{cg},\qquad\text{in an interval inside }[0,Y'),\qquad Y'=\frac{N-x}{bDge}:
\end{equation}
indeed $eu\equiv t_0/g\pmod{q'}$, $(t_0/g,q')=1$ by \eqref{eq:D-g}, and $e$ is a unit modulo $q'$. No coprimality of $b$ with $N$,
with $r$ or with $u$ has been imposed. The height $Y'$ is a common upper bound for the initial segments that express the reflected
interval, not the length of that interval.

\emph{Main terms.} Retain $De_D\le x^{1/20}$ and $ge_g\le x^{1/40}$. Since $N-x\ge x$ and $b<S=x^{o(1)}$,
\begin{equation}\label{eq:D-heights}
Y'\ge x^{37/40-o(1)},\qquad q'\le2qr\le x^{2/5+o(1)}<Y'^{1/2}(\log Y')^{-B}
\end{equation}
for every fixed $B$, eventually; the exponent margin is $37/80-2/5=1/16$. For fixed $(b,c,D,g,e)$, the modulus $q'=2q\cdot(r_1/g)$
determines $q$ (its $Z$-rough part) and $r_1/g$ (its $Z$-smooth part), hence $r=cg(r_1/g)$; so distinct pairs $(q,r)$ give distinct
moduli, with coefficients of size at most $L_x\ell|c_D|$. Each inner sum is at most $2E(Y';q')$, where
$E(Y';q')=\max_{(u_0,q')=1}\max_{z_0\le Y'}|\sum_{n\le z_0,\,n\equiv u_0\,(q')}\mu(n)|$, and Lemma~\ref{lem:BVmu-weighted} (with
$j=0$) gives $\sum_{q'}E(Y';q')\ll Y'(\log Y')^{-P'}$ for every $P'$. Now sum over $(b,c,D,g,e)$ with the weight $Y'\le N/(bDge)$.
For each $b$ there are at most $\tau(b)$ choices of $c$; the $g$ and $e_g$ sums give
\begin{equation}\label{eq:D-gsum}
\sum_{g\mid\mathrm{rad}N}\frac1g\prod_{p\mid g}\Bigl(1-\frac1p\Bigr)^{-1}=\prod_{p\mid N}\Bigl(1+\frac1{p-1}\Bigr)=r_N\ll\log\log N,
\end{equation}
without counting the divisors of $N$; the $D$ and $e_D$ sums give $L_x^{Kg'+o(1)}$ by \eqref{eq:D-bands}; and
$\sum_{b<S}\tau(b)/b\ll\ell^2$. With $N\le2xL^{g'}$ and $\log Y'\asymp L_x$, the main terms are
$\ll xL_x^{C_{\mathrm{loss}}+Kg'+g'+3a-P'}$ for a fixed $C_{\mathrm{loss}}$, which is $\ll xL_x^{-P}$ once $P'$ is chosen.

\emph{Tails.} If $ge_g>x^{1/40}$ then $e_g>x^{1/40-o(1)}$, as $g\le r=x^{o(1)}$; Lemma~\ref{lem:rankin} with $\sigma=1/2$ bounds the
reciprocal tail by $x^{-1/80+o(1)}\prod_{p\mid g}(1-p^{-1/2})^{-1}=x^{-1/80+o(1)}$, since $\omega(g)\le R_I+1$. The tail
$De_D>x^{1/20}$ is $x^{-1/40+o(1)}$ in the same way. Here bound each progression by its number of terms. The $u$-interval has length at
most $x/(bDge)$ and the modulus is $q'=2qr/(cg)$, so a progression has at most $xc/(2qrbDe)+1$ terms: $g$ cancels, and $c$ appears in
the numerator. Writing $r=cr_1$, $\sum_{r:\,c\mid r}c/r=\sum_{r_1}1/r_1\ll\log Z$, and $\sum_{q\le x^{2/5}}|\gamma'_q|/q\ll L_x^2$; for
each $r$ the $e$-tail is at most $x^{-1/80+o(1)}$, uniformly in $g=(N,r_1)$. With at most $\tau(b)$ choices of $c$, $\sum_{b<S}\ell\tau(b)/b\ll
\ell^3$ and \eqref{eq:D-bands}, the length terms of the tails total $x^{1-1/80+o(1)}$. For the terms $+1$, Lemma~\ref{lem:rankin} with
$\sigma=1/20$ gives $\#\{e\le3N:\ e\mid(Dg)^\infty\}\le(3N)^{1/20}\prod_{p\mid Dg}(1-p^{-1/20})^{-1}=x^{1/20+o(1)}$, and there are at
most $x^{2/5+o(1)}$ choices of $(q,r,b,c,D)$, so these terms total $x^{9/20+o(1)}$.

\emph{Truncation errors.} Use $|\Lfl(m)|\le\ell\sum_{b<S,\,b\mid m}1$. For the remainder of $R_Z$, the number of odd $k$ with
$x'<qk\le y'$, $r\mid k$ and $b\mid N-qk$ is at most $xc/(2qrb)+1$ with $c=(b,r)\mid N$, and zero otherwise. For a fixed $t>1$, Rankin's
device in $\omega(r)$ gives
\[
\sum_{\substack{\omega(r)=R_I+1\\ (b,r)\mid N}}\frac{(b,r)}r\le t^{-R_I-1}(1+t)^{\omega(b)}\exp\Bigl(t\sum_{p\le Z}\frac1p\Bigr)
\le t^{-R_I}\tau(b)^jL_x^{0.24t+o(1)}
\]
with a fixed $j$ such that $2^j\ge1+t$; and $\sum_{b<S}\ell\tau(b)^j/b\ll_j\ell^{2^j+1}$, by $\tau^j\le\tau_{2^j}$. As $t^{-R_I}\le
L_x^{-C_I\log t}$, these errors are $\ll xL_x^{-P}$ once $t$ is fixed and $C_I$ is chosen large; the terms $+1$ total $x^{2/5+o(1)}$.
For the remainder of $\one_H$, over the retained $r$ with $\omega(r)\le R_I$ we have $\sum_r(b,r)/r\le2^{\omega(b)}\prod_{2<p\le
Z}(1+1/p)$, against the mass $L_x^{Kg'-C_B\log(C_B/(eg'))+o(1)}$ of \eqref{eq:D-bands}; choosing $C_B$ large makes these errors
$\ll xL_x^{-P}$ too. Every $o(1)$ above is a function of $x$ alone, and $N$ enters only through $(q,N)$, the puncturing, $c\mid N$,
$g=(N,r_1)$ with \eqref{eq:D-gsum}, the class $u_0$ (covered by the maximum over reduced classes) and the height, with $N/x\le2L^{g'}$;
so the bound is uniform in even $N$. No smoothness of $\psi$ is used here.
\end{proof}

\subsection{Type~II}\label{ssec:D-typeII}

\begin{proposition}\label{prop:D-typeII}
Assume $\QRH(\theta)$ and Hypothesis $\RE(\Bwide,\theta)$. Uniformly in even $N$ and the blocks, the Type~II sum of
Proposition~\ref{prop:vaughan} satisfies $T_3(F_0)\ll xL_x^{-4}$.
\end{proposition}

\begin{proof}
Write $T_3(F_0)=\sum_{m>U,\,n>V}\mu(m)R_Z(m)\,c_V(n)R_Z(n)\,F_0(mn)$. Delete the terms with $(mn,N)>1$, at cost $xL^{O(1)}Z^{-1/2}$
(\S\ref{ssec:D-blocks}); then $m$ and $n$ are units modulo $N$.

\emph{Separation of variables.} Let $\phi_I$ be smooth with $0\le\phi_I\le1$, equal to $\one_{I/x}$ outside the
$L_x^{-B}$-neighbourhoods of the two endpoints of $I/x$, with $\phi_I^{(i)}\ll_iL_x^{iB}$. Replacing $\one_I(mn)$ by $\phi_I(mn/x)$
changes $T_3$ only on integers $mn$ in two intervals of length $O(xL_x^{-B})$, where the coefficients have total size at most
$L_x\tau(mn)$ and the target at most $\ell\tau(N-mn)$; by Lemma~\ref{lem:D-except} this costs $xL_x^{O(1)-B/2}$. On the support of
$\phi_I(mn/x)$, $mn\le(1-\delta)N+2xL_x^{-B}<N$. With $\Phi(v)=\int_{\mathbb R}\phi_I(e^u)e^{-ivu}\,du$, integration by parts once and
twice gives $|\Phi(v)|\ll\min(1,|v|^{-1},L_x^B|v|^{-2})$, so for $1/8\le t\le16$
\[
\phi_I(t)=\frac1{2\pi}\int_{|v|\le L_x^{2B}}\Phi(v)t^{iv}\,dv+O(L_x^{-B}),\qquad \int_{|v|\le L_x^{2B}}|\Phi(v)|\,dv\ll_B\log L_x.
\]
The truncation costs $L_x^{-B}$ times the full sum $\sum_{k<N}L_x\tau(k)\,\ell\tau(N-k)\ll NL^{O(1)}$ (Lemma~\ref{lem:D-except} with
$\mathcal B=\{1,\dots,N-1\}$). Split $m$ and $n$ into ranges $(M,2M]$ and $(\fN,2\fN]$ with $M,\fN\ge x^{1/5}/2$ and put $X=M\fN$.
On the $O(L_x)$ boxes that meet the support, $x/5<X<\min(3x,N)$ and $N/X<5N/x\le10L^{g'}\le L_x^{1/40}$ for large $N$, because
$g'\le1/(40K)<1/40$; so $(x,M,\fN)\in\mathcal R_{\mathrm{wide}}(N)$ (Definition~\ref{def:range}). The reflected target is set to zero
when $mn\ge N$; this changes nothing before the separation and keeps every argument positive after it. It remains to bound, uniformly
in $|v|\le L_x^{2B}$ and in the boxes,
\begin{gather*}
\mathcal T=\sum_{m,n}\alpha_m\beta_n\,\Lfl(N-mn)\one_H(N-mn)\one_{mn<N},\\
\alpha_m=\mu(m)R_Z(m)\one_{(m,N)=1}m^{iv},\qquad \beta_n=c_V(n)R_Z(n)\one_{(n,N)=1}n^{iv},
\end{gather*}
with $m\in(M,2M]$, $n\in(\fN,2\fN]$ and the conditions $m>U$, $n>V$ (which keep intervals). Then $\alpha\in\mathcal C^\mu_N(M;B)$ and,
as $0\le c_V(n)\le\log n\le2L_x$, $\beta/2\in\mathcal C_N(\fN)$ with $C=1$ (Definition~\ref{def:coeff}; Remark~\ref{rem:RE-use}(iii)).

\emph{Marks and Cauchy's inequality.} By Lemma~\ref{lem:D-marks}, at a cost $O(Ne^{-L_x^{1/10}/3})$, $\Lfl(N-mn)\one_H(N-mn)$ may be
replaced by $\sum_{A}\mu(A)v_S((N-mn)/A)$ over $A\in\mathcal A^N$ dividing $N-mn$. The marks are squarefree products of $K$ primes, so
$\mu(A)=(-1)^K$. With the partition of unity $\sum_{Y\in2^{\mathbb Z}}\eta(A/Y)=1$ of \S\ref{ssec:RE},
\[
\mathcal T=(-1)^K\sum_{Y}\sum_{h\ge1}v_S(h)S_Y(h)+O(Ne^{-L_x^{1/10}/3}),\qquad
S_Y(h)=\sum_{A\in\mathcal A^N}\eta(A/Y)\sum_{N-mn=Ah}\alpha_m\beta_n,
\]
which is the quantity $S_Y(h)$ of Definition~\ref{def:squares}. Only $O_K(L_x)$ values of $Y$ occur, and $S_Y(h)=0$ for $h>N/Y$. By
\eqref{eq:D-envelope}, $\varsigma\le1$ and the divisor moments, $\sum_{h\le N/Y}|v_S(h)|^2\ll(N/Y)\ell^2L^3$, so Cauchy's inequality
gives
\[
\Bigl|\sum_{h\ge1}v_S(h)S_Y(h)\Bigr|^2\ll\frac NY\,\ell^2L^3\sum_{h\ne0}|S_Y(h)|^2=\frac NY\,\ell^2L^3\Bigl(\prod_iV_i^N\Bigr)^2\Qsgn .
\]
The range of $h$ is $h\ll N/Y$, not $X/Y$, and the factor $(\prod_iV_i^N)^2$ is needed because $S_Y$ is not normalised.

\emph{Hypothesis RE.} By Remark~\ref{rem:RE-use}(i) and~(iii), Hypothesis $\RE(\Bwide,\theta)$ at $(D_*,1)$ (precision $D_*$, coefficient exponent $C=1$), the datum
(D1)--(D2) and our $B$, together with $\QRH(\theta)$, gives $\Qsgn\le8C_0\,XY\,L_x^{-D_*}$ for $x\ge x_0$. Hence each $Y$ contributes
$\ll(NX)^{1/2}\ell L^{3/2}(\prod_iV_i^N)L_x^{-D_*/2}$. Summing over the $O_K(L_x)$ values of $Y$ and the $O(L_x)$ boxes, integrating
over $v$ with mass $O_B(\log L_x)$, and using $X<3x$, $(N/X)^{1/2}\ll L^{g'/2}$ (charged once) and $\prod_iV_i^N=L_x^{o(1)}$, we get
\[
T_3(F_0)\ll xL_x^{2+g'/2+o(1)}\cdot L^{a+3/2}\cdot L_x^{-D_*/2}+xL_x^{O(1)-B/2}\ll xL_x^{-4},
\]
since $D_*>18$, $a<1/5$ and $g'<1/40$, and $B$ is chosen large. The flat weight costs exactly the extra factor $\ell L^{3/2}=L^{a+3/2}$.
\end{proof}

\subsection{Proof of Theorem~D and Corollary~D.1}\label{ssec:D-proof}

\emph{The escape.} On a block, $0\le1-\one_H(m)\le\sum_{i=1}^K\one_{\omega_i(m)=0}$, so
$\sum_{p\in I}\log p\,|\Lfl(N-p)|(1-\one_H(N-p))\le\sum_i\sum_{p\in I}\log p\,W_S(N-p)\one_{\omega_i(N-p)=0}$. On the fibre $N-p=sm$ a
missing band means that no prime of $\mathcal P_i^N$ divides $m$. These primes lie in $[S,z)$ by \eqref{eq:D-scales} and do not divide
$N$, so Lemma~\ref{lem:D-fibre} with $\mathcal Q=\mathcal P_i^N$, Lemma~\ref{lem:D-tail} and
$\prod_{p\in\mathcal P_i^N}(1-1/(p-1))=\exp(-V_i^N+O(e^{-cL_x^{a_1}}))\asymp L_x^{-g'}$ bound the escape on the block by
\begin{equation}\label{eq:D-escape}
\ll_\psi KxL^{-g'}\mathfrak S^\circ(N)\log(2+\ell)+O(NL^{-P})\ll KxL^{-g'}(\log L)^2+O(NL^{-P}).
\end{equation}
This is an upper bound with a fixed constant. The puncturing matters here: for a band prime dividing $N$ the two forbidden classes
would coincide.

\emph{The flat bound.} On a block, the hit part $\sum_{p\in I}\log p\,\Lfl(N-p)\one_H(N-p)$ differs from $\sum_{x<n\le2x}\Lambda(n)F_0(n)$
by the prime powers, $O(N^{1/2+o(1)})$, and Proposition~\ref{prop:vaughan} writes the latter as $T_1(F_0)-T_2(F_0)+T_3(F_0)+N^{o(1)}$.
Propositions~\ref{prop:D-typeI} and~\ref{prop:D-typeII} give $O(xL_x^{-4})$. Summing this and \eqref{eq:D-escape} over the blocks with
$\sum_Ix\le N$, the $O(\log L)$ errors $O(NL^{-P})$ with $P>g'+3$, the end intervals \eqref{eq:D-ends}, the primes $p\mid N$ (cost
$N^{o(1)}$) and the exceptional sets of \S\ref{ssec:D-blocks}, we obtain
\[
\Bigl|\sum_{p<N}\log p\;\Lfl(N-p)\Bigr|\ll_{\theta,K,(a_i),g',a,\psi}KNL^{-g'}(\log L)^2,
\]
which is \eqref{eq:Dflat}.

\emph{The reduction.} In \eqref{eq:D-split}, $T^\flat$ has $\Lambda(n)$ on the prime side; the $O(N^{1/2}L)$ proper prime powers $n<N$
contribute $O(N^{1/2+o(1)})$ by \eqref{eq:D-envelope}, so $T^\flat=\sum_{p<N}\log p\,\Lfl(N-p)+O(N^{1/2+o(1)})=o(N)$ by
\eqref{eq:Dflat}. With Proposition~\ref{prop:D-typeIhalf} this proves \eqref{eq:Dmain}. Under $(I'_a)$ the error term is
$L\cdot C_HNL^{-1-\varepsilon}=C_HNL^{-\varepsilon}$, which proves Corollary~D.1. All $o(N)$ terms are uniform over even $N$ with the
parameters fixed in the stated order. The thresholds are ineffective, if only because the constants of Hypothesis~RE need not be
effective. For Theorem~D(ii), the exponents chosen after $a$ satisfy (D2) and $a<a_1$, which is all the proof uses. \qed

\subsection{What \texorpdfstring{$(I'_a)$}{(I'\_a)} asks for}\label{ssec:D-hyp}

Hypothesis $(I'_a)$ bounds the counts of the single primes $N-dk$ in progressions, averaged absolutely over $d<Q_a$, against an
explicit model, with all endpoints. It contains no product of two prime indicators. In Theorem~D the parity-sensitive input is the
flat bound \eqref{eq:Dflat}, which comes from Hypothesis RE, not from $(I'_a)$. Table~\ref{tab:D-compare} sets this beside three
classical frames.

\begin{table}[ht]
\small
\caption{Distribution level and parity-sensitive input. $R(\nu)$ is the level-of-distribution hypothesis of \cite[p.~1663]{Ford05}
at level $x^\nu$ with every logarithmic saving.}\label{tab:D-compare}
\begin{tabular}{@{}p{3.6cm}p{11.0cm}@{}}
\toprule
Result & Level, and where parity-sensitive information enters\\
\midrule
Bombieri's asymptotic sieve \cite{Bombieri76}, as stated in \cite[p.~1664]{Ford05} & In the dimension-one setting, $R(\nu)$ for all
  $\nu<1$, together with mild growth conditions on $A$ and regularity conditions on $g$, gives
  $\sum_{n\le x}a_n\Lambda_k(n)\sim kHA(x)(\log x)^{k-1}$ for $k\ge2$; the functions $\Lambda_k$, $k\ge2$, weight the two parities
  equally. By Selberg's example (Remark~\ref{rem:D-selberg}) no prime asymptotic follows.\\
Ford \cite[Theorem~1]{Ford05} & For each fixed $\nu\in(0,1)$ there is a sequence satisfying $R(\nu)$ (with $A(x)=x$, $g(d)=1/d$) for
  which these asymptotic formulas fail for every $k\ge1$.\\
Friedlander--Iwaniec \cite[Theorem~1]{FI98} & Type~I information at a level $x^{2/3}<D<x$ and their bilinear condition for the M\"obius
  function, under density, regularity and squarefree-support hypotheses, give the prime sum with relative error
  $O(\log\delta/\log\Delta)$; parity enters through the bilinear condition.\\
Theorem~D & Type~I information at the level $Q_a=Ne^{-L^a/2}=N^{1-o(1)}$ with one saving $L^{-1-\varepsilon}$ against the model
  \eqref{eq:D-model}, i.e.\ $(I'_a)$; parity enters through \eqref{eq:Dflat}, from Hypothesis RE.\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Selberg's example]\label{rem:D-selberg}
For general sequences, information on progressions alone does not detect primes at this level either. Let $a_n=1+\lambda(n)$,
with $\lambda$ Liouville's
function. Then $a_n\ge0$ and $a_p=0$ for every prime $p$. Since $\lambda$ is completely multiplicative,
$A_d(t):=\sum_{n\le t,\,d\mid n}a_n=\lfloor t/d\rfloor+\lambda(d)\sum_{m\le t/d}\lambda(m)$. From $\lambda(n)=\sum_{u^2v=n}\mu(v)$,
the bound $\sum_{m\le y}\mu(m)\ll_By(\log y)^{-B}$, and a split at $u=y^{1/4}$, one gets
$\max_{y\le Y}|\sum_{m\le y}\lambda(m)|\ll_BY^{1/2}+Y(\log Y)^{-B}$. Since $x/d>x/Q$ for $d<Q$, for fixed $a>0$ and
$Q=xe^{-(\log x)^a/2}$ this gives
\[
\sum_{d<Q}\max_{t\le x}\Bigl|A_d(t)-\frac td\Bigr|\ll_Bx\log x\,(\log(x/Q))^{-B}+Q\ll_Px(\log x)^{-P}
\]
for every $P$, taking $B\ge(P+1)/a$. This is Selberg's example \cite{Selberg}, \cite[p.~1045]{FI98}, \cite[\S1]{Ford05}, at the level of
$(I'_a)$; only the level differs from the classical statement. The example has the density $1/d$ rather than the model \eqref{eq:D-model}.
A presieved form of the example removes this mismatch: for each even $N$, with $W_a=\exp(L^{a/8})$,
$V_a=\prod_{p\le W_a}(1-1/p)$ and $P^-(1)=\infty$, the row $a^\ast_n=V_a^{-1}\one_{P^-(n)>W_a}(1+\lambda(N-n))$, $1\le n<N$, is
nonnegative and vanishes whenever $N-n$ is prime, and with $a^\ast_n$ in place of $\Lambda(n)$ in $\Psi(y;d,N)$ it satisfies
$(I'_a)$ against the model \eqref{eq:D-model}, indeed with the bound $\ll_{a,P}NL^{-P}$ for every fixed $P$, while
$\sum_{n<N}a^\ast_n\Lambda(N-n)=O(N^{1/2}L^{a/8})$. In outline: for $(d,N)=1$ the $n\le\min(y,N-1)$ with $n\equiv N\pmod d$ are
the $n=N-kd$ with $k$ in an interval $J_y\subset[1,N/d)$ containing $\min(y,N-1)/d+O(1)$ integers, and
$\lambda(N-n)=\lambda(d)\lambda(k)$. Modulo each prime $p\le W_a$, the condition $P^-(N-kd)>W_a$ excludes one class of $k$ if
$p\nmid d$ and none if $p\mid d$. So the fundamental lemma of sieve theory \cite[Theorem~19.1]{Ko}, with weights $\rho^\pm$ for the
primes $p\le W_a$, $p\nmid d$, of level $e^{L^{a/4}}=W_a^{L^{a/8}}$, gives
$V_a^{-1}\sum_{k\in J_y}\one_{P^-(N-kd)>W_a}=(1+O(Le^{-L^{a/8}}))\min(y,N-1)/\varphi(d)+O(Le^{L^{a/4}})$, the primes $p\mid d$
with $p\le W_a$ supplying $d/\varphi(d)$ up to a factor $1+O(L/W_a)$. In the part with $\lambda(k)$, replacing
$\one_{P^-(N-kd)>W_a}$ by $(1\ast\rho^+)(N-kd)$ costs at most $\sum_{k\in J_y}(1\ast(\rho^+-\rho^-))(N-kd)$, bounded in the same way.
For a modulus $q$ of $\rho^+$ put $g=(q,N)$: as $q$ is squarefree and coprime to $d$, $q\mid N-kd$ means $k=gk'$ with $k'$ in one
reduced class modulo $q/g$, and $\lambda(k)=\lambda(g)\lambda(k')$. As above, $\lambda(m)=\sum_{u^2v=m}\mu(v)$,
Lemma~\ref{lem:BVmu} at the heights $t/u^2$ with $u\le t^{1/10}$, and the trivial bound for larger $u$ give, for every $P'>0$,
\[
\sum_{q\le t^{1/10}}\ \max_{(c,q)=1}\ \max_{t'\le t}\ \Bigl|\sum_{\substack{m\le t'\\ m\equiv c\ (\mathrm{mod}\ q)}}\lambda(m)\Bigr|\ll_{P'}t(\log t)^{-P'}.
\]
Applied at $t=N/(dg)$ to the moduli $q/g\le e^{L^{a/4}}\le t^{1/10}$, with $\log t\ge L^a/4$ and $\sum_{g\mid N}\mu^2(g)/g\ll\log L$,
this gives $\ll_{P'}(N/d)L^{1+a/8-aP'}$ for what remains, the factor $V_a^{-1}\ll L^{a/8}$ included. Summing over $d<Q_a$ with $P'$
large, where $Q_ae^{L^{a/4}}=Ne^{-L^a/2+L^{a/4}}$, and passing from $\min(y,N-1)/\varphi(d)$ to $M_N(y;d)$ as at the end of the
\emph{Known limitations} below proves the bound, uniformly in $y$; its constants, as proved here, are ineffective (Siegel's theorem,
through Lemma~\ref{lem:BVmu}).
In $\sum_{n<N}a^\ast_n\Lambda(N-n)$ only the $N-n=p^{2j}$ remain, since $\lambda(p^j)=(-1)^j$, and
$a^\ast_n\le2V_a^{-1}$. So $(I'_a)$, read as information about a nonnegative row in place of $\Lambda$, does not imply the
asymptotic for $G(N)$ read in the same way, and in Theorem~D the parity-sensitive input is \eqref{eq:Dflat}.
\end{remark}

\emph{Related reductions.} Huang and Li, continuing work of Pan (see \cite{HL}), fix $A>0$ and $0<\theta_{\mathrm{HL}}<1$, and assume the
Elliott--Halberstam conjecture for the primes at level $N^{\theta_{\mathrm{HL}}}(\log N)^{2A+8}$ together with its variant twisted by the M\"obius
function, for $\Lambda(n)\mu(N-n)$, at level $N^{1-\theta_{\mathrm{HL}}}$. They obtain
$G(N)\ge\mathfrak S(N)\bigl(1-\prod_{p\nmid N,\,p>2}(1-\frac1{p(p-1)})\bigr)N+O(N(\log N)^{-A})$ for every even $N$, and they note that
under these hypotheses $G(N)\sim\mathfrak S(N)N$ is equivalent to $\sum_{n<N}\Lambda(n)\mu(N-n)=o(N)$ \cite[Theorem~1]{HL}; they remark
that the proof needs their hypotheses only for the residue class $n\equiv N\pmod q$ (the remark after \cite[Corollary~1]{HL}). For a
fixed nonzero even $h$, Murty and Vatwani prove the analogous lower bound for $\sum_{n\le x}\Lambda(n)\Lambda(n+h)$ under the analogous
hypotheses for the shift $h$ \cite[Theorem~1.1]{MV}. In Theorem~D the split is \eqref{eq:D-split}. Its Type~I half
needs the primes in the class $N$ to moduli up to $Q_a=N^{1-o(1)}$, with the single saving $L^{-1-\varepsilon}$, against the exact
model \eqref{eq:D-model}. Its other half is the smoothed reflected sum \eqref{eq:Dflat}, built from Möbius sums of the quotients
$(N-p)/b$ with $b<S=e^{L^a}$; Theorem~D derives it from Hypothesis RE instead of assuming it. We found no earlier statement of this
form.

\emph{Known limitations.} Here $b_0$ and $b_\pm$ denote residues, and for $(q,b_0)=1$ we write, as in \cite[(1.1)]{FGHM},
\[
\sum_{\substack{p\le x\\ p\equiv b_0\ (\mathrm{mod}\ q)}}\log p=\frac x{\varphi(q)}\bigl(1+\Delta(x;q,b_0)\bigr).
\]
Friedlander and Granville showed that for every fixed $B>0$ there are arbitrarily large $b_0$ and $x$ with
\[
\sum_{\substack{q<x(\log x)^{-B}\\ (q,b_0)=1}}\Bigl|\sum_{\substack{n\le x\\ n\equiv b_0\ (\mathrm{mod}\ q)}}\Lambda(n)-\frac x{\varphi(q)}\Bigr|\gg_Bx
\]
\cite{FG89}; see also \cite[p.~32]{FGHM}.
Friedlander, Granville, Hildebrand and Maier showed that for $\varepsilon,A>0$ and $x>x_0(\varepsilon,A)$ there is an integer $b_0$
such that $\sum_{q<Q,\,(q,b_0)=1}\frac x{\varphi(q)}|\Delta(x;q,b_0)|>x(\log x)^{-A}$ for all
$Q\ge x\exp(-(1-\varepsilon)A(\log_2x)^2/\log_3x)$ \cite[Corollary~2.2]{FGHM}, where $\log_k$ is the $k$-fold iterated logarithm; the integers produced by their proof grow with $x$
\cite[p.~32]{FGHM}. Hypothesis $(I'_a)$ is not contradicted by these results, which reach only the levels $x(\log x)^{-B}$ and
$x\exp(-(1-\varepsilon)A(\log_2x)^2/\log_3x)$, for residues constructed together with $x$. Hypothesis $(I'_a)$ concerns the residue
class $N$ itself at the lower level $N\exp(-(\log N)^a/2)$, where every progression has more than $\exp((\log N)^a/2)$ terms, against
the exact local model \eqref{eq:D-model}. The level $Q=x\exp(-(\log x)^a/2)$ lies in the range $x\exp(-c\sqrt{\log x})<Q\le
x(\log x)^{-1-\varepsilon}$ of \cite[Theorem~A3]{FGHM}; there $\log(x/Q)=(\log x)^a/2$, the exponent $\delta_3(x,x/Q)$ of that theorem
is $a+o(1)$, and the lower bound it gives for $x\,|\sum_{q\sim Q_\pm,\,(q,b_\pm)=1}\Delta(x;q,b_\pm)/\varphi(q)|$ is
$x\exp(-(1+\varepsilon)(a/2+o(1))(\log x)^a)/\log_2x$, smaller than $x(\log x)^{-B}$ for every fixed $B$. We know of no result that
contradicts $(I'_a)$.
Hypothesis~$(I'_a)$ would follow from the Hypothesis of \cite[p.~33, (2.17)--(2.18)]{FGHM}: for each fixed $\eta>0$, $|\Delta(x;q,b_0)|\ll_\eta(x/q)^{-(1-\eta)\delta}$ with $\delta=\min\bigl(\tfrac12,\log(\log(x/q)/\log\log x)/\log\log x\bigr)$, for all $q\ge q_0(\eta)$, $(b_0,q)=1$ and $x\ge q(\log q)^{1+\eta}$, read with the implied constant depending only on $\eta$. Indeed, for $d<Ne^{-L^a/2}$ and $de^{L^a/4}<y\le N$ one has $\delta\ge a/2$ at $(x,q)=(y,d)$ once $N$ is large, so with $\eta=\tfrac12$ these $y$ contribute $O(NL\exp(-aL^a/16))$ to $\Eprime(Ne^{-L^a/2})$, while the remaining $y$, the prime powers, the finitely many $d<q_0(\tfrac12)$ and the passage from $y/\varphi(d)$ to $M_N(y;d)$ contribute $O_B(NL^{-B})$ for every fixed $B$, the last by $\bigl|\#\{k\le v:(k,N)=1\}-v\varphi(N)/N\bigr|\le2v^{1-\sigma/2}\mathcal H_N+v^{1/2}$ (Rankin's trick, with $\sigma$ and $\mathcal H_N$ as in the proof of Lemma~\ref{lem:D-partial}).

%% file: appA_contracts.tex
\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\RE}{\mathrm{RE}}
\providecommand{\one}{\mathbf 1}
\providecommand{\fN}{\mathfrak N}
\providecommand{\contract}[1]{\par\noindent\textbf{#1}\enspace}
\providecommand{\usedin}{\textit{Used in}~}

\section{Source contracts}\label{app:contracts}

{\small
This appendix lists, for each preprint on which a proof in this paper rests, the numbered statements used, with their quantifiers,
the version read, and the place where the paper uses them. Hypotheses are restated, not extended; where a proof goes beyond a
statement's printed hypotheses, the entry names the place where the extension is proved. No fixed-shift theorem of these papers is
used at the shift $-N$. Within an entry the notation ($x$, $L=\log x$, bands, lists, constants) is the source's, except that a scale
which a source calls $N$ is written $H$. Pages are those of the PDF files unless a printed page is named.

\subsection{Versions}\label{ssec:contracts-versions}

We read \cite{QRH} in its version of 30 September 2026 (199~pp.), \cite{PD} and \cite{WDG} in their versions of 24 September
2026 (74 and 68~pp.), and \cite{Walsh}, \cite{HLWW} and \cite{LWW} in version~1 on arXiv (arXiv:2610.40439v1, 2611.12756v1 and
2610.20242v1; 44, 31 and 52~pp.). Version~2 of \cite{Walsh} (12 November 2026) keeps the numbering of its theorems, lemmas and
equations; the page numbers below are those of version~1. Version~2 of \cite{LWW} (19 November 2026, 75~pp.) is revised: most
equations from (2.18) on are renumbered, and some results that keep their numbers, such as Propositions~4.2 and~5.3, are restated.
Proposition~2.1 and (3.1), which we use as stated, are the same in both versions. All numbers, pages and quotations of \cite{LWW} in
this paper are those of version~1.
The three OpenAI preprints carry no version numbers; the files read have the SHA-256 digests
\begin{center}\footnotesize\ttfamily
\begin{tabular}{@{}l@{\ \ }l@{}}
[QRH] & 8fe93046f8cf5ef1ba5969c89addc02d76311adc4ee907509ff9cd96f7ec99e7\\
{}[PD] & 4b54d35506a1928022ac21e6d270d30f6533423ddc5990975270a1e39a87bce7\\
{}[WDG] & 351692885d112277e969901e75fe56eeee0d263d5d5847d0b980fe2c8c7744c0
\end{tabular}
\end{center}

\subsection{The inputs of Theorem~A}\label{ssec:contracts-A}

\contract{\cite[Theorem~1.1, p.~4]{QRH}.} ``Every finite-order Hecke $L$-function over $F=\mathbb Q(\sqrt{-3})$ has no zero in
$\Re s>7/8$. The same holds for every Dirichlet $L$-function, including $\zeta(s)$. A pole at $s=1$ for a principal character is
allowed.'' Only the second and third sentences are used, as $\QRH(7/8)$ of Definition~\ref{def:qrh}. \usedin \S\ref{ssec:A-arith}, and
through it in the major terms of \S\S\ref{ssec:A-G1}, \ref{ssec:A-G2} and~\ref{ssec:A-odd}. The result announced in \cite{Alpoge}
(\S\ref{ssec:qrh}) would also give $\QRH(1/2)$, hence $\QRH(7/8)$; no step of this paper uses that announcement.

\par\smallskip\noindent\emph{From \cite{PD}.} Here $W=\exp(L^{0.24})$, $V(W)=\prod_{p\le W}(1-1/p)$, and an integer is rough if it has no
prime factor $\le W$.

\contract{Lemma~2.1, p.~6.} The prime number theorem holds with an error smaller than every fixed negative power of the logarithm;
$\sum_{p\le y}1/p=\log\log y+c_M+o(1)$ and $\prod_{p\le y}(1-1/p)\sim e^{-\gamma_E}/\log y$; and for fixed $A,C>0$, uniformly for
$r\le(\log y)^C$ and $(a,r)=1$, $\#\{p\le y:p\equiv a\ (\mathrm{mod}\ r)\}=\operatorname{Li}(y)/\varphi(r)+O_{A,C}(y/(\log y)^A)$. The
constants need not be effective. \usedin \S\ref{ssec:A-model}, only for the classical estimates it states (Mertens' theorem gives the band
masses there).

\contract{Lemmas~2.2--2.5, pp.~6--8.} Divisor moments and Dirichlet mean squares; a long prime polynomial; logarithmic phases on
progressions; rough integers in long intervals. They enter Theorem~A only through the proofs in \cite{PD} of the statements below,
and each concerns moduli at most a fixed power of $L$.

\contract{Lemma~2.6, p.~9 $=$ \cite[Lemma~2.9]{WDG}, pp.~8--9 (block sieve).} Let finitely many objects carry nonnegative weights, with a
bad condition at each designated prime $p\le z$, and suppose that the weight on which the conditions at all primes dividing a squarefree
$d$ hold is $Xg(d)+r(d)$, where $X\ge0$, $g$ is multiplicative, $0\le g(p)\le1-\eta_0$ and $\sum_{w<p\le w^2}g(p)\le C_0$ $(w>1)$.
Then for every sufficiently large even $h$ the weight avoiding all designated conditions is
$X\prod_{p\le z}(1-g(p))(1+O(e^{-h}))+O\bigl(\sum_{d\le z^{4h+2},\ d\ \mathrm{squarefree}}|r(d)|\bigr)$, over designated primes only,
with constants depending only on $\eta_0,C_0$ and uniform in $h$. \usedin \S\ref{ssec:A-envelopes}, with $g(p)=1/p$ for $y<p\le z$, $p\nmid N$.

\contract{Theorem~3.1, p.~10 (not applied).} The one-sided marked Type~II estimate at $mn-1$, for the bands
$\mathcal P_i=\{p:\exp(L^{a_i})\le p\le\exp(2L^{a_i})\}$, $0.1<a_1<\dots<a_K<0.2$ (3.2), with $K$ large in terms of the fixed
parameters and not of the $a_i$. \S\ref{ssec:A-G1} transports its proof (the next entry) to $N-mn$, on the bands
$\{p\in\mathcal P_i:p\nmid N\}$, and checks that \cite[\S\S3--4]{PD} use the bands only through properties that these subsets inherit:
disjointness, the window $[\exp(L^{a_i}),\exp(2L^{a_i})]$, two-sided bounds on the masses $V_i$, and identities valid for any finite set
of primes.

\contract{Lemmas~3.2--3.4, Proposition~4.1 and (3.12)--(4.64), pp.~11--33 (the part of the proof of Theorem~3.1 in \S\S3--4).} Here
$J=\lfloor L^{0.01}\rfloor$, $R=\lceil L^{0.5}/2\rceil$ (3.12), $U=d_0YH_m$ and $V=H_n$ (3.13). Lemma~3.2:
for any fixed lists, the set of $r\in\mathbb R/\mathbb Z$ failing goodness has measure at most $\exp(-cL^{0.1})$, for some $c>0$
and all large $x$.
Lemma~3.3 (pp.~15--17): there is $c_\delta>0$ such that for squarefree $S\le\exp(C_KL^{0.98})$, $g_0\in\mathrm{SL}_2(\mathbb Z/S\mathbb Z)$ and
intervals $I_1\subset[1,16]$, $I_2\subset[1,2]$, $I_3\subset[0,1]$, the number of primitive roots $(u,v)$ with $u/U\in I_1$, $v/V\in I_2$,
$r=c/u\in I_3$ and $g\equiv g_0\ (\mathrm{mod}\ S)$, where $g=\bigl(\begin{smallmatrix}u&c\\v&d\end{smallmatrix}\bigr)$, $ud-vc=1$,
$0\le c<u$ (3.22), is $UV|I_1||I_2||I_3|/(\zeta(2)|\mathrm{SL}_2(\mathbb Z/S\mathbb Z)|)+O(UVx^{-c_\delta})$, uniformly in the intervals
and in $g_0$; its proof gives (3.24), $|K_m(h,k)|\ll m^{3/4+o(1)}(h,k,m)^{1/4}$.
Lemma~3.4 (pp.~17--18): in the normalized path expansion one may replace the root average by
$\zeta(2)^{-1}\,d(u/U)\,d(v/V)\,dr$ on $[1,16]\times[1,2]\times[0,1]$ and by independent uniform lines in $\mathbb P^1(\mathbb F_p)$ at the
band primes, retaining all box and good-state conditions, with error $O_A(L^{-2AR})$ for every fixed $A$; likewise, with polynomial
logarithmic coefficient bounds, for one edge and for failure of either endpoint's goodness.
Proposition~4.1 (p.~19): for every fixed $E_0>0$ one can choose $A_0$ and then $K$, in terms of $E_0$, $q$ and the fixed parameters of Theorem~3.1
and not of the $a_i$, so that $(UV)^{-1}\sum_{P\in\Omega\ \mathrm{primitive}}\langle u_P,(AA^*)^Ru_P\rangle\le L^{-2RE_0}$; consequently
$|Q_Y-Q_Y^{\mathrm{maj}}|\ll_AXYL^{-A}$ for every fixed $A$.
\usedin \S\ref{ssec:A-G1}: the root count for $N-mn$ at every fixed $\delta$ rests on (3.24) and the counting scheme (3.25)--(3.29); the
determinant comparison transports (3.12)--(4.64) to lattices of index $N$; and \S\ref{ssec:A-odd} does the same for odd $N$.

\par\smallskip\noindent\emph{From \cite{WDG}.}

\contract{Definitions~3.1--3.3, pp.~10--12.} Small and big prime groups in $\exp([L^a,L^b])$ and $\exp([L^c,L^d])$, $0<a<b<c<d<0.47$,
with $c_0\log L\le|S|,|B|\le C_0\log L$ and $v_-\le V_g\le v_+$; $M=J+\ell$, $|C_g|\le m$, $C_g$ empty on small groups; laws
$\mu_g(p)=1/(V_gp)$ and vertex weight $\prod_gV_g^{-M}$; shifts $n'=n+kD$ with $0<|k|\le L^{C_2}$; coefficient mass $\le L^{C_1}$. Only the
displacement restriction is changed, in \S\ref{ssec:A-G2}.

\contract{Lemma~3.4 and Theorem~3.5, p.~12.} Absolute row and column sums are at most $L^{C_{\mathrm{abs}}}$ with $C_{\mathrm{abs}}$
independent of $J$. For every fixed $E>0$ there is $E_{\mathrm{id}}$, depending only on $E$ and the data of \cite[Theorem~3.1]{WDG}, such
that if $\sup_\Theta\|T(\Theta)\|\le L^{-E_{\mathrm{id}}}$, then for every sufficiently large fixed $J$, with $R=\lceil L^{0.52}\rceil$,
every fixed $\gamma>0$ and $I=[X,2X)$, $x^\gamma\le X\le x^{1/\gamma}$:
$|I\cap\mathbb Z|^{-1}\sum_{n\in I}\langle u_n,(AA^*)^Ru_n\rangle\le L^{-2RE}$ for large $x$. Theorem~3.5 is printed for
$|k|\le L^{C_2}$; \S\ref{ssec:A-G2} proves its extension to displacements of size $N$, re-checking each use of the displacement.

\contract{Lemmas~3.6--3.10, pp.~13--23.} Compatible paths have root average equal to the independent residue expectation
times $1+O(\exp(-An_e\log L))$, incompatible ones $0$ (3.6); the exact memory identity, whose compatibility uses $p\nmid k$ (3.7); memory
row and column bounds $L^{C_a}$, $C_a$ independent of $J$, with truncation at $\lceil L^2\rceil$ costing $\exp(-\Omega(L^2))$ (3.8);
the dirty norm $\le2L^{C_a}(B/\mathcal D)^{1/2}$, using that $k$ is invertible modulo $p$ (3.9); and the clean norm
$\le2L^{-E_{\mathrm{id}}+C_s}$, $C_s$ independent of $m,C_1,J$, with the order of choices (3.37) (3.10). \usedin \S\ref{ssec:A-G2}
(large-displacement root moment), where $p\nmid k$ comes from $p\nmid N$. Corollary~3.11 (p.~26) is not used; \S\ref{ssec:A-G2}
replaces its blocks of size $\max|kD|$ by progression blocks.

\contract{Theorem~4.1, p.~27.} For fixed $E_{\mathrm{id}}>0$ and $C_4\ge0$ there are fixed $m$, $J_0$, $C_1$, depending only on these,
$\ell$ and the group bounds, such that for every fixed $J\ge J_0$ there is a family consisting of the raw pattern ($C_g=\emptyset$ for
all $g$, $K_0=1$) and signed comparison patterns with $C_g=\emptyset$ $(g\in S)$, $|C_g|\le m$ $(g\in B)$ and
$\sum_\nu\sup|K_\nu|\le L^{C_1}$, for which the symmetrized ideal operator satisfies
$\sup_{\Theta\in\mathbb R,\ |\zeta|\le L^{C_4}}\|T(\Theta)\|_{2\to2}\le L^{-E_{\mathrm{id}}}$ for large $x$; the defining parameters do not
depend on $J$. \usedin \S\ref{ssec:A-G2}, for the original interval banks; the banks with the primes dividing $N$ deleted are
treated there as a perturbation.

\par\smallskip\noindent\emph{From \cite{Walsh}.} Its Theorem~1.1 (fixed $h$) is not used.

\contract{Lemmas~2.1--2.3, pp.~8--9.} Lemma~2.1: for $n\asymp x$ and $1\le A\le\exp(\sqrt L)$,
$M_{j,S}(n/A)/V=V^{j-1}L^{j-1}(1+O_j(L^{-1/2}))/(j-1)!$. Lemma~2.2: for fixed $a,r,c$ and $0<\rho<C$, uniformly for $x^\rho\le T\le x^C$,
with $\theta=L^{-2/5}$: $\sum_{n\le cT}d_a(n)^rn_S^{r\theta}\ll TL^{a^r-1}$ and $\sum_{n\le cT}d_a(n)^r\one_{n_S>E}\ll
TL^{a^r-1}e^{-rL^{1/10}}$. Lemma~2.3: for fixed $M,r$ and $H=x^{1+o(1)}$, $\sum_{n\asymp H}\sum_{\mathbf p\in\mathcal L_M(n)}w_M
(|\alpha_{\mathcal P}(n)|^r+|\beta_{\mathcal P}(n)|^r)\ll HL^{C_r}$, $w_M=\prod_gV_g^{-M}$, with $C_r$ and the constant independent of $M$,
of the active family and of the lists (the threshold may depend on $M$), for active sets that are unions of the banks of (2.1), p.~6.
\usedin \S\ref{ssec:A-model} (moment bounds and deletions) and \S\ref{ssec:A-G2}. For banks with the primes dividing $N$ deleted,
Lemma~2.3 is used through its proof (p.~9), which needs only three facts that such subsets inherit; Lemma~\ref{lem:A-lists} in
\S\ref{ssec:A-G2} proves this.

\contract{Lemma~5.1, p.~20 (not applied).} Smooth twisted prime sums $P^{-1}\sum_p\chi(p)w(p/P)p^{it}$ for $P\ge\exp(L^a)$,
$q\le L^B$, $|t|\le x^C$, with main term for principal $\chi$ and error $O(P^{-1/16}L^D)$. \S\ref{ssec:A-arith} re-proves this for
moduli up to a power of $N$ under $\QRH(7/8)$.

\contract{Lemma~5.2, p.~21.} Fix $C>0$, integers $j,K\ge1$ and $D\ge0$; let $R=x^{1+o(1)}$, $q\le L^C$ be $S$-smooth, and for every
$S$-smooth $A$ let $b_A$ be $q$-periodic with $|b_A|\le1$ and $\psi_A$ supported in one fixed compact subinterval of $(0,\infty)$ with
$\sup_A\|(u\partial_u)^m\psi_A\|_\infty\ll_mL^{C_m}$. With $S_A(\tau)=\sum_{(v,S)=1}b_A(v)\psi_A(Av/R)(Av)^{i\tau}\{d_j(v)-M_{j,S}(v)/V\}$,
there are $c,C'>0$ such that $R^{-1}\sum_{A}d_K(A)|S_A(\tau)|\ll L^{C'}\exp(-cL^{1/10})$ uniformly for $|\tau|\le L^D$, the sum over all
$S$-smooth $A$. \usedin \S\ref{ssec:A-G2} (comparison major arcs, the principal exception), with $q=1$ and $j=K=k$.

\contract{Lemma~6.2, pp.~25--26.} For $O(J)$ disjoint sets of primes with $V_g\asymp1$, independent products $D_1,D_2$ of at most $m$
draws of law $1/(V_gp)$ per bank satisfy $\mathbb P(D_i=n)\le L^C/n$, and for $|b_i|\le1$ supported on $[H_i,2H_i)$, $(a,r)=1$ and
$|\theta-a/r|\le r^{-2}$: $|\mathbb Eb_1(D_1)b_2(D_2)e(\theta D_1D_2)|^2\ll L^C\bigl(\frac1r+\frac1{H_1}+\frac{\log2r}{H_2}+
\frac{r\log2r}{H_1H_2}\bigr)$, $C$ depending only on $m$ and the implied bounds. \usedin \S\ref{ssec:A-G2} (comparison minor arcs).

\contract{Lemma~7.1, p.~36; Theorem~7.2, p.~37, with (7.1)--(7.14).} Each comparison kernel splits as
$K_\nu=\sum_{j\in I_\nu}c_{\nu j}a_{\nu j}(d_1)b_{\nu j}(d_2)u_{\nu j}(\mathbf p)v_{\nu j}(\mathbf q)$ with factors of modulus $\le1$,
endpoint factors using only unshared big labels, and $\sum_{\nu\ne0}(|I_\nu|+\sum_j|c_{\nu j}|)\le L^C$, $C$ independent of $M$. Theorem~7.2
(fixed $h$) is used only as a template: its clipping proof and the compression (7.14), $A=P_MA^{\mathrm{rep}}P_M$. \usedin
\S\ref{ssec:A-G2} (ideal comparison, shared-label comparison and large-displacement pairing).

\par\smallskip\noindent\emph{From \cite{HLWW}.} Its Theorem~1.1 (fixed $h$) is not used at $h=-N$; its Lemma~4.1 and Proposition~4.2 are replaced
by \S\S\ref{ssec:A-G1}--\ref{ssec:A-G2}.

\contract{Lemmas~2.1--2.2, p.~4.} For $n\asymp x$ with $n_S\le E$, $D_k(n)=D_k^0(n)(1+O(L^{-1/2}))$; for $n\le x^2$,
$0\le D_k(n)\ll L^{k-1}\tau_k(n)$ and $D_k(n)\ll D_k^0(n)$. For fixed integers $a,r\ge1$ and constants $c>0$, $0<\delta\le C$, uniformly for
$x^\delta\le H\le x^C$, $\sum_{n\le cH}\tau_a(n)^rn_S^{rL^{-2/5}}\ll HL^{a^r-1}$ and hence
$\sum_{n\le cH}\tau_a(n)^r\one_{n_S>E}\ll HL^{a^r-1}\exp(-rL^{1/10})$. \usedin \S\ref{ssec:A-model}.

\contract{(3.2), p.~6, and Lemmas~3.1--3.3 and Proposition~3.4, pp.~6--10.} For fixed $j$, $(b,q)=1$ and smooth compactly supported
$\psi$, $\sum_{m\equiv b\,(q)}\tau_j(m)\psi(m/Y_0)=\varphi(q)^{-1}\operatorname{Res}_{s=1}\bigl[\zeta(s)^j\prod_{p\mid q}(1-p^{-s})^jY_0^s
\widehat\psi(s)\bigr]+O(Y_0^{1/2}q^{j/2})$. Lemmas~3.1--3.3 (fixed $h$) give the small-modulus remainder up to $x^{c_0}$, the sieve
coefficients ($P^-(r)>y$, $r\le x^{c_0/2}$) and the positive model main term. Proposition~3.4: for a sufficiently large even $s$,
$\gamma=c_0/(8s+8)$ and $z=x^\gamma$, the normalized sifted sum (3.10) has $\limsup_{x\to\infty}\ll_{k,h,\Phi}e^{-s}/\gamma$; ``The implied
constant is independent of $s$, $K$ and the fixed choice of auxiliary prime sets. We take the limit with all these parameters fixed''
($\Phi\ge0$ by the convention of p.~2). \usedin \S\ref{ssec:A-envelopes}, where the reduced classes, the multiplicities of $\gcd$'s and the local
densities are redone for $N-u$, and the independence of the constant is proved for the reflected sum.

\contract{(5.18)--(5.19), pp.~26--27.} The exact identities
$\one_{\sum_gI_g\ge r_0}=\sum_{r=r_0}^{n_b}(-1)^{r-r_0}\binom{r-1}{r_0-1}\sum_{|T|=r}\prod_{g\in T}I_g$ and $\widetilde a^{*j}(v)=j^rB(v)$,
$B(v)=\widetilde a^{*j}(v_{\mathcal P'})$, the second for squarefree selected single-prime records, $r$ the number of selected banks;
total coefficient mass $\le3^{n_b}$. \usedin \S\ref{ssec:A-assembly}.

\contract{Proposition~6.2 with (6.4) and Remark~6.3, pp.~28--29, and (2.7), p.~5.} For each fixed collection of sets defining
$\mathcal W$, the normalized prime sum of (6.4) has $\limsup_x\ll_{k,h,\Phi}e^{-s}/\gamma$, and ``The implied constant depends neither on
$K$ nor on the exponents defining the prime sets''; the constants of (2.7), $0<c_{K,k}\le m_{\mathcal W}\le C_{K,k}$ and
$\langle(\mathcal W/m_{\mathcal W})^2\rangle_*\le C_{K,k}$, ``are independent of the fixed exponents $a_i$; the threshold for $x$ may
depend on them''. \usedin \S\ref{ssec:A-assembly} (removal of the damping; limits in $x$, then in the number of mark systems, then in $s$).

\par\smallskip\noindent\emph{Classical inputs of Theorem~A.}

\contract{The local formulas (L1)--(L3) \cite[Proposition~19, Exercise~45(i)--(ii), display~(46)]{TaoNotes}.} For fixed $C,\varepsilon>0$,
uniformly in $q\ge1$, in non-principal $\chi$ of period $q$ (primitive or not), in $t_0\in\mathbb R$ and in $s=\sigma+it$ with
$\varepsilon\le\sigma\le C$: (L1) $L(\cdot,\chi)$ has $O_\varepsilon(\log(q(2+|t_0|)))$ zeros, with multiplicity, in
$\{\varepsilon\le\sigma\le1,\ |t-t_0|\le1\}$; (L2) $-L'/L(s,\chi)=-\sum_{|s-\rho|\le\varepsilon/2}(s-\rho)^{-1}+O_{C,\varepsilon}(\log(q(2+|t|)))$,
over the zeros $\rho$ of $L(s,\chi)$; (L3) $-\zeta'/\zeta(s)=-\sum_{|s-\rho|\le\varepsilon/2}(s-\rho)^{-1}+(s-1)^{-1}+O_{C,\varepsilon}(\log(2+|t|))$;
and $L(s,\chi)=\zeta(s)\prod_{p\mid q}(1-p^{-s})$ for principal $\chi$ modulo $q$. Versions of (L1)--(L3) for $\zeta$ and for primitive
non-principal $\chi$, with the zeros $|\gamma-t|\le1$ in place of $|s-\rho|\le\varepsilon/2$ (and, in the formulas, $s$ at distance at least
$1/2$ from the trivial zeros), are \cite[Lemma~8.2 and Lemma~11.4]{Ko}. \usedin \S\ref{ssec:A-arith}, with $\varepsilon=1/16$
and $C=2$, where under $\QRH(7/8)$ the zero sums are empty for $\sigma\ge15/16$; (L1) is not needed.

\contract{\cite[New Theorem~5, printed p.~377]{Henriot}.} Let $k\ge1$, $Q_1,\dots,Q_k\in\mathbb Z[X]$ primitive, $Q=Q_1\cdots Q_k$, $R_1,\dots,R_r$
the irreducible factors of $Q$, $g=\deg Q$, $\alpha,\delta\in(0,1]$, $A,B\ge1$, $0<\varepsilon<\alpha/(50g(g+\delta^{-1}))$ and
$F\in M_k(A,B,\varepsilon)$. Then, uniformly in $x\ge C_0\|Q\|^\delta$ and $x^\alpha<y\le x$,
\[
\sum_{x<n\le x+y}F(|Q_1(n)|,\dots,|Q_k(n)|)\ll y\prod_{g<p\le x}\Bigl(1-\frac{\rho(p)}p\Bigr)\sum_{n_1\cdots n_r\le x}
\frac{\widetilde F(n_1,\dots,n_r)\,\breve\rho_R(n_1,\dots,n_r)}{[n_1\kappa(n_1),\dots,n_r\kappa(n_r)]},
\]
with $C_0$ and the implied constant depending at most on $g,\alpha,\delta,A,B$. Here $\breve\rho_R(a_1,\dots,a_r)$ counts the
$n$ modulo $[a_1\kappa(a_1),\dots,a_r\kappa(a_r)]$ such that, for every $i$, $a_i\,\|\,R_i(n)$, and $p\nmid R_i(n)$ whenever
$p\mid\prod_{j\ne i}a_j$ and $p\nmid a_i$ (erratum, (0$\cdot$1)--(0$\cdot$2), p.~375); $\kappa(n)$ is the squarefree kernel, and the rest of
the notation is that of the original paper. The corrected density $\breve\rho_R$, not that of the original Theorem~5, is used.
\usedin \S\ref{ssec:A-envelopes} (positive envelopes, for two linear forms of resultant $\pm N$, one of negative slope) and \S\ref{ssec:A-odd}.

\subsection{The inputs of Theorems~B--D from \texorpdfstring{\cite{LWW}}{[LWW]}}\label{ssec:contracts-LWW}

The version read is arXiv:2610.20242v1, submitted 14 October 2026; its first page is dated 15 October 2026. In \cite{LWW},
$L=\log x$, $Z=\exp(L^{0.24})$, $U=V=x^{1/5}$ and $R_Z(n)=\one_{P^-(n)>Z}$ (2.1), and we write $\fN$ for their $N$. They use $C_1$ for two
exponents: the one in the proof of Lemma~4.1, written $C_1^{\mathrm{LWW}}$ in Definition~\ref{def:bands}, and the one in \S5.3.
Theorems~B--D use \cite{LWW} only as follows.

\contract{Used as stated: Proposition~2.1, p.~4.} Restated as Proposition~\ref{prop:vaughan}, with its proof recalled. \usedin
\S\S\ref{ssec:B-typeI}--\ref{ssec:B-typeII} (Theorem~B, with $F=G_N\one_{(x,y]}$, $y\in(x,2x]$, so that $\|F\|_\infty\le1$), \S\ref{ssec:C-deduction} (the
same for Theorem~C), and \S\S\ref{ssec:D-typeI}--\ref{ssec:D-proof} (Theorem~D, on each block, with the target function of
\S\ref{ssec:D-typeI} and the Type~I forms of Remark~\ref{rem:typeI-forms}).

\contract{Used as stated: (3.1), p.~10.} Restated as Lemma~\ref{lem:BVmu}; \cite{LWW} cite it to \cite[Proposition~3]{MV18}. \usedin
\S\ref{ssec:D-typeI}, through Lemma~\ref{lem:BVmu-weighted}.

\contract{Written out, with \cite{LWW} as template: the proof of Proposition~3.1, pp.~10--14.} The inclusion--exclusion for $R_Z(k)$
truncated at $R=\lceil C\log L\rceil$ prime factors, with $C\log(C/e)>A+2$ (pp.~11--12), the bound (3.3), the factorisation (3.4), the
split of $da$ at $x^{1/20}$, Bombieri--Vinogradov for $\mu$ at the moduli $2qr$ grouped by the product $qr$ with the weight $\tau(qr)$
(pp.~12--13), and Rankin's bounds (3.5) (p.~13). Proposition~3.1 itself, which concerns $\mu(n+2)\mathcal W(n+2)$, is not used. \usedin
\S\ref{ssec:B-typeI} (with a prime cofactor, and Lemma~\ref{lem:BV} for primes), hence \S\ref{ssec:C-deduction}, and \S\ref{ssec:D-typeI} (with
Lemmas~\ref{lem:BVmu-weighted} and~\ref{lem:rankin}).

\contract{Written out, with \cite{LWW} as template: \S4.1 and Lemma~4.1, pp.~14--16.} The smoothing of $\one_{x<mn\le2x}$ with transitions
of width $L^{-B}$, the Mellin separation over $|v|\le L^{2B}$, the dyadic split, the expansion of the band weight with removal of the
terms with $(a,h)>1$ (4.3), and Cauchy's inequality in $h$, (4.4)--(4.5). Lemma~4.1: ``In (4.5), the total absolute contribution of terms
for which $a,b$ share a prime is $O_{A,K}(XYL^{-A})$, for every fixed $A>0$''; its proof uses (4.6) for odd $\ell\asymp Y$, and an
exponent $C_1^{\mathrm{LWW}}>0$ that ``depend[s] only on the original coefficient-size exponent, not on $K$''. \usedin
\S\ref{ssec:B-typeII}, hence \S\ref{ssec:C-deduction}, and \S\ref{ssec:D-typeII}, at $N-mn$, where Lemma~4.1 is re-proved with $\ell$ a product of band primes coprime
to $N$ in place of an odd $\ell$; $C_1^{\mathrm{LWW}}$ enters $c_{\mathrm{poly}}$ in Definition~\ref{def:bands}.

\contract{Models for Hypothesis~RE: (4.5), (4.8), (4.9), Propositions~4.2 and~5.3.} The square $Q_Y$ (4.5), the determinant
equation $bmn-ars=2(a-b)$ (4.8), and the arcs $\mathfrak M_1$, the cutoff $\psi_1$, the kernel $H_{-2}$ and $Q_Y^{\mathrm{maj}}$ (4.9),
with the pairs $(a,b)$ sharing a prime included (pp.~15--16). Proposition~4.2 (p.~17) gives $|Q_Y-Q_Y^{\mathrm{maj}}|\ll_AXYL^{-A}$ for
$M,\fN\ge x^\delta$, $M\fN\asymp x$ and coefficients supported on sifted integers in subintervals of their dyadic intervals with
$|\alpha_m|,|\beta_n|\le L^C$, after choosing $A_0$ and then $K$, independently of the $a_i$. Proposition~5.3 (p.~42) gives
$|Q_Y^{\mathrm{maj}}|\ll_DXYL^{-D}$ for every fixed $D$, for $\alpha_m=\mu(m)R_Z(m)$ and $|\beta_n|\le L^C$ supported on $Z$-sifted
integers, $M,\fN\ge x^\delta$, also with Mellin factors, interval restrictions or fixed smooth cutoffs. \usedin
Definition~\ref{def:squares} and Remark~\ref{rem:RE-LWW} only. Neither proposition is used in the proofs of Theorems~B--D, nor are
the operator argument of \S\S4.2--4.7 and Appendix~A, Proposition~2.2 (p.~5), \cite[Lemma~3.9(ii)]{MSTT} or \cite{PD}, through which \cite{LWW}
prove them; Hypothesis~RE takes their place.

\contract{The order of choices and the constants.} ``choosing $A_0>G+3$ and then $K>200(G+3)$'' (before (4.51), p.~31); ``Take
$G=E_0+5$'' (proof of Proposition~4.5, p.~32); ``Choose $E_0>A+4C+2$ first, and then choose $A_0,K$'' (p.~39); in \S5.3 (p.~45),
$D_*>2(A_*+C_1)$ and $E_0>D_*+4C+2$, with $C_1$ there bounding the dyadic and Mellin factors. The exponents $C_3$ and $C_4$ of (4.74) and
(4.76) (p.~38) are fixed and depend on the coefficient bounds; \cite{LWW} print no values for $C_1^{\mathrm{LWW}}$, $C_3$, $C_4$. \usedin
Definition~\ref{def:chain}, the hand-offs to Hypothesis~RE in \S\ref{ssec:B-typeII}, \S\ref{ssec:C-deduction} and
\S\ref{ssec:D-typeII} (Remark~\ref{rem:RE-use}(i)), and $c_{\mathrm{poly}}$ in Definition~\ref{def:bands}.

\contract{Displays (4.54)--(4.62), pp.~33--35.} The rank decomposition of the moment in the proof of Proposition~4.5. \usedin
Appendix~\ref{app:poly} only, as reference points for the evidence recorded there.
\par}

%% file: appB_polylog.tex
\providecommand{\QRH}{\mathrm{QRH}}
\providecommand{\RE}{\mathrm{RE}}
\providecommand{\Bpoly}{\mathfrak B_{\mathrm{poly}}}
\providecommand{\cpoly}{c_{\mathrm{poly}}}
\providecommand{\fN}{\mathfrak N}
\providecommand{\TT}{\mathbb T}

\section{Polylogarithmic bands: the evidence for \texorpdfstring{$\RE(\Bpoly,7/8)$}{RE(B\_poly,7/8)}}\label{app:poly}

Theorem~C assumes Hypothesis $\RE(\Bpoly,7/8)$ of \S\ref{ssec:RE}. This appendix records the evidence for it, and where each
entry of the band condition $c_1>\cpoly$ of Definition~\ref{def:bands} comes from. It is evidence, not a proof
(Remark~\ref{rem:RE-use}(v)). Estimates of the form (RE1) and (RE2) are modelled on \cite[Propositions~4.2 and~5.3]{LWW}, at the shift
$+2$ and with bands of primes of size $\exp(L^{a_i})$ (Remark~\ref{rem:RE-LWW}). Below we record each place where the size of the band primes enters these arguments, with the condition it imposes at
$\Bpoly$. Steps marked ${}^\dagger$ occur only in the reflected setting; for them we state the bound and the condition it imposes,
without proof. At two places the printed argument does not carry over: the rank split in the
moment bound (\S\ref{app:poly-rank}) and the second good-state test (\S\ref{app:poly-test}). For these we give statements with complete
proofs. The other places are bookkeeping and are listed in Table~\ref{tab:B-census} (\S\ref{app:poly-census}). That no other use of
the band scale exists is a census, not a proof. The deduction of Theorem~C from $\RE(\Bpoly,7/8)$ (\S\ref{ssec:C-deduction}) does not
use this appendix.

\emph{Conventions.} Throughout this appendix $L=\log x$ (this is $L_x$ of \S\ref{ssec:RE}), a datum for $\Bpoly$ at $(A,C)$ is fixed
(Definitions~\ref{def:chain} and~\ref{def:bands}), $S_i:=c_1+\dots+c_i$ for $0\le i\le K$ (so $S_0=0$, and $S_K$ is as in
Remark~\ref{rem:bands}(iii)), $J=\lfloor L^{0.01}\rfloor$ and $R=\lceil L^{1/2}/2\rceil$ as in \cite[(4.10)]{LWW}. Equation numbers
of the form (4.$n$) and (5.$n$) refer to version~1 of \cite{LWW}. Only the dyadic $Y$ with $\eta(a/Y)\ne0$ for some $a\in\mathcal A^N$ matter,
since for the others both squares of Definition~\ref{def:squares} vanish. As $\eta(a/Y)\ne0$ forces $a/4<Y<a$, and
$L^{S_K}<a\le L^{2S_K}$, these $Y$ satisfy
\begin{equation}\label{eq:B-Yrange}
S_K\log L-\log4<\log Y\le2S_K\log L,\qquad\text{that is,}\qquad L^{S_K}/4<Y<a\le L^{2S_K}.
\end{equation}
The upper bounds control size bookkeeping, and the lower bound is used in the $Y$-dependent estimates, including those that feed
the edge bound (4.51).

\subsection{The rank split}\label{app:poly-rank}

\begin{lemma}[Rank split]\label{lem:B-split}
Let $G$, $A_0$, $C^\sharp$, $b_\sharp=5+2G+2C^\sharp$ and $h_\sharp=C^\sharp+E_0+4$ be as in Definitions~\ref{def:chain}
and~\ref{def:bands}, let $c_1$ be real and $C_{\mathrm{hi}},C_{\mathrm{lo}}\ge1$, and put $\Upsilon:=4C_{\mathrm{hi}}(13K)^2$ and
$\Theta:=\max\{\log(2\Upsilon),\,2\log C_{\mathrm{lo}}\}$. Let $L>1$, $\ell:=\log L$, let $R\ge1$ be an integer with $2R\ge L^{1/2}$, and let
$1\le Q\le13KL^{5/2}$ and $0\le\Delta\le4L^{-c_1}$. Let $\mathcal S$ be a finite set with maps $r\colon\mathcal S\to\mathbb Z_{\ge0}$
and $w,I\colon\mathcal S\to[0,\infty)$ such that
\begin{itemize}
\item[(S1)] $\sum_{r(s)=k}w(s)\le Q^{2k}$ for every integer $k\ge0$;
\item[(S2)] $I(s)\le L^{C^\sharp(2R+1)}(C_{\mathrm{hi}}\Delta)^{r(s)}$ for every $s$;
\item[(S3)] $I(s)\le2C_{\mathrm{lo}}^{2R+1}L^{-G(2R-2r(s))+2C^\sharp r(s)}$ for every $s$ with $r(s)<R$,
\end{itemize}
and put $\Sigma:=\sum_sw(s)I(s)$. Let $0<\gamma<1/2$, put $\varpi_{\mathrm{hi}}:=\gamma(c_1-5)-h_\sharp$ and
$\varpi_{\mathrm{lo}}:=1-\gamma b_\sharp$, assume that both are positive, and put $\varpi:=\min\{\varpi_{\mathrm{hi}},\varpi_{\mathrm{lo}}\}$
and $r_0:=\lceil2\gamma R\rceil$. If $L\ge\max\{\exp(6\Theta/\varpi),\,(6C^\sharp/\varpi_{\mathrm{hi}})^2\}$, then
\begin{itemize}
\item[(i)] $\Sigma_{\mathrm{hi}}:=\sum_{r(s)\ge r_0}w(s)I(s)\le L^{-2R(E_0+4+\varpi_{\mathrm{hi}}/2)}$;
\item[(ii)] $\Sigma_{\mathrm{lo}}:=\sum_{r(s)<r_0}w(s)I(s)\le L^{-2R(E_0+4+\varpi_{\mathrm{lo}}/2)}$;
\item[(iii)] $\Sigma\le2L^{-2R(E_0+4+\varpi/2)}\le L^{-2R(E_0+4)}$.
\end{itemize}
\end{lemma}

The proof uses of the datum only $b_\sharp=5+2G+2C^\sharp$, $h_\sharp=C^\sharp+E_0+4$, $C^\sharp\ge6$, $E_0>0$ and $K\ge1$; in
particular $b_\sharp\ge27$, $h_\sharp>10$ and $\log(2\Upsilon)\ge\log1352>7$.

\begin{proof}
\emph{Step 0.} Since $\varpi_{\mathrm{lo}}<1$, we have $\varpi<1$, so $\ell\ge6\Theta/\varpi>42$ and $L>2$. Next,
$L^{1/2}=e^{\ell/2}\ge e^{3\Theta/\varpi}\ge e^{21/\varpi}\ge12/\varpi$, so $2R\ge12/\varpi$ and $2R\ell\ge12/\varpi$. From
$\varpi_{\mathrm{hi}}>0$ and $\gamma<1/2$ we get $c_1-5>h_\sharp/\gamma>2h_\sharp>20$. Finally $2\gamma R\le r_0<2\gamma R+1$, so
$r_0\ge1$.

\emph{Step 1 (high rank).} For $r(s)\ge r_0$, (S2) gives $w(s)I(s)\le w(s)L^{C^\sharp(2R+1)}(C_{\mathrm{hi}}\Delta)^{r(s)}$. Grouping by rank and
using (S1), $\Sigma_{\mathrm{hi}}\le L^{C^\sharp(2R+1)}\sum_{k\ge r_0}y^k$ with $y:=C_{\mathrm{hi}}Q^2\Delta$. The ranges of $Q$ and $\Delta$ give
$y\le y_0:=\Upsilon L^{5-c_1}$, and $(c_1-5)\ell>20\ell>\Theta\ge\log(2\Upsilon)$ gives $y_0<1/2$. Hence
$\sum_{k\ge r_0}y^k\le y_0^{r_0}/(1-y_0)\le2y_0^{r_0}\le2y_0^{2\gamma R}$, and
\begin{align*}
\log\Sigma_{\mathrm{hi}}&\le\log2+C^\sharp(2R+1)\ell+2\gamma R\log\Upsilon-2\gamma R(c_1-5)\ell\\
&=-2R(E_0+4+\varpi_{\mathrm{hi}})\ell+\bigl[\log2+C^\sharp\ell+2\gamma R\log\Upsilon\bigr],
\end{align*}
because $C^\sharp-\gamma(c_1-5)=C^\sharp-h_\sharp-\varpi_{\mathrm{hi}}=-(E_0+4)-\varpi_{\mathrm{hi}}$. Each bracketed term is at most
$2R\ell\varpi_{\mathrm{hi}}/6$: the third because $\gamma<1$ and $0<\log\Upsilon<\Theta\le\varpi\ell/6\le\varpi_{\mathrm{hi}}\ell/6$; the
second because $2R\ge L^{1/2}\ge6C^\sharp/\varpi_{\mathrm{hi}}$; the first because $\log2<2\le2R\ell\varpi_{\mathrm{hi}}/6$, as
$2R\ell\ge12/\varpi$. This gives (i).

\emph{Step 2 (low rank).} If $r(s)<r_0$, then $r(s)\le r_0-1<2\gamma R<R$, so (S3) applies, and with (S1)
\[
\Sigma_{\mathrm{lo}}\le\sum_{k=0}^{r_0-1}Q^{2k}\,2C_{\mathrm{lo}}^{2R+1}L^{-G(2R-2k)+2C^\sharp k}=2C_{\mathrm{lo}}^{2R+1}L^{-2GR}\sum_{k=0}^{r_0-1}W^k,
\qquad W:=Q^2L^{2G+2C^\sharp}.
\]
Since $Q\ge1$ and $L>2$, $W\ge L^{10}\ge2$, so $\sum_{k<r_0}W^k<W^{r_0}/(W-1)\le2W^{r_0-1}$. Also $W\le(13K)^2L^{b_\sharp}$ and
$0\le r_0-1<2\gamma R$, so $W^{r_0-1}\le((13K)^2L^{b_\sharp})^{2\gamma R}$. As $G-\gamma b_\sharp=G-1+\varpi_{\mathrm{lo}}=E_0+4+\varpi_{\mathrm{lo}}$,
\[
\log\Sigma_{\mathrm{lo}}\le-2R(E_0+4+\varpi_{\mathrm{lo}})\ell+\bigl[\log4+(2R+1)\log C_{\mathrm{lo}}+4\gamma R\log(13K)\bigr].
\]
Each bracketed term is at most $2R\ell\varpi_{\mathrm{lo}}/6$: $(2R+1)\log C_{\mathrm{lo}}\le4R\log C_{\mathrm{lo}}\le2R\Theta$ and $4\gamma R\log(13K)<2R\log((13K)^2)\le2R\Theta$,
with $\Theta\le\varpi\ell/6\le\varpi_{\mathrm{lo}}\ell/6$; and $\log4<2\le2R\ell\varpi_{\mathrm{lo}}/6$. This gives (ii).

\emph{Step 3.} $\Sigma=\Sigma_{\mathrm{hi}}+\Sigma_{\mathrm{lo}}\le2L^{-2R(E_0+4+\varpi/2)}$, and $2L^{-R\varpi}\le1$ because
$R\varpi\ell\ge6>\log2$.
\end{proof}

\begin{corollary}\label{cor:B-split}
Let $c_1>5+h_\sharp b_\sharp$ and $\gamma_*:=(h_\sharp+1)/(c_1-5+b_\sharp)$. Then $0<\gamma_*<1/b_\sharp<1/2$, and
$\varpi_{\mathrm{hi}}=\varpi_{\mathrm{lo}}=\varpi_*:=(c_1-5-h_\sharp b_\sharp)/(c_1-5+b_\sharp)\in(0,1)$ at $\gamma=\gamma_*$. Hence, under the
other hypotheses of Lemma~\ref{lem:B-split}, $\Sigma\le2L^{-2R(E_0+4+\varpi_*/2)}\le L^{-2R(E_0+4)}$ for every
$L\ge L_1:=\max\{\exp(6\Theta/\varpi_*),\,(6C^\sharp/\varpi_*)^2\}$ and every integer $R$ with $2R\ge L^{1/2}$.
\end{corollary}

\begin{proof}
$\gamma_*(c_1-5)-h_\sharp=[(h_\sharp+1)(c_1-5)-h_\sharp(c_1-5+b_\sharp)]/(c_1-5+b_\sharp)=(c_1-5-h_\sharp b_\sharp)/(c_1-5+b_\sharp)$, and
$1-\gamma_*b_\sharp=[c_1-5+b_\sharp-(h_\sharp+1)b_\sharp]/(c_1-5+b_\sharp)$ is the same number. It is positive by hypothesis, which
is the inequality $\gamma_*<1/b_\sharp$, and it is less than $1$ because $-h_\sharp b_\sharp<b_\sharp$. Apply
Lemma~\ref{lem:B-split}.
\end{proof}

\begin{proposition}\label{prop:B-limit}
If $c_1\le5+h_\sharp b_\sharp$, then for every real $L\ge16b_\sharp^8$ and every integer $R$ with $2R\ge L^{1/2}$ there are $Q$,
$\Delta$ in the ranges of Lemma~\ref{lem:B-split} and data $(\mathcal S,r,w,I)$ satisfying \textup{(S1)--(S3)} with
$\Sigma>2L^{-2R(E_0+4)}$.
\end{proposition}

\begin{proof}
Take $Q:=\lfloor13KL^{5/2}\rfloor$, $\Delta:=4L^{-c_1}$, $k_\flat:=\lfloor2R/b_\sharp\rfloor$, and one element $s$ with $r(s)=k_\flat$,
$w(s)=Q^{2k_\flat}$ and $I(s):=\min\{L^{C^\sharp(2R+1)}(C_{\mathrm{hi}}\Delta)^{k_\flat},\ 2C_{\mathrm{lo}}^{2R+1}L^{-G(2R-2k_\flat)+2C^\sharp k_\flat}\}$. Since
$b_\sharp>2$, $k_\flat<R$, so (S3) applies and holds; (S1) and (S2) hold by construction. As $KL^{5/2}\ge1$, $Q\ge12KL^{5/2}$ and
$Q^2\ge144K^2L^5$. Now $\Sigma=\min\{T_1,T_2\}$ with $T_1:=L^{C^\sharp(2R+1)}(4C_{\mathrm{hi}}Q^2L^{-c_1})^{k_\flat}$ and
$T_2:=2C_{\mathrm{lo}}^{2R+1}L^{-2GR}(Q^2L^{2G+2C^\sharp})^{k_\flat}$.

$T_1\ge L^{C^\sharp(2R+1)}L^{(5-c_1)k_\flat}$. If $c_1\le5$ the last factor is at least $1$; otherwise $0<c_1-5\le h_\sharp b_\sharp$ and
$k_\flat\le2R/b_\sharp$ give $(c_1-5)k_\flat\le2h_\sharp R$. Either way $T_1\ge L^{C^\sharp(2R+1)-2h_\sharp R}=L^{C^\sharp}L^{-2R(E_0+4)}>2L^{-2R(E_0+4)}$,
since $C^\sharp\ge6$ and $L>2$.

$T_2\ge2\cdot144^{k_\flat}L^{-2GR+b_\sharp k_\flat}$, and $k_\flat>2R/b_\sharp-1$ gives $b_\sharp k_\flat>2R-b_\sharp$, so
$T_2>2L^{-2R(E_0+4)}\cdot144^{k_\flat}L^{-b_\sharp}$. Put $u:=L^{1/4}\ge2b_\sharp^2$. Then $k_\flat>u^2/b_\sharp-1\ge u^2/(2b_\sharp)$, so
$k_\flat\log144>2.48\,u^2/b_\sharp$; and $u^2\ge2b_\sharp^2u\ge2e\,b_\sharp^2\log u$, so $2.48\,u^2/b_\sharp\ge13b_\sharp\log u>b_\sharp\log L$.
Hence $144^{k_\flat}>L^{b_\sharp}$ and $T_2>2L^{-2R(E_0+4)}$.
\end{proof}

Proposition~\ref{prop:B-limit} is a limit of the bounds (S1)--(S3), obtained by saturating (S1) at one rank and taking $I$ to be the
smaller of the two caps. It is not a lower bound for the sums to which the lemma is applied, and it says nothing about the operator
method itself.

\begin{remark}[Where the lemma enters]\label{rem:B-apply}
In the proof of \cite[Proposition~4.5]{LWW} the distinct-prime matrix element is expanded by (4.55) into a sum over collections
$\mathcal C_0$ of disjoint index sets $C\subseteq\mathcal B$ with $|C|\ge2$, with weight $w(\mathcal C_0)=\prod_C(|C|-1)!$, rank
$r(\mathcal C_0)=\sum_C(|C|-1)$ and $I(\mathcal C_0)=|\mathcal I(\mathcal C_0)|$; this sum must be $\ll L^{-2R(E_0+4)}$. (4.56) is (S1)
with $Q=|\mathcal B|$, and by (4.54) and (4.10), $|\mathcal B|\le K(J+1)+2KR+K(2R+1)\lceil L^2\rceil\le13KL^{5/2}$ for $L\ge1$. The
display after (4.58) is (S2), and the display before (4.62) is (S3), using $\|b\|^2\le2$. Here $C^\sharp=2K+3A_0+4$ is taken for the exponent $C_*$ of (4.41), together with the fixed enlargement made before the first of
these displays; this is admissible since $\lceil L^2\rceil^K(1+L^{3A_0})\le L^{2K+3A_0+1}$ for large $L$; the enlargement absorbs the bounds for the two occurrences of $b$ and for the $G_j$, which are $O_{K,\rho}(1)$ by (4.41) and $\|b\|^2\le2$, and so costs at most a factor $L^3$ per factor $L^{C^\sharp}$ for large $L$. And $C_{\mathrm{hi}}$,
$C_{\mathrm{lo}}$ denote the constants written $C_{K,\rho}$ there, which are fixed before the band exponents. By (4.35),
$b'_p\ge1-(2R+1)/(p+1)$, so $\nu_i(p)\le4/p$ when $p+1\ge2(2R+1)$ and $V_i\ge1/2$; at $\Bpoly$, $\Delta\le4L^{-c_1}$ for large $L$.

\cite{LWW} split at the $r_0$ of (4.59), with $r_0/(2R)\to0$, using $C_{K,\rho}|\mathcal B|^2\Delta\le e^{-L^{0.1}/2}$, which rests on
$p_{\min}\ge e^{L^{0.1}}$. At $\Bpoly$, $C_{\mathrm{hi}}|\mathcal B|^2\Delta\le\Upsilon L^{5-c_1}$ is only a fixed power of $L$: the high-rank sum is
small only for $r_0\gtrsim2Rh_\sharp/(c_1-5)$, the low-rank sum only for $r_0\lesssim2R/b_\sharp$, and the two ranges meet exactly when
$c_1>5+h_\sharp b_\sharp$; Proposition~\ref{prop:B-limit} shows that (S1)--(S3) give nothing at or below that threshold.
Corollary~\ref{cor:B-split} with $r_0=\lceil2\gamma_*R\rceil$ replaces (4.59)--(4.62). It uses (S3) for $r<r_0$, where
$r_0<2R/b_\sharp+1$, and not only for $r=o(R)$; the
derivation of the display before (4.62) uses that at most $2r$ of the operators $E_j$ are modified and that the others satisfy
(4.51), and we use it in this range (${}^\dagger$). The bounds $\Delta\le4L^{-c_1}$, $\|b\|^2\le2$, (4.41) and (4.51) at $\Bpoly$ are
rows of Table~\ref{tab:B-census}. The order of choices is $E_0,G,A_0,K,C^\sharp,C_{\mathrm{hi}},C_{\mathrm{lo}}$; then $c_1>5+h_\sharp b_\sharp$; then $\gamma_*$
and $L_1$, which depend only on these; then $L\to\infty$.
\end{remark}

\subsection{The second good-state test}\label{app:poly-test}

In \cite[\S4.2]{LWW} the second good-state test fixes a nonempty $I\subseteq\{1,\dots,K\}$ and $i_*=\max I$; $D$ runs over the
products omitting one entry from each list, $Z$ over the products $\prod_{i\in I\smallsetminus\{i_*\}}q_i$ with $q_i\in\mathcal P_i$, and
each $T_f=\prod_{i\notin I}p_i$, $p_i\in\mathcal P_i$, has weight $\prod_{i\notin I}(p_iV_i)^{-1}$. Except for choices of $T_f$ of total
weight at most $\exp(-L^{a_{i_*}}/4)$, every pair with $DZ\ne D'Z'$ must satisfy (4.15), $\|(DZ-D'Z')T_fr_P\|\ge100\exp(-L^{a_{i_*}})$;
the measure estimate after (4.15) uses $\#\{DZ\}=\exp(o(L^{a_{i_*}}))$. At $\Bpoly$ both the number of products $DZ$ and the band
primes are powers of $L$, and we use the same products and weights (bands punctured at $N$) with the thresholds
\begin{equation}\label{eq:B-test}
\|(DZ-D'Z')T_fr_P\|\ge100L^{-c_{i_*}},\qquad\text{exceptional weight at most }L^{-\tau},\qquad\tau:=2K+2G+\varepsilon_\sharp/2.
\end{equation}

\begin{lemma}\label{lem:B-test}
Let $A'':=A+2+4C+3A_0$, so that $\varkappa=2.02K+2G+A''+\varepsilon_\sharp$, and let the bands be
$\mathcal P_i=\{p:L^{c_i}<p\le L^{2c_i}\}$, punctured at $N$ or not, with exponents satisfying $c_i\ge4S_{i-1}+\varkappa$ for
$1\le i\le K$. For each nonempty $I$ and each fixed choice of the lists, the set of $r\in\TT$ at which
the test \eqref{eq:B-test} fails for $I$, with $r$ in place of $r_P$, has measure at most $200\cdot4^KL^{-A''-\varepsilon_\sharp/2}$
for $L\ge1$.
\end{lemma}

\begin{proof}
There are at most $(J+1)^K\le2^KL^{0.01K}$ products $D$, and $\#\mathcal P_i\le L^{2c_i}$, so the number of products $DZ$ is at most
$N_I:=2^KL^{0.01K+2S_{i_*-1}}$. For a nonzero integer $m$, $\{r\in\TT:\|mr\|<100L^{-c_{i_*}}\}$ has measure at most $200L^{-c_{i_*}}$,
and $m=(DZ-D'Z')T_f$ is nonzero for every pair with $DZ\ne D'Z'$. Let $F(r)$ be the total weight of the $T_f$ for which some pair
fails at $r$. The weights sum to $1$, so $\int_\TT F\le200N_I^2L^{-c_{i_*}}$, and by Markov's inequality
$\{F>L^{-\tau}\}$ has measure at most $200N_I^2L^{\tau-c_{i_*}}\le200\cdot4^KL^{0.02K+4S_{i_*-1}+\tau-c_{i_*}}$. The exponent is at most
$-A''-\varepsilon_\sharp/2$ when $c_{i_*}\ge4S_{i_*-1}+\varkappa$.
\end{proof}

The test enters three estimates. In the bad-angle bound (4.70), applied at precision $A+2$ as in \cite[\S4.7]{LWW}, the measure is
multiplied by $d_0YM\fN L^{4C+3A_0}$; this is why $A''$ appears. In the dirty raw edges (4.47)--(4.48), the exceptional term
$\lceil L^2\rceil^Ke^{-cL^{0.1}}$ becomes $\lceil L^2\rceil^K\,O(L^{-\tau})$, whose square root is $\ll_KL^{K-\tau/2}=L^{-G-\varepsilon_\sharp/4}$,
while the other term $L^{1-0.005K}$ is below $L^{-G-2}$ since $K>200(G+3)$. In the separation step after (4.47), the admissible
interval has diameter at most $32/p_*\le32L^{-c_{i_*}}$ for $p_*\in\mathcal P_{i_*}$, which is less than the separation
$100L^{-c_{i_*}}$, so it contains at most one product $DZ$, as in \cite{LWW}. Like the printed test, \eqref{eq:B-test} depends only on
the lists and on $r_P$ and is invariant under list permutations, so the operator identities that use these properties are unchanged.
For $\Bpoly$ the hierarchy holds because $c_i=5^{i-1}c_1=4S_{i-1}+c_1$ and $c_1>\cpoly\ge\varkappa$. It is sufficient for the union
bound above; we do not know whether it is necessary for the test. Adjacent bands, and ratios $c_{i+1}/c_i\le4$, do not satisfy it,
and the argument above says nothing about them.

\subsection{The census}\label{app:poly-census}

Table~\ref{tab:B-census} lists the places where the size of the band primes enters the arguments behind (RE1) and (RE2), with the condition each imposes at $\Bpoly$ at precision $A$ and coefficient exponent $C$. Rows 1--20
follow \cite[\S\S4.2--4.7]{LWW} at the bands of $\Bpoly$. Rows 21--24 concern the
reflected major arcs under $\QRH(\theta)$, modelled on \cite[\S5]{LWW}. There one band $\mathcal P_e$ is extracted from the marks as in
(5.15), and the set $\mathcal E$ of characters and unit intervals on which the extracted Dirichlet polynomial exceeds $L^{-A_{\mathrm s}}$
is counted as in \cite[Lemma~5.2]{LWW}; the exponent must satisfy $2A_{\mathrm s}\ge A+20A_0+2C+14$, and the off-diagonal terms of the
following mean-value step save $\fN^{-(1-\theta)/2}$ (${}^\dagger$). ``None'' means that the band scale enters only through sizes that
are smaller at $\Bpoly$ than at the bands of \cite{LWW}. Steps marked ${}^\dagger$ occur only in the reflected setting. The list is a
census, not a proof: a use not phrased through the band scale can be missed.

\begin{table}[ht]
\footnotesize
\caption{Uses of the band scale in the arguments behind $\RE(\Bpoly,7/8)$. Equation and section numbers are those of version~1 of \cite{LWW};
${}^\dagger$: only in the reflected setting. $p_{\min}>L^{c_1}$ is the least band prime, $Y$ is as in \eqref{eq:B-Yrange}, and $C_1$,
$C_3$, $C_4$ are $C_1^{\mathrm{LWW}}$, $C_3^{\mathrm{LWW}}$, $C_4^{\mathrm{LWW}}$ of Definition~\ref{def:bands}.}\label{tab:B-census}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}r@{\ \ }p{3.9cm}p{6.8cm}p{4.3cm}@{}}
\toprule
& Step & At $\Bpoly$ & Condition\\
\midrule
1 & (4.10)--(4.13): marks, $Y$ & $\log(d_0Y)\le2(J+1)S_K\log L=o(L)$ & none\\
2 & (4.35)--(4.36); $\|b\|^2$ & $\Delta\le4L^{-c_1}$; $s_i=1+O_K(RL^{-c_1})$, so $\|b\|^2\le2$ & $c_1>0.51$\\
3 & puncturing (G1)${}^\dagger$ & $\sum_{p\mid N,\,p\in\mathcal P_i}1/p\le\omega(N)L^{-c_1}\le2L^{1-c_1}$ & $c_1>2$\\
4 & \S4.3: root averaging & path mass $\ll L^{0.51+o(1)}$; $\log S\ll c_KL^{0.76}\log L$ & none\\
5 & (4.46): clean edges & $Y>L^{2A_0}$; $L^{0.2-A_0}$ becomes $(2S_K\log L+O(1))L^{-A_0}$; $Y^{-0.1}\log Y\le L^{-G-1}$ & $S_K\ge10G+11$\\
6 & collisions, before (4.46) & $(1+L^{3A_0})\Delta\ll L^{3A_0-c_1}\le L^{-G-1}$ & $c_1\ge G+3A_0+2$\\
7 & (4.47)--(4.48): dirty raw & separation by the second test (\S\ref{app:poly-test}) & $c_i\ge4S_{i-1}+\varkappa$\\
8 & (4.50): dirty comparison &$L^{C_\dagger}\ll L^{2K+3A_0}$${}^\dagger$; $p_{\min}^{-1}+Y^{-0.1}\le2.2L^{-\min(c_1,0.1S_K)}$ & $\min(c_1,0.1S_K)\ge4K+6A_0+2G+2$\\
9 & (4.51): edge bound & rows 5--8; $L^{1-0.005K}<L^{-G-2}$ & none beyond $K>200(G+3)$\\
10 & (4.53): memory & $\log p\le2c_K\log L$ in the path mass & none\\
11 & (4.54)--(4.62): rank sum & the rank split (\S\ref{app:poly-rank}) & $c_1>5+h_\sharp b_\sharp$\\
12 & \S4.6: pairings & $|t|\ll Y=o(Z)$; $(d_0Y)^{1/(2R)}=1+o(1)$ & none\\
13 & (4.16), (4.70): test (i) & $2(J+1)^KY^{-1/2}\le2^{K+2}L^{0.01K-S_K/2}$, at precision $A+2$ & $S_K\ge0.02K+2(A+4C+3A_0+2)$\\
14 & (4.70): test (ii) & Lemma~\ref{lem:B-test} & as row 7\\
15 & \S4.7: sum over $d_0$ & $O(S_KL^{0.01}\log L)$ intervals, not $O_K(L)$ & none\\
16 & (4.73)--(4.76): pads & $1-w\ll L^{0.02-c_1}$, times $XYL^{C_3}$ and $XYL^{C_4+3A_0}$ & $c_1\ge A+\max(C_3,C_4+3A_0)+1$\\
17 & Lemma~4.1, (4.7); $(a,b)>1$ & $\ll Y^2L^{-c_1}$ pairs share a prime; each $\ll(X/Y)L^{C_1}$, resp.\ $XL^{C_4+3A_0}/Y$ & $c_1\ge A+\max(C_1,C_4+3A_0)+1$\\
18 & (4.6) at $\ell\asymp Y$ & needs $Y\ll X^{1/4}L$; here $Y\le L^{2S_K}$ & none\\
19 & disjoint bands; lists & $J+2$ primes per band; unique factorisation & $c_{i+1}>2c_i$\\
20 & band primes in $(2,Z)$ & $2<L^{c_1}<p\le L^{2c_K}<\exp(L^{0.24})$ & none\\
\midrule
21 & units mod $k\le L^{A_0}$${}^\dagger$ & band primes exceed $2L^{A_0}$ & $c_1>A_0+1$\\
22 & disjoint major arcs${}^\dagger$ & $Y>4L^{3A_0}$ & $S_K>3A_0+1$\\
23 & (5.15): extraction${}^\dagger$ & $O(c_e\log L)$ dyadic blocks of $\mathcal P_e$ & none\\
24 & Lemma~5.2: large values${}^\dagger$ & $\#\mathcal E\le x^{(1+2A_{\mathrm s})/c_e+o(1)}$ against $\fN^{-(1-\theta)/2}$, $\fN\ge x^{1/5}/2$ & $c_e>10(1+2A_{\mathrm s})/(1-\theta)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[The entries of $\cpoly$]\label{rem:B-entries}
Each entry of $\cpoly$ comes from one row: $5+h_\sharp b_\sharp$ from row~11 (Corollary~\ref{cor:B-split}); $\varkappa$ from rows 7
and 14 (Lemma~\ref{lem:B-test}); $4K+6A_0+2G+2$ from row~8; $G+3A_0+2$ from row~6, which also gives row~21; $\Gamma^{\mathrm{LWW}}$ from
rows 16--17; and $80(A+20A_0+2C+15)=80(1+2A_{\mathrm s})$ from row~24 at $\theta=7/8$, with the least admissible $A_{\mathrm s}$ and
$e=1$. The other conditions are implied. The conditions on $S_K$ in rows 5, 8, 13 and~22 are $S_K\ge10G+11$,
$S_K\ge20(2K+3A_0+G+1)$, $S_K\ge0.02K+2(A+4C+3A_0+2)$ and $S_K>3A_0+1$. Since $G<K/200$, $A_0\le G+5$ and $A+4C<G-7$
(Definition~\ref{def:chain}), and $K>2000$, each right-hand side is less than $41K<48K^2<6h_\sharp b_\sharp<6c_1\le S_K$; here
$h_\sharp b_\sharp>2(C^\sharp)^2>8K^2$ and $S_K=c_1(5^K-1)/4\ge6c_1$. Rows 2, 3 and~19 hold because $c_1>8K^2$ and $c_{i+1}=5c_i$. The entry
$5+h_\sharp b_\sharp$ need not be the largest, since $\varkappa$ grows with $\varepsilon_\sharp$ and $C_1^{\mathrm{LWW}}$,
$C_3^{\mathrm{LWW}}$, $C_4^{\mathrm{LWW}}$ have no printed values, so the full maximum is used. Lower bounds for $2S_K=c_1(5^K-1)/2$, the
exponent in the size of the marks, use only $c_1>5+h_\sharp b_\sharp>8K^2$ and the lower bound for $K$.
Row~24 is the only row whose condition involves $\theta$. With $\theta=1/2$ in that condition, which $\QRH(1/2)$ would allow (it would
follow from the result announced in \cite{Alpoge}; \S\ref{ssec:qrh}), the entry would be $20(1+2A_{\mathrm s})$ in place of
$80(1+2A_{\mathrm s})$; the lower bounds for $2S_K$ do not use this entry and would not change.
\end{remark}